\documentclass[11pt,twoside,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\usepackage[margin=1in,centering,headheight=14pt,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\hypersetup{
  pdftitle={Strong equivariant log-concavity for algebras associated with the braid matroid},
  pdfauthor={Alice L. L. Gao, Yun Li, and Matthew H. Y. Xie},
  pdfsubject={Equivariant log-concavity and configuration spaces},
  pdfkeywords={Braid matroid, Orlik-Solomon algebra, configuration spaces, representation stability}}
\newcommand{\journalref}[2]{\href{#1}{\textcolor{black}{#2}}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Complex}{\mathbb{C}}
\newcommand{\eps}{\epsilon}
\newcommand{\FI}{\mathrm{FI}^{\sharp}}
\DeclareMathOperator{\Conf}{Conf}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\VRep}{VRep}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Exp}{Exp}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\OT}{OT}

\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries Strong equivariant log-concavity for algebras\\*[3pt]
    associated with the braid matroid\par}
  \vspace{0.75em}
  {\large Alice L. L. Gao, Yun Li, and Matthew H. Y. Xie\par}
\end{center}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\begin{abstract}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 1pt}
We prove strong equivariant log-concavity for five graded $\Q$-algebras
associated with the braid matroid, settling a conjecture of Matherne,
Miyata, Proudfoot, and Ramos. Each algebra $X_n$ carries an action of the
symmetric group $S_n$ by permutation of the $n$ labels, and we establish
$S_n$-equivariant injections
\[
 X_n^a\otimes X_n^b\lhook\joinrel\longrightarrow X_n^{a+1}\otimes X_n^{b-1}
 \qquad (0\le a\le b-2)
\]
for every integer $n\ge1$.

Let $\Conf(n,Y)$ denote the configuration space of ordered $n$-tuples of
distinct points in $Y$. Four of these algebras are the rational cohomology
rings
\[
 \begin{aligned}
 A_n&=H^*(\Conf(n,\Complex)),&
 B_n&=H^*(\Conf(n,\Complex)/\Complex^\times),\\
 C_n&=H^{2*}(\Conf(n,\R^3)),&
 D_n&=H^{2*}(\Conf(n,\SU_2)/\SU_2),
 \end{aligned}
\]
where $\Complex^\times$ acts diagonally by scalar multiplication and
$\SU_2$ acts diagonally by left translation, with $H^{2r}$ placed in
degree $r$ for $C_n$ and $D_n$. For $n\ge2$ the rings $A_n$ and $B_n$ are
the ordinary and reduced Orlik--Solomon algebras of the braid matroid. Our
fifth algebra $M_n$ is the quotient of the Orlik--Terao algebra of the
braid arrangement by the linear relations $\sum_{j\ne i}e_{ij}=0$ for
$1\le i\le n$, where the generators in degree one are
$e_{ij}=(z_i-z_j)^{-1}$ for $i\ne j$. For $A_n$ and $C_n$ we prove that
these injections and their left inverses can both be chosen to be
compatible with adding, deleting, and permuting labels, even when $a=0$.
Homan conjectured the existence of such natural injections for $a>0$.
\end{abstract}

\setlength{\abovedisplayskip}{10pt plus 3pt minus 4pt}
\setlength{\belowdisplayskip}{10pt plus 3pt minus 4pt}

\section{Introduction}\label{sec:introduction}

Let $M$ be a loopless matroid, and let $X=\bigoplus_{r\ge0}X^r$ denote its
Orlik--Solomon algebra over $\Q$. The coefficient of $t^{\operatorname{rk}
M-r}$ in the characteristic polynomial of $M$ is $(-1)^r\dim X^r$ for
$0\le r\le\operatorname{rk} M$~\cite{OS}. The Heron--Rota--Welsh
conjecture states that
\[
  (\dim X^{r-1})(\dim X^{r+1})\le(\dim X^r)^2\qquad(r\ge1).
\]
Adiprasito, Huh, and Katz proved this inequality by developing Hodge
theory for matroids~\cite[Theorem~9.9(2)]{AHK}. Each graded piece $X^r$ is
a finite-dimensional $W$-module whenever a finite group $W$ acts on $M$ by
automorphisms. Gedeon, Proudfoot, and
Young~\cite[Conjecture~5.3(1)]{GPY} introduced equivariant log-concavity
and conjectured that there exist $W$-equivariant injections
\[
 X^{r-1}\otimes X^{r+1}\lhook\joinrel\longrightarrow X^r\otimes X^r
 \qquad(r\ge1),
\]
with tensor products taken over $\Q$ under the diagonal action of $W$.

A positive sequence $(a_r)$ is log-concave if and only if the ratios
$a_{r+1}/a_r$ are nonincreasing, which implies $a_i a_\ell\le a_j a_k$
whenever $i\le j\le k\le\ell$ and $i+\ell=j+k$. A graded $W$-module
$X=\bigoplus_{r\ge0}X^r$ with finite-dimensional graded pieces is
\emph{strongly equivariantly log-concave} if for every integer $m\ge0$
there exist $W$-equivariant injections
\begin{equation}\label{eq:strong}
 X^i\otimes X^\ell\lhook\joinrel\longrightarrow X^j\otimes X^k
 \qquad (0\le i\le j\le k\le\ell,\quad i+\ell=j+k=m).
\end{equation}
Matherne, Miyata, Proudfoot, and Ramos~\cite[Section~1]{MMPR} called $X$
\emph{strongly equivariantly log-concave in degree $m$} when
\eqref{eq:strong} holds for a given $m$. They conjectured that if $W$ acts
on a matroid of positive rank, then both its ordinary and its reduced
Orlik--Solomon algebras are strongly equivariantly log-concave. They credited
Gedeon, Proudfoot, and Young with the conjecture for the ordinary
algebra~\cite[Conjecture~2.5 and Remark~2.9]{MMPR}.
Rational representations of $W$ are completely reducible, so
\eqref{eq:strong} holds if and only if the multiplicity of each
irreducible $W$-module in $X^a\otimes X^{m-a}$ is nondecreasing for
$0\le a\le\lfloor m/2\rfloor$.

Gedeon, Proudfoot, and Young~\mbox{\cite[Remark~5.8]{GPY}} introduced
strong equivariant log-concavity and showed that the adjacent injections
$X^{r-1}\otimes X^{r+1}\hookrightarrow X^r\otimes X^r$ need not imply
\eqref{eq:strong}. A smaller example is the graded $S_2$-module
$V=V^0\oplus V^1\oplus V^2\oplus V^3$ in which $V^0$ and $V^3$ are each a
direct sum of two trivial modules while $V^1$ and $V^2$ are regular
modules. Both $V^{r-1}\otimes V^{r+1}$ and $V^r\otimes V^r$ are isomorphic
to two copies of the regular representation for $r\in\{1,2\}$. Even so,
$V^0\otimes V^3$ admits no $S_2$-equivariant injection into
$V^1\otimes V^2$ because their $S_2$-invariant subspaces have dimensions
$4$ and $2$, respectively.

Gedeon, Proudfoot, and Young~\cite[Proposition~5.7 and Remark~5.8]{GPY}
proved strong equivariant log-concavity for the Orlik--Solomon algebras
of uniform matroids, and their reduced Orlik--Solomon algebras satisfy it
as well~\cite[Remark~2.9]{MMPR}. Li~\cite{LiMatching,LiClawFree} proved
strong equivariant log-concavity for the permutation representations on
matchings of graphs and on independent sets of claw-free graphs. Gui and
Xiong~\cite[Corollaries~8 and~13]{GuiXiong} proved it for the symmetric
and exterior algebras of the permutation representation of $S_n$ on $n$
letters. Proudfoot, Xu, and Young~\cite[Conjecture~6.5]{PXY} conjectured
strong equivariant log-concavity for the equivariant $Z$-polynomial of
any matroid. Gui~\cite[Conjecture~1]{Gui} conjectured that the cohomology of
the variety of complete flags in $\Complex^n$ is $S_n$-equivariantly
log-concave, with $H^{2r}$ placed in degree $r$.

The \emph{braid matroid} is the graphic matroid of the complete graph on
$[n]=\{1,\ldots,n\}$. We study five graded algebras associated with this
matroid in the notation of Matherne, Miyata, Proudfoot, and
Ramos~\cite[Section~1]{MMPR}. Each carries an action of the symmetric
group $S_n$ by permutation of the $n$ labels. Let $\Conf(n,Y)$ denote the
space of ordered $n$-tuples of distinct points in a topological space $Y$,
and take cohomology with rational coefficients. The first two algebras are
\[
 A_n=H^*(\Conf(n,\Complex)),\qquad B_n=H^*(\Conf(n,\Complex)/\Complex^\times),
\]
where $\Complex^\times$ acts diagonally by scalar multiplication. Here
$A_n$ is the Orlik--Solomon algebra of the braid matroid, and $B_n$ is its
reduced Orlik--Solomon algebra when $n\ge2$. We identify the one-point
compactification of $\R^3$ with $\SU_2$ and place $H^{2r}$ in degree $r$
to define
\[
 C_n=H^{2*}(\Conf(n,\R^3)),\qquad
 D_n=H^{2*}(\Conf(n,\SU_2)/\SU_2),
\]
where $\SU_2$ acts diagonally by left translation. The algebra $C_n$ is
isomorphic to the Cordovil algebra of the oriented braid
matroid~\cite[Remark~2.11]{MMPR}.

The braid arrangement in $\Complex^n$ consists of the hyperplanes
$z_i=z_j$ for $1\le i<j\le n$. We take its Orlik--Terao algebra $\OT_n$
over $\Q$, with generators $e_{ij}=(z_i-z_j)^{-1}$ for $i\ne j$ in
$\Q(z_1,\ldots,z_n)$, each of degree one. Let $M_n$ be the quotient of
$\OT_n$ by the ideal generated by the sums $\sum_{j\ne i}e_{ij}$ for
$i\in[n]$. If we extend scalars to $\Complex$ and double the degrees, we obtain
the algebra and quotient of Moseley, Proudfoot, and
Young~\cite[Section~2.1]{MPY}. As an $S_n$-module, $M_n^r$ is isomorphic to the
intersection cohomology in degree $2r$ of the affine hypertoric variety
of type $A_{n-1}$~\cite[Theorem~A.6 and Remark~A.7]{MMPR}.

The inequalities for dimensions follow immediately from the Hilbert series
$\operatorname{Hilb}(X,t)=\sum_{r\ge0}(\dim X^r)t^r$. For $n\ge2$ we have
\[
 \begin{aligned}
 \operatorname{Hilb}(A_n,t)&=\operatorname{Hilb}(C_n,t)
       =\prod_{j=1}^{n-1}(1+jt),\\
 \operatorname{Hilb}(B_n,t)&=\prod_{j=2}^{n-1}(1+jt),\\
 \operatorname{Hilb}(D_n,t)&=\operatorname{Hilb}(M_n,t)=\prod_{j=1}^{n-2}(1+jt).
 \end{aligned}
\]
Arnol'd~\cite{Arnold} computed the Hilbert series of $A_n$, and for $B_n$
we divide this series by $1+t$. Moseley, Proudfoot, and
Young~\cite[Remarks~2.1 and~2.4]{MPY} recorded the formulas for $M_n$ and
$D_n$ and the equality
$\operatorname{Hilb}(C_n,t)=\operatorname{Hilb}(D_{n+1},t)$. The
coefficients of each polynomial form a log-concave sequence by Newton's
inequalities. Although $A_n$ and $C_n$ share the same Hilbert series,
their characters already differ at $n=2$, where the transposition acts
trivially on $A_2^1$ and by $-1$ on $C_2^1$.

Matherne, Miyata, Proudfoot, and Ramos~\cite[Conjecture~1.6]{MMPR}
conjectured strong equivariant log-concavity for these five algebras. They
verified the conjecture for every integer $n\ge1$ in total degrees at most
$14$ for $A_n$, $B_n$, $C_n$, and $D_n$ and at most $8$ for
$M_n$~\cite[Theorem~1.7]{MMPR}. Pagaria~\cite[Theorem~4.7]{Pagaria}
subsequently proved the graded $S_n$-isomorphism $D_n\cong M_n$
conjectured by Moseley, Proudfoot, and Young~\cite[Conjecture~2.10]{MPY}.
This isomorphism extends the verification to total degrees at most $14$
for $M_n$. We prove the conjecture of Matherne, Miyata, Proudfoot, and
Ramos in all degrees.

\begin{theorem}\label{thm:main}
For every integer $n\ge1$, each of the five algebras $A_n$, $B_n$, $C_n$,
$D_n$, and $M_n$ is strongly equivariantly log-concave as a graded
$S_n$-representation.
\end{theorem}

Following Church, Ellenberg, and
Farb~\cite[Definition~4.1.1]{CEF}, we write $\FI$ for the category of finite sets and
partial injections. A morphism from $S$ to $T$ is an injection from a subset of $S$
into $T$. Write $\mathrm{FI}\subset\FI$ for the subcategory of injections
defined on all of $S$. An $\FI$-module over $\Q$ is a functor from $\FI$
to $\Q$-vector spaces. For a finite set $S$, let $\Conf(S,Y)$ denote the
space of configurations of distinct points in $Y$ indexed by $S$. The
cohomology groups
\[
 A^r(S)=H^r(\Conf(S,\R^2)),\qquad C^r(S)=H^{2r}(\Conf(S,\R^3))
\]
form $\FI$-modules~\cite[Proposition~6.4.2]{CEF}, and we take tensor
products of these modules pointwise.

Let $X=A$ or $C$, and suppose that $0\le i\le j\le k\le\ell$ with
$i+\ell=j+k$. Matherne, Miyata, Proudfoot, and Ramos~\cite[Remark~3.16]{MMPR}
asked whether there is a surjection of $\mathrm{FI}$-modules
$X^j\otimes X^k\twoheadrightarrow X^i\otimes X^\ell$. When $i=0$, the
target is $X^0\otimes X^\ell\cong X^{j+k}$, and the multiplication map
$X^j\otimes X^k\to X^{j+k}$ is surjective because $X$ is generated in
degree one. For $0<i<j$, they doubted that such a surjection exists.
Homan~\cite{Homan} subsequently
conjectured that for $0<i<j$ there is an injection
$X^i\otimes X^\ell\hookrightarrow X^j\otimes X^k$ of $\FI$-modules, and
proved this conjecture for $i+\ell\le19$.

\begin{theorem}\label{thm:natural}
Let $X=A$ or $C$. For $0\le i<j\le k<\ell$ with $i+\ell=j+k$, there is a
split injection of $\FI$-modules
\[
 X^i\otimes X^\ell\lhook\joinrel\longrightarrow X^j\otimes X^k.
\]
\end{theorem}

A left inverse to the injection in Theorem~\ref{thm:natural} is a split
surjection of $\FI$-modules. When we restrict this left inverse to
$\mathrm{FI}$ for $i<j$, and take the identity map for $i=j$, we obtain
the $\mathrm{FI}$-module surjections
$X^j\otimes X^k\twoheadrightarrow X^i\otimes X^\ell$ for $X=A$ and $C$.

\subsection*{Outline of the proof}

By representation stability, a finite computation suffices to verify
either conjecture in any fixed total degree $m$~\cite{Homan,MMPR}.
However, the stabilization range grows with $m$, so we cannot treat all
total degrees in this way. Apart from a few small cases, we prove the
required inequalities simultaneously for all irreducible representations
and all total degrees without decomposing the individual tensor products.

By Pagaria's isomorphism and the relations among the four cohomology
rings, it suffices to prove Theorem~\ref{thm:main} for $B_n$ and $D_n$.
For $n\ge2$ and a permutation with $f$ fixed points, we obtain the graded
traces on $B_n$ and $D_n$ by dividing those on $A_n$ and $C_n$ by $1+t$
and $1+(f-1)t$, respectively. Even division by $1+t$ need not preserve
ordinary log-concavity, so we work directly with $B_n$ and $D_n$.

To prove Theorem~\ref{thm:natural} we consider tensors of \emph{full
support} in $A_n\otimes A_n$ and $C_n\otimes C_n$, namely those that
vanish whenever we delete any label. It suffices to find $S_n$-equivariant
injections on these subspaces for all $n\ge0$. Consider either of these
subspaces or one of the tensor squares $B_n\otimes B_n$ and $D_n\otimes
D_n$. For an irreducible $S_n$-module $V$, let $c_a$ be its multiplicity
in bidegree $(a,m-a)$. By symmetry $c_a=c_{m-a}$, so the coefficient of
$s_{(m-a,a)}(u,v)$ in $\sum_{j=0}^m c_j u^jv^{m-j}$ is $c_a-c_{a-1}$ for
$1\le a\le\lfloor m/2\rfloor$. Thus both theorems reduce to Schur
positivity in two variables.

Both $A_n$ and $C_n$ decompose as direct sums over the set partitions of
$[n]$. The summands in their tensor squares are thus indexed by pairs
$(\pi,\pi')$ of partitions. We represent such a pair by a bipartite
multigraph $\Gamma$. The black vertices are the blocks of $\pi$ and the
white vertices are the blocks of $\pi'$. For each label $j\in[n]$ there is
an edge joining the two blocks containing $j$. A partition with $k$ blocks
occurs in degree $n-k$. Thus in total degree $m$ the graph has $n$ edges
and $2n-m$ vertices. The \emph{index} of $\Gamma$ is
\[
 g=m-n=|E(\Gamma)|-|V(\Gamma)|.
\]
On each tree component this difference is $-1$, and on every other
connected component it is nonnegative. Thus $\Gamma$ has at least $n-m$
tree components when $m<n$. A component with just one edge corresponds to
a common singleton block. We obtain the subspace of full support by
omitting all summands with such a component.

After we twist $A_n\otimes A_n$ by $\sgn_n$, the representations of the
stabilizer on a single tree are the same for $A_n$ and $C_n$. On a forest
they still differ by the sign of the permutation of its trees. In each
case, the quotient of the generating series for the tensor square by the
corresponding series for forests is the series for graphs without tree
components. To recover the subspace of full support, we multiply instead
by the series for forests whose trees each have at least two edges.

We divide the corresponding series for $\sgn_n\otimes B_n\otimes B_n$ with
$n\ge2$ and $D_n\otimes D_n$ with $n\ge1$ by the same two series for
forests. The two quotients need not be Schur positive in low degrees. For
instance, the term of degree zero on two labels in the quotient for $D_n$
is $-\sgn_2$. When we multiply back by the series for forests in total
degree $m<n$, we group together the terms with fewer than $n-m$ trees. By
Pieri's rule we can express their sum in terms of Schur functions indexed
by hooks.

For these hooks we prove a positivity result for the free Lie algebra with
two compatible brackets. Two Lie brackets are \emph{compatible} if every
linear combination of them is a Lie bracket~\cite[Section~1]{GDL}. Let
$h_q(u,v)$ denote the complete homogeneous symmetric polynomial of degree
$q$. We use square brackets for plethysm, with the $j$th Adams operation
sending $u$ to $u^j$ and $v$ to $v^j$. The variables $\mathbf x$ record
the action of the symmetric group on labels. We write $F\succeq0$ if $F$
is a nonnegative integral combination of the products $s_\lambda(\mathbf
x)s_\mu(u,v)$ in each degree, where $\mu$ has at most two parts.

\begin{theorem}\label{thm:hook-positive}
Let $L$ be the Frobenius series of the multilinear parts of the free Lie
algebra with two compatible Lie brackets of weights $u$ and $v$. For all
integers $r,c\ge1$, we have
\[
 \sum_{q\ge0}(-1)^q h_q(u,v)s_{(r,1^{q+c-1})}[L]\succeq0.
\]
\end{theorem}

On $n$ labels only the terms with $r+q+c-1\le n$ occur. We realize the sum
as the Euler characteristic of a chain complex $K_\bullet^{r,c}$ and prove
exactness in positive degrees using the basis of bicolored combs due to
Bershtein, Dotsenko, and Khoroshkin~\cite{BDK}. Thus the alternating sum
is the Frobenius series of the zeroth homology. We need only $r=1$ or
$c=1$ in our reductions, whereas $K_\bullet^{r,c}$ is exact in positive
degrees for all $r,c\ge1$.

For $r=c=1$ the sum equals $p_1(\mathbf x)$, as in the inversion formula
of Gonz\'alez D'Le\'on~\cite[Theorem~1.8]{GDL} for two weights. Let
$\mathcal T$ be the common series for trees and let $W$ be the part of
index $-1$ in the quotient for $D_n$. If we replace $L$ by $\mathcal T$ in
the sum for $r=c=1$, we obtain precisely $W$. Hence $\mathcal T=L[W]$ by
plethystic inversion. If $W\succeq0$, we may substitute $p_j[W]$ for each
power sum $p_j(\mathbf x)$ in Theorem~\ref{thm:hook-positive} and deduce
Schur positivity of the grouped terms for $D_n$. For $B_n$ we use a
divided difference to account for the tree with one edge. The series for
graphs without tree components in $A_n\otimes A_n$ and $C_n\otimes C_n$
are likewise expressed in terms of these two quotients. Both
Theorem~\ref{thm:main} and Theorem~\ref{thm:natural} thus reduce to Schur
positivity of the two quotients in total degrees $m\ge n-1$.

In this range we consider the coefficients of each quotient on $n$ labels
in the Schur basis in $u$ and $v$. Each coefficient is the Frobenius
characteristic of a virtual character $\varphi$ of $S_n$. Since
$|\chi(w)|\le\chi(1)$, every irreducible character $\chi$ of $S_n$
satisfies $\langle\varphi,\chi\rangle>0$ whenever
\[
 \varphi(1)>\sum_{1\ne w\in S_n}|\varphi(w)|.
\]
This condition is independent of $\chi$, so we need not evaluate any
irreducible characters away from the identity. We prove the inequality
except in certain boundary and small cases, which we treat separately.
For permutations with at least two fixed points we use recurrences in the
number of fixed points to argue by induction on $n$. To bound the sum over
permutations with at most one fixed point, we use the bilinear generating
function for Charlier polynomials in the form given by Gessel and
Jayawant~\cite[Eq.~(3)]{GJ}. We apply this formula separately to each
cycle length. In the logarithm of the resulting series the terms of
negative index come from trees. We can thus separate the forest factor and
estimate the contribution of graphs without tree components.

This paper is organized as follows. We recall the relations among the five
graded representations and reduce Theorem~\ref{thm:natural} to tensors of
full support in Section~\ref{sec:characters}. In Section~\ref{sec:Dtrees}
we derive the generating function for forests by associating a bipartite
multigraph with each pair of set partitions. We prove
Theorem~\ref{thm:hook-positive} in Section~\ref{sec:hooks} and use it to
reduce Theorems~\ref{thm:main} and~\ref{thm:natural} to
Proposition~\ref{thm:remainderD}. In Sections~\ref{sec:fixed}
and~\ref{sec:fixed-induction} we treat permutations with at least two
fixed points by induction. Finally, we use Charlier polynomials in
Sections~\ref{sec:few-fixed-points} and~\ref{sec:all-exponents} to bound
the sum over permutations with at most one fixed point.

\section{The five algebras and their characters}\label{sec:characters}

Throughout the paper, two variables $u$ and $v$ record the degrees of the
two tensor factors, so the existence of equivariant injections reduces to
Schur positivity in $u$ and $v$.

\subsection{Presentations and the action on labels}\label{sec:graph}

Let $S$ be a finite set of labels. We treat $A(S)$ and $C(S)$ together by
taking $(X,d)=(A,2)$ or $(C,3)$, so that
\[
 X^r(S)=H^{(d-1)r}(\Conf(S,\R^d)).
\]
For distinct labels $i,j\in S$, consider the map
\[
  \Conf(S,\R^d)\longrightarrow S^{d-1},\qquad
  (y_s)_{s\in S}\longmapsto \frac{y_i-y_j}{\|y_i-y_j\|}.
\]
The pullbacks $x_{ij}\in X^1(S)$ of the orientation class of $S^{d-1}$
generate $X(S)$ as a $\Q$-algebra~\cite[Section~2.5]{Kallel}. By graded commutativity we have
$x_{ij}x_{kl}=(-1)^{d-1}x_{kl}x_{ij}$, since the generators have
cohomological degree $d-1$. We compose the map to $S^{d-1}$ with the
antipodal map of degree $(-1)^d$ when we interchange $i$ and $j$.
Matherne, Miyata, Proudfoot, and Ramos~\cite[Remark~1.2 and Theorems~A.1
and~A.3]{MMPR} gave the remaining defining relations of $X(S)$ as
\[
  x_{ji}=(-1)^d x_{ij},\qquad x_{ij}^2=0,\qquad
  x_{ij}x_{jk}+x_{jk}x_{ki}+x_{ki}x_{ij}=0,
\]
for distinct indices in $S$.

A partial injection $f$ from $S$ to $S'$ with domain $I\subseteq S$ acts
on the generators by
\[
 x_{ij}\longmapsto
 \begin{cases}
  x_{f(i)f(j)}&i,j\in I,\\
  0&\text{otherwise}.
 \end{cases}
\]
Church, Ellenberg, and Farb~\cite[Remark~4.1.3 and Proposition~6.4.2]{CEF}
associated with the inverse partial injection $f^{-1}$ with domain $f(I)$ a
homotopy class of maps $\Conf(S',\R^d)\to\Conf(S,\R^d)$ and defined the
$\FI$-action on $X$ by pullback on cohomology. To
check this formula, recall that $x_{ij}$ is pulled back along the
forgetful map induced by $\{i,j\}\hookrightarrow S$. The composite of this
inclusion with $f$ maps $\{i,j\}$ bijectively onto $\{f(i),f(j)\}$ when
$i,j\in I$, and otherwise factors through a set of size at most one where
$X^1$ vanishes. We have $X(\varnothing)=\Q$ concentrated in degree zero.

At $d=2$ and $S=[n]$ we recover Arnol'd's presentation of
$A_n$~\cite{Arnold} with $x_{ij}=x_{ji}$ and $x_{ij}x_{kl}=-x_{kl}x_{ij}$.
For $n\ge2$ we identify $B_n$ with the subalgebra of $A_n$ generated in
degree one by all differences of two generators, which yields the
$S_n$-equivariant decomposition~\cite[Remarks~2.6 and~2.7]{MMPR}
\begin{equation}\label{eq:reduced}
  A_n^r\cong B_n^r\oplus B_n^{r-1},\qquad B_n^{-1}=0,
\end{equation}
where the copy of $B_n^{r-1}$ inside $A_n^r$ is
$\bigl(\sum_{i<j}x_{ij}\bigr) B_n^{r-1}$.

We view $S_n$ as the stabilizer of $n+1$ in $S_{n+1}$ and write
$\Res^{S_{n+1}}_{S_n}$ for restriction to this subgroup. For $n\ge1$, we
have two isomorphisms of graded $S_n$-modules,
\begin{equation}\label{eq:restrict}
  C_n\cong\Res^{S_{n+1}}_{S_n}D_{n+1},\qquad M_n\cong D_n.
\end{equation}
Moseley, Proudfoot, and Young~\cite[Proposition~2.3]{MPY} established the
first isomorphism by fixing the last point of a configuration in $\SU_2$
to be $1$ via left translation. The first $n$ points then form an ordered
configuration in $\SU_2\setminus\{1\}\cong\R^3$.
Pagaria~\cite[Theorem~4.7]{Pagaria} proved the second isomorphism by
comparing characters, and both isomorphisms hold over $\Q$ because the
Specht modules are absolutely irreducible over $\Q$.

\subsection{Two quotients of graded characters}\label{sub2.2}

It suffices to prove Theorem~\ref{thm:main} for $B_n$ and $D_n$ when
$n\ge2$. Indeed, \eqref{eq:restrict} identifies $M_n$ with $D_n$ and
yields the injections for $C_n$ by restriction from $D_{n+1}$. Moreover,
\eqref{eq:reduced} identifies $A_n$ as the tensor product of $B_n$ with
the exterior algebra of a trivial line, and strong equivariant
log-concavity is preserved under tensor products~\cite[Proposition~2.3 and
Remark~2.7]{MMPR}. All five algebras are concentrated in degree zero when
$n=1$. To see this for $B_1$, write $[z]$ for the $\Complex^\times$-orbit
of $z\in\Complex$ and note that $([z],s)\mapsto[(1-s)z]$ for $0\le s\le1$
contracts $\Complex/\Complex^\times$ to $[0]$.

The graded trace of a permutation $w\in S_n$ on a finite-dimensional
graded $S_n$-module $X$ is the polynomial
$X(w,t)=\sum_{r\ge0}\operatorname{tr}(w\mid X^r)t^r$. If $n\ge2$ and $w$
has $f$ fixed points, then
\begin{equation}\label{eq:divisions}
 B_n(w,t)=\frac{A_n(w,t)}{1+t},\qquad
 D_n(w,t)=\frac{C_n(w,t)}{1+(f-1)t}.
\end{equation}
The formula for $B_n$ follows from \eqref{eq:reduced}, while the formula
for $D_n$ follows from the isomorphism $C_n\cong D_n\otimes W_n$ of
Moseley, Proudfoot, and Young~\cite[Proposition~2.5]{MPY}. Here $W_n$ consists of a
trivial line in degree zero and the standard representation in degree one,
on which $w$ has trace $f-1$ since its trace on $\Q^n$ is $f$.

Division by $1+t$ need not preserve log-concavity of the coefficients,
even when all coefficients are positive integers. For example, the
polynomial
\[
  (1+t)(1+t+2t^2+t^3+t^4)=1+2t+3t^2+3t^3+2t^4+t^5
\]
has log-concave coefficients, whereas the coefficients of the second
factor fail the inequality in degree one since $1^2<1\cdot2$. Thus we
establish strong equivariant log-concavity directly for $B_n$ and $D_n$.

\subsection{Schur positivity in two variables}\label{sub2.3}

Let $W$ be a finite group. As in Gedeon, Proudfoot, and
Young~\cite[Section~2]{GPY}, write $\Rep(W)$ for the semiring of
isomorphism classes of finite-dimensional rational $W$-modules and
$\VRep(W)$ for its Grothendieck ring. Let $[V]$ denote the class of a
$W$-module $V$. Addition and multiplication in $\Rep(W)$ correspond to
direct sum and tensor product, respectively. Every element of $\VRep(W)$
is a formal difference of two classes in $\Rep(W)$.

We follow Macdonald~\cite[Ch.~I]{Macdonald} for notation and standard
facts about symmetric functions. For a graded $W$-module $X$ set
$X(t)=\sum_r[X^r]t^r$, so that the coefficient of $u^av^b$ in
$X(u)\otimes X(v)$ is $[X^a\otimes X^b]$. Given a partition $\lambda$ with
at most two parts, let $s_\lambda(u,v)$ denote the associated Schur
polynomial. A symmetric polynomial in $u,v$ with coefficients in
$\VRep(W)$ is \emph{Schur positive} if every coefficient in its Schur
expansion belongs to $\Rep(W)$. We write $F\succeq G$ if $F-G$ is Schur
positive.

\begin{lemma}\label{lem:schur}
A finite-dimensional graded representation $V$ of $W$ is strongly
equivariantly log-concave if and only if $V(u)\otimes V(v)$ is Schur
positive.
\end{lemma}

\begin{proof}
Set $h_j(u,v)=\sum_{a=0}^j u^av^{j-a}$ for $j\ge0$ and $h_j(u,v)=0$ for
$j<0$. Let $F=\sum_{a=0}^d c_a u^av^{d-a}$ be a homogeneous symmetric
polynomial of degree $d$ with coefficients in $\VRep(W)$. We expand $F$
using $s_{(d-i,i)}(u,v)=(uv)^ih_{d-2i}(u,v)$ as
\begin{equation}\label{eq:binary}
 F=\sum_{i=0}^{\lfloor d/2\rfloor}(c_i-c_{i-1})s_{(d-i,i)}(u,v),\qquad c_{-1}=0,
\end{equation}
since the coefficient of $u^av^{d-a}$ on the right-hand side is
$\sum_{i=0}^{\min(a,d-a)}(c_i-c_{i-1})=c_a$.

Each coefficient $c_i$ in total degree $d$ of $V(u)\otimes V(v)$ equals
$[V^i\otimes V^{d-i}]$, and $c_0$ already belongs to $\Rep(W)$. Since
$\Q[W]$ is semisimple, for $1\le i\le\lfloor d/2\rfloor$ the difference
$c_i-c_{i-1}$ lies in $\Rep(W)$ if and only if there exists a
$W$-equivariant injection
\[
 V^{i-1}\otimes V^{d-i+1}\lhook\joinrel\longrightarrow V^i\otimes V^{d-i}.
\]
We obtain all the injections required in \eqref{eq:strong} by composing these maps.
\end{proof}

When $F$ in \eqref{eq:binary} is Schur positive, we choose $W$-modules
$Y_i$ with $[Y_i]=c_i-c_{i-1}$ and realize $F$ as the character of a
polynomial $\GL_2(\Q)$-module with a commuting action of $W$, namely
\[
 \bigoplus_{0\le 2i\le d}Y_i\otimes(\det)^i\otimes\Sym^{d-2i}\Q^2.
\]
The characters of $\det$ and $\Sym^j\Q^2$ on diagonal matrices with
entries $u$ and $v$ are $uv$ and $h_j(u,v)$. In this realization we can
take symmetric and exterior powers with both group actions. For the
symmetric algebra, Gui and Xiong~\cite[Remark~10]{GuiXiong} related the
difference of adjacent tensor products to a primitive subspace of a
Lefschetz operator.

Now specialize to $W=S_n$, and write $\lambda\vdash n$ when $\lambda$ is a
weakly decreasing sequence of positive integers with sum $|\lambda|=n$.
The unique partition of zero is empty, and $j^a$ denotes $a$ parts equal
to $j$. Under the Frobenius characteristic map $\ch$, the class of the
irreducible Specht module $V_\lambda$ corresponds to the Schur function
$s_\lambda=s_\lambda(\mathbf{x})$ in a set of variables
$\mathbf{x}=(x_1,x_2,\ldots)$ independent of $u$ and $v$. Once we apply
$\ch$ in every bidegree, Schur positivity means that all coefficients in
the basis $s_\lambda s_{(a,b)}(u,v)$ are nonnegative integers. We write
$[s_\lambda]F$ for the coefficient of $s_\lambda$ in $F$, and $[u^av^b]F$
for that of $u^av^b$, with the analogous notation in other bases.

To illustrate \eqref{eq:binary}, consider the multiplicity of the sign
representation of $S_5$ in $A_5^a\otimes A_5^{4-a}$. These multiplicities
for $a=0,\ldots,4$ are $0,3,8,3,0$, so the coefficient of $s_{(1^5)}$ in
total degree four is
\[
 3uv^3+8u^2v^2+3u^3v=3s_{(3,1)}(u,v)+5s_{(2,2)}(u,v).
\]
For $C_5$, the corresponding multiplicities are $0,5,11,5,0$, as we
compute in Subsection~\ref{sub3.2}, and the resulting polynomial in $u$
and $v$ expands as $5s_{(3,1)}(u,v)+6s_{(2,2)}(u,v)$.

To recover character values, we expand in the power sums
$p_j=\sum_{i\ge1}x_i^j$ for $j\ge1$. Let $m_j$ be the number of cycles of
length $j$ in a permutation of cycle type $\rho$. By the Frobenius
formula, an $S_n$-module $V$ has characteristic
\[
 \ch V=\sum_{\rho\vdash n}\frac{\chi_V(\rho)}{\mathfrak z_\rho}p_\rho,
 \qquad
 p_\rho=\prod_{j\ge1}p_j^{m_j},\qquad
 \mathfrak z_\rho=\prod_{j\ge1}j^{m_j}m_j!
 \quad\bigl(\rho=(1^{m_1}2^{m_2}\cdots)\bigr),
\]
where $\chi_V(\rho)$ is the trace of a permutation of type $\rho$ on $V$
and $\mathfrak z_\rho$ is the order of its centralizer. We abbreviate
$\chi_{V_\lambda}$ to $\chi^\lambda$. Two $S_n$-modules $V$ and $V'$
satisfy $\ch(V\otimes V')=\ch V*\ch V'$ under the internal product $*$,
whereas ordinary multiplication of symmetric functions corresponds to
induction from $S_k\times S_\ell$ to $S_{k+\ell}$ on disjoint sets of
labels.

The complete homogeneous and elementary symmetric functions $h_r=s_{(r)}$
and $e_r=s_{(1^r)}$ in $\mathbf{x}$ are the Frobenius characteristics of
the trivial and sign representations of $S_r$, respectively, with
$h_0=e_0=1$. We distinguish $h_j$ in $\mathbf{x}$ from $h_j(u,v)$ in the
grading variables. Pieri's rule~\cite[Ch.~I, (5.16)--(5.17)]{Macdonald}
applies in both sets of variables, with the convention that
$s_\lambda(u,v)=0$ whenever $\lambda$ has more than two parts.

\subsection{Partial injections and support}\label{sec:full-support}

Neither factor of $x_{12}\otimes x_{23}$ on $\{1,2,3\}$ involves all three
labels, yet the tensor vanishes whenever any label is deleted. We use the
classification of $\FI$-modules to isolate tensors of full support.

Let $V$ be an $\FI$-module. Given a finite set $S$ and $s\in S$, let
$\pi_s\in\operatorname{End}_\Q(V(S))$ be the map induced by the partial
identity on $S\setminus\{s\}$, and set
\[
 V^\circ(S)=\bigcap_{s\in S}\ker\pi_s .
\]
The maps $\pi_s$ for $s\in S$ are commuting idempotents. Given a subset
$T\subseteq S$, the idempotent
\[
 e_T=\prod_{s\in T}(1-\pi_s)\prod_{s\in S\setminus T}\pi_s
\]
projects onto the copy of $V^\circ(T)$ in $V(S)$ induced by
$T\hookrightarrow S$, since the second product projects onto the image of
$V(T)$ and the first projects onto $\bigcap_{s\in T}\ker\pi_s$. The
idempotents $e_T$ are pairwise orthogonal and satisfy $\sum_{T\subseteq
S}e_T=1$. We thus obtain the decomposition of Church, Ellenberg, and
Farb~\cite[Example~4.1.4 and Theorem~4.1.5]{CEF}
\[
 V(S)\cong\bigoplus_{T\subseteq S}V^\circ(T).
\]
A partial injection $f$ from $S$ to $S'$ with domain $I$ acts via $V(f)$
by mapping $V^\circ(T)$ isomorphically onto $V^\circ(f(T))$ if $T\subseteq
I$, and by zero otherwise. The sum of the images of $V(U)\to V(S)$ over
all proper subsets $U\subsetneq S$ equals $\bigoplus_{T\subsetneq
S}V^\circ(T)$ in this decomposition. Hence the composite
$V^\circ(S)\hookrightarrow V(S)\twoheadrightarrow H_0(V)(S)$ onto the
quotient $H_0(V)(S)$ studied by Homan~\cite{Homan} is an isomorphism,
natural under bijections.

Now let $V'$ be a second $\FI$-module, and suppose we are given
$S_n$-equivariant injections $\phi_n\colon
V^\circ([n])\hookrightarrow(V')^\circ([n])$ for all $n\ge0$. Each
injection $\phi_n$ admits an $S_n$-equivariant left inverse
$\rho_n\colon(V')^\circ([n])\to V^\circ([n])$ with
$\rho_n\circ\phi_n=\operatorname{id}_{V^\circ([n])}$ because $\Q[S_n]$ is
semisimple. For an $n$-element subset $T\subseteq S$, pick a bijection
$\sigma\colon[n]\to T$ and set
\[
 \phi_T=V'(\sigma)\circ\phi_n\circ V(\sigma)^{-1},\qquad
 \rho_T=V(\sigma)\circ\rho_n\circ V'(\sigma)^{-1}.
\]
Both maps are independent of $\sigma$ by $S_n$-equivariance and satisfy
$\rho_T\circ\phi_T=\operatorname{id}_{V^\circ(T)}$. A partial injection
$f\colon S\to S'$ with domain $I$ relabels the $T$-summands via the
bijection $f|_T\colon T\to f(T)$ when $T\subseteq I$ and annihilates them
when $T\not\subseteq I$. Hence $\phi(S)=\bigoplus_{T\subseteq S}\phi_T$
and $\rho(S)=\bigoplus_{T\subseteq S}\rho_T$ define morphisms
$\phi\colon V\to V'$ and $\rho\colon V'\to V$ of $\FI$-modules with
$\rho\circ\phi=\operatorname{id}_V$.

Take $V=X^a\otimes X^b$, where $X$ is a graded $\FI$-module with
finite-dimensional values and $X_n=X([n])$. The subsets $T\subseteq[n]$ of
size $n-r$ form one $S_n$-orbit, and the second factor of the stabilizer
$S_{n-r}\times S_r$ of $[n-r]$ acts trivially on $V^\circ([n-r])$. The
induced representation on that orbit has Frobenius characteristic
$h_r\ch(V^\circ([n-r]))$. We sum over $0\le r\le n$ and $n,a,b\ge0$
with weight $u^av^b$. After division by $\sum_{r\ge0}h_r$ we find
\[
 \mathcal U_X=\sum_{n,a,b\ge0}\ch\bigl((X^a\otimes X^b)^\circ([n])\bigr)\,u^av^b
 =\frac{\sum_{n\ge0}\ch\bigl(X_n(u)\otimes X_n(v)\bigr)}{\sum_{r\ge0}h_r},
\]
where $\sum_{r\ge0}h_r$ is invertible as a formal power series in
$\mathbf{x}$ since $h_0=1$. The involution $x\otimes y\mapsto y\otimes x$
restricts to an isomorphism $(X^a\otimes X^b)^\circ([n])\cong(X^b\otimes
X^a)^\circ([n])$, so \eqref{eq:binary} applies in each size $n$ and total
degree $a+b$. Theorem~\ref{thm:natural} for $0\le i<j\le k<\ell$ thus
reduces via \eqref{eq:binary} to Schur positivity of $\mathcal U_A$ and
$\mathcal U_C$.

\section{Pairs of partitions and their graphs}\label{sec:Dtrees}

We factor the generating series for $A_n\otimes A_n$ and $C_n\otimes C_n$
according to the tree components of the bipartite graphs in the
introduction. The \emph{index} of a finite graph is the number of edges
minus the number of vertices. A pair of partitions of $[n]$ in total
degree $m$ has $2n-m$ blocks in all. Hence the associated graph has $n$
edges and $2n-m$ vertices, and its index is $g=m-n$. The index is additive
on connected components. Each tree has index $-1$ and every other
connected graph has index at least zero. Thus at least $n-m$ components
are trees if $m<n$.

\subsection{The characters of the tensor squares}\label{sub:squares}

The tensor $x_{12}\otimes1$ on $[2]$ corresponds to a path with two edges.
The transposition $(12)$ fixes this tensor in $A_2\otimes A_2$ and negates
it in $C_2\otimes C_2$. More generally, for a tree the two representations
of the stabilizer differ by the sign of the permutation of its edges, as
we prove in Subsection~\ref{sub3.1}. Accordingly, we tensor $A_n\otimes
A_n$ and $B_n\otimes B_n$ with the sign representation $\sgn_n$ of $S_n$.
The corresponding involution on symmetric functions is given by
\[
 \iota(p_b)=(-1)^{b-1}p_b,\qquad \iota(s_\lambda)=s_{\lambda'},
\]
where $\lambda'$ is conjugate to $\lambda$. Since $\iota$ permutes the
Schur functions, Schur positivity is invariant under $\iota$.

Write $\Phi(X_n)=\ch(X_n(u)\otimes X_n(v))$ and $z=p_1$.
Table~\ref{tab:cases} defines the generating series for the two quotients
in \eqref{eq:divisions} with $\eps=1$ for $D_n$ and $\eps=-1$ for $B_n$,
where
\[
  \sigma=u+v,\qquad \tau=uv,\qquad
  P=(1-\eps u)(1-\eps v),\qquad \kappa=(1+\eps)/2.
\]
By Lemma~\ref{lem:schur} and Subsection~\ref{sub2.2},
Theorem~\ref{thm:main} reduces to Schur positivity of $\mathcal D^+$ for
$\eps=\pm1$.

\begin{table}[!ht]
\centering
\caption{Series for the graded characters.}\label{tab:cases}
\smallskip
$\displaystyle
\begin{array}{cccc}
  \toprule
  \eps&\mathcal C&\mathcal D^+&\mathcal D\\
  \midrule
  1 & 1+\sum_{n\ge1}\Phi(C_n)& \sum_{n\ge1}\Phi(D_n)&
      \mathcal D^++1/P\\\addlinespace[3pt]
 -1 & 1+\sum_{n\ge1}\iota(\Phi(A_n))&\sum_{n\ge2}\iota(\Phi(B_n))&
      \mathcal D^++(1+z)/P\\
 \bottomrule
\end{array}
$
\end{table}

The extra terms in $\mathcal D$ extend \eqref{eq:divisions} to $n=0$ and
$n=1$. The exponent of $z$ in the power sum of a permutation equals the
number $f$ of fixed points. We divide by $(1+(f-1)u)(1+(f-1)v)$ for $D_n$
and by $(1+u)(1+v)$ for $B_n$, so both cases satisfy
\[
 [z^f]\mathcal C=
 \bigl(1+(\kappa f-\eps)u\bigr)\bigl(1+(\kappa f-\eps)v\bigr)
 [z^f]\mathcal D\qquad(f\ge0).
\]
The constant term of $\mathcal D$ in $\mathbf x$ is $1/P$, while in degree
one in $\mathbf x$ the series for $D_n$ already contains $z$ from $D_1$
and that for $B_n$ adds $z/P$.

\subsection{The contribution of the trees}\label{sub3.1}

Fix a total order on $[n]$. As shown by
Knudsen~\cite[Corollary~3.1.4]{Knudsen}, the monomials
\[
 x_{r_1s_1}\cdots x_{r_ks_k},\qquad r_i<s_i,\qquad s_1<\cdots<s_k,
\]
including the empty product in degree zero, form a basis of both $A_n$
and $C_n$. The edges $\{r_i,s_i\}$ form a forest on $[n]$, since
otherwise the largest vertex on a cycle would occur twice among
$s_1,\ldots,s_k$. Let $\pi$ be the partition of $[n]$ into the connected
components of this forest, including isolated vertices.

Write $X_\pi$ for $X\in\{A,C\}$ to denote the span of the monomials in
this basis with partition $\pi$. For $A_n$, Hersh, Reiner, and
Sam~\cite[Appendix~A.1]{HR} gave this decomposition. This subspace does
not depend on the chosen linear order for either $A_n$ or $C_n$. The
edges in each term of the
three-term relation in Subsection~\ref{sec:graph} form a tree on the same
three vertices and retain the same connected components after
multiplication by any monomial. The defining relations are thus
homogeneous with respect to set partitions under the join, so $X_\pi$ is
spanned by all monomials with partition $\pi$ and satisfies
$wX_\pi=X_{w\pi}$ for $w\in S_n$. Moreover, $X_n$ is spanned by the subspaces $X_\pi$, and the monomials in
this basis of $X_\pi$ come from choosing one monomial in the basis of
$X^{|S|-1}(S)$ for each block $S$ of $\pi$. Thus
\[
 X_n=\bigoplus_\pi X_\pi,\qquad
 X_\pi\cong\bigotimes_{S\in\pi}X^{|S|-1}(S)
 \quad\text{in degree }n-|\pi|,
\]
where two factors of degrees $i$ and $j$ interchange with sign $(-1)^{ij}$
when $X=A$.

Two graphs are associated with each tensor of monomials in the basis,
taking the labels as vertices in the first graph and as edges in the
second. The union of the two forests for $x_{12}\otimes x_{23}$ on $[4]$
consists of the path on $1$, $2$, and $3$ and the isolated vertex $4$,
while the second graph is the bipartite graph $\Gamma$ of the partitions
\[
 \pi=\{1,2\}\mid\{3\}\mid\{4\},\qquad
 \pi'=\{1\}\mid\{2,3\}\mid\{4\}.
\]

\begin{center}
\small
\setlength{\unitlength}{1pt}
\begin{picture}(268,29)(-12,-14)
 \multiput(2.5,0)(48,0){3}{\line(1,0){43}}
 \put(198.5,0){\line(1,0){43}}
 \put(0,0){\circle{5}}     \put(48,0){\circle*{5}}
 \put(96,0){\circle{5}}    \put(144,0){\circle*{5}}
 \put(196,0){\circle*{5}}  \put(244,0){\circle{5}}
 \put(24,7){\makebox(0,0){$1$}}  \put(72,7){\makebox(0,0){$2$}}
 \put(120,7){\makebox(0,0){$3$}} \put(220,7){\makebox(0,0){$4$}}
 \put(0,-10){\makebox(0,0){$\{1\}$}}   \put(48,-10){\makebox(0,0){$\{1,2\}$}}
 \put(96,-10){\makebox(0,0){$\{2,3\}$}} \put(144,-10){\makebox(0,0){$\{3\}$}}
 \put(196,-10){\makebox(0,0){$\{4\}$}} \put(244,-10){\makebox(0,0){$\{4\}$}}
\end{picture}
\end{center}
The black and white vertices of $\Gamma$ are the blocks of $\pi$ and
$\pi'$, respectively, and an edge labeled $j$ joins the two blocks
containing $j$ for each label $j\in[n]$. We allow parallel edges and count
two such edges as a cycle.

In either graph two labels lie in the same component precisely when there
is a chain of intersecting blocks of $\pi$ and $\pi'$ joining them. Thus
the components correspond to the blocks of the join $\rho=\pi\vee\pi'$,
which in our example is $\{1,2,3\}\mid\{4\}$.

Set $r=|\rho|$ and count an edge twice in the union whenever it appears in
both forests. A tensor of total degree $m$ gives the counts
\[
 \begin{array}{lccc}
   &\text{vertices}&\text{edges}&\text{components}\\ \midrule
 \text{union of the forests}&n&m&r\\
 \text{bipartite graph }\Gamma &|\pi|+|\pi'|=2n-m&n&r
 \end{array}.
\]
The two graphs have the same index $m-n$, and each is a forest if and only
if $m=n-r$.

Assume now that $\Gamma$ is a forest, and let $v_1,\ldots,v_n$ be the
standard basis of $\Q^n$. Equip the tensor product
$A_n\otimes\bigwedge\Q^n$ with componentwise multiplication
$(a\otimes\alpha)(b\otimes\beta)=ab\otimes(\alpha\wedge\beta)$, without
Koszul signs between the two factors, and set $\widetilde
x_{ij}=x_{ij}\otimes(v_i-v_j)$ for distinct $i,j\in[n]$. Since
$x_{ji}=x_{ij}$ and $x_{ij}^2=0$ in $A_n$, we have $\widetilde
x_{ji}=-\widetilde x_{ij}$ and $\widetilde x_{ij}^2=0$. The elements
$\widetilde x_{ij}$ commute because both $x_{ij}$ and $v_i-v_j$
anticommute. For distinct $i,j,k\in[n]$ we have
$(v_i-v_j)+(v_j-v_k)+(v_k-v_i)=0$ and hence
\[
 (v_i-v_j)\wedge(v_j-v_k)=(v_j-v_k)\wedge(v_k-v_i)=(v_k-v_i)\wedge(v_i-v_j),
\]
so the three-term relation in $A_n$ carries over to the elements
$\widetilde x_{ij}$. Hence $x_{ij}\mapsto\widetilde x_{ij}$ defines an
$S_n$-equivariant homomorphism $C_n\to A_n\otimes\bigwedge\Q^n$ of
$\Q$-algebras.

Apply this homomorphism to each factor and multiply the two exterior
factors. For example, the image of $x_{12}\otimes x_{23}$ on $[4]$ is
\[
 (x_{12}\otimes x_{23})\otimes\bigl((v_1-v_2)\wedge(v_2-v_3)\bigr),
\]
where $v_1-v_2$ and $v_2-v_3$ span the subspace $a_1+a_2+a_3=a_4=0$ of
$\Q^4$. In general, the union is a forest with $m=n-r$ edges. The
differences $v_i-v_j$ along its edges span
\[
 L_\rho=\ker\bigl(\Q^n\longrightarrow\Q^\rho\bigr),
\]
where the map sums the coordinates on each block of $\rho$. Whenever $i$
and $j$ lie in the same block of $\rho$, we can write $v_i-v_j$ as a
signed sum of differences along the unique path from $i$ to $j$. Since
$\dim L_\rho=n-r=m$, the $m$ differences form a basis and their exterior
product spans $\det L_\rho$.

Thus each tensor in the chosen basis of $C_\pi\otimes C_{\pi'}$ maps to
the corresponding tensor in $A_\pi\otimes A_{\pi'}$ tensored with a
nonzero vector in $\det L_\rho$. The stabilizer of $(\pi,\pi')$ in $S_n$
acts through the isomorphisms of representations
\[
 C_\pi\otimes C_{\pi'}\cong A_\pi\otimes A_{\pi'}\otimes\det L_\rho,
 \qquad
 \det L_\rho\cong\sgn_n\otimes\det\Q^\rho,
\]
where the second isomorphism comes from $0\to L_\rho\to\Q^n\to\Q^\rho\to0$
and $(\det\Q^\rho)^*\cong\det\Q^\rho$. The two representations differ
after the twist by $\sgn_n$ in Table~\ref{tab:cases} only by the sign
$\det\Q^\rho$ of the permutation of the $r$ trees. This character is
trivial when $r=1$, so the induced $S_n$-modules are isomorphic.

Let $\mathcal T$ be the sum in $\mathcal C$ over all pairs $(\pi,\pi')$
for which $\Gamma$ is a tree, which is the same for $\eps=1$ and
$\eps=-1$. At a vertex with the set $S$ of incident edges, we use
$C^{|S|-1}(S)$ and weight its degree by $u$ or $v$ depending on whether
the vertex is black or white. A tree with one edge has weight $z$. Write
$\mathcal F$ and $\mathcal G$ for the generating series of forests and of
graphs without tree components, respectively, including the empty graph in
both. Let $I$ be the set of labels on the tree components, so the
stabilizer of $(\pi,\pi')$ preserves $I$ and its complement. In each
tensor factor, place the blocks contained in $I$ first. The actions on the
two sets of labels separate, since no block meets both sets and the sign
restricts to the product of the signs on $I$ and $[n]\setminus I$. For a
fixed size $s=|I|$, the direct sum over all such subsets is induced from
the stabilizer $S_s\times S_{n-s}$ of a single subset. We sum over $s$ and find
\[
  \mathcal C=\mathcal F\mathcal G,\qquad
  \mathcal G\text{ is supported on }g\ge0.
\]

To express $\mathcal F$ in terms of $\mathcal T$, we use
plethysm~\cite[Ch.~I, Section~8]{Macdonald}. We recall the construction
for an arbitrary partition $\lambda\vdash r$, since hooks enter in
Subsection~\ref{sub4.2}. Let $W$ be a functor from nonempty finite sets
and bijections to finite-dimensional bigraded vector spaces, and write $F$
for the generating series of the Frobenius characteristics of $W([n])$ for
$n\ge1$. On the direct sum
\[
 \bigoplus_{B_1\sqcup\cdots\sqcup B_r=[n]}
 W(B_1)\otimes\cdots\otimes W(B_r)
\]
over all ordered partitions into nonempty blocks, $S_r$ acts by permuting
the blocks and the tensor factors without signs. The multiplicity space of
the Specht module $V_\lambda$ of $S_r$ is an $S_n$-module whose Frobenius
characteristic is the part of $s_\lambda[F]$ of degree $n$ in $\mathbf x$.
Here we use the ungraded composition formula~\cite[Proposition~7.3]{GK}
with $u$ and $v$ as weights. If $F$ is Schur positive, we equip $W([n])$
with a polynomial action of $\GL_2(\Q)$ commuting with $S_n$ as in
Subsection~\ref{sub2.3} and transport it by bijections to all $n$-element
sets. The diagonal action of $\GL_2(\Q)$ commutes with both $S_n$ and
$S_r$, so $s_\lambda[F]$ is again Schur positive.

The Adams operation $\psi_j$ fixes $\Q$ and maps $(p_i,u,v)$ to
$(p_{ij},u^j,v^j)$, and we compute $s_\lambda[F]$ by replacing $p_j$ with
$\psi_j(F)$ in the power-sum expansion of $s_\lambda$~\cite[Ch.~I,
(8.4)--(8.5)]{Macdonald}. To evaluate the trace of $(w,\gamma)\in
S_n\times S_r$ we need only the ordered partitions fixed by $(w,\gamma)$.
Only summands whose bidegree is constant along every cycle of $\gamma$
contribute to the trace on a fixed partition, and a $j$-cycle carries the
weights $u^j$ and $v^j$. Write $\Exp(F)=\exp(\sum_{j\ge1}\psi_j(F)/j)$ for
the plethystic exponential.

We take $F=\mathcal T$ for forests of $r$ trees, where the two
representations differ by the sign of the permutation of the trees. The
corresponding representation of $S_r$ is trivial for $\eps=1$ and $\sgn_r$
for $\eps=-1$, so a $j$-cycle acts by $\eps^{j-1}$ and the power-sum
expansions of $h_r$ and $e_r$ yield
\begin{equation}\label{dm:5}
 \mathcal F=\sum_{r\ge0} b_r[\mathcal T]
  =\exp\left(\sum_{j\ge1}\eps^{j-1}\frac{\psi_j(\mathcal T)}{j}\right),
 \qquad
 b_r=\begin{cases}
 h_r&\eps=1,\\
 e_r&\eps=-1.
 \end{cases}
\end{equation}
If we interchange $h_r$ and $e_r$ in \eqref{dm:5} and multiply the $r$th
summand by $(-1)^r$, we obtain $\mathcal F^{-1}$, so the coefficients of
$\mathcal F^{-1}$ are integral virtual characters. Here $\exp$ and $\log$
denote the ordinary formal exponential and logarithm in the completion
with respect to the degree $n$ in $\mathbf x$, since $\mathcal C$,
$\mathcal F$, and $\mathcal G$ have constant term $1$. Every term of $\log\mathcal G$ in
$\log\mathcal C=\log\mathcal F+\log\mathcal G$ has nonnegative index,
whereas $\psi_j$ scales both $m$ and $n$ by $j$ and gives every term of
$\psi_j(\mathcal T)$ index $-j$. From \eqref{dm:5} we obtain
\[
 \log\mathcal F=\sum_{g<0}(\log\mathcal C)_g,\qquad
 \mathcal T=(\log\mathcal C)_{-1},
\]
where the subscript $g$ denotes the homogeneous part of index $g$.

\subsection{Grading by the number of vertices}\label{sub3.2}

The tensor $x_{12}\otimes x_{23}$ on $[4]$ has bidegree $(1,1)$, but its
bipartite graph has three vertices of each color. In general a block of
size $j$ corresponds to a monomial of degree $j-1$. Thus in bidegree
$(a,m-a)$ there are $n-a$ black vertices and $n-m+a$ white vertices.

We call the degree $n$ in $\mathbf{x}$ the \emph{size} and write $G^{[n]}$
for the component of size $n$ in a series $G$. To count vertices of each
color in place of degrees, we reverse the exponents of $u$ and $v$ through
\[
 \widehat G^{[n]}(u,v)=\tau^nG^{[n]}(u^{-1},v^{-1}),\qquad
 d=2n-m,\qquad g=m-n=n-d,
\]
where $d$ is the total number of vertices. We write $\widehat
G=\sum_n\widehat G^{[n]}$. Since size is additive, $\widehat{FG}=\widehat
F\,\widehat G$. When the coefficients are rational functions of $u$ and
$v$, we make the substitution before expanding at $u=v=0$. For example,
the term of $\mathcal D$ of size zero changes from $1/P$ to $\tau/P$.

On Young diagrams we take the complement in a $2\times n$ rectangle and
rotate it through $180^\circ$. For instance, the multiplicity polynomial
$3s_{(3,1)}+5s_{(2,2)}$ for $A_5$ in Subsection~\ref{sub2.3} becomes
$3s_{(4,2)}+5s_{(3,3)}$. Indeed, from $s_{(m-a,a)}(u,v)=\tau^a
h_{m-2a}(u,v)$ we have
\[
 \tau^n s_{(m-a,a)}(u^{-1},v^{-1})=s_{(n-a,i)}(u,v),
 \qquad i=n-m+a=a-g,\qquad 0\le a\le m-a\le n.
\]
We extract Schur coefficients in the new grading via the linear operator
\[
 \delta_{d,i}=[u^iv^{d-i}]-[u^{i-1}v^{d-i+1}]\qquad(0\le2i\le d),
\]
with $\delta_{d,i}=0$ outside this range and $[u^\alpha v^\beta]=0$
whenever $\alpha<0$ or $\beta<0$. For a symmetric homogeneous polynomial
$F$ of degree $d$ in $u$ and $v$ the formula \eqref{eq:binary} gives
\[
 \delta_{d,i}F=[s_{(d-i,i)}(u,v)]F\qquad(0\le2i\le d).
\]
The two monomials correspond in the original grading of the tensor square
to bidegrees $(m-a,a)$ and $(m-a+1,a-1)$. Up to the order of the tensor
factors we obtain the difference
\[
 [X_n^a\otimes X_n^{m-a}]-[X_n^{a-1}\otimes X_n^{m-a+1}],
\]
with a twist by $\sgn_n$ when $\eps=-1$. The second tensor product
vanishes when $a=0$ or $i=0$, and both vanish when $m-a>n$.

Let $\Xi_\eps(u)$ be the generating series of the Frobenius characteristics
of $C_n$ for $\eps=1$ and of $A_n\otimes\sgn_n$ for $\eps=-1$. We take the
constant term to be $1$ and use $u$ to count blocks. In terms of the
M\"obius function $\mu$, we have
\[
 \Xi_\eps(u)=\prod_{b\ge1}(1-p_b)^{-Q_b^\eps(u)/b},
  \qquad\text{where } Q_b^\eps(u)=\eps\sum_{e\mid b}\mu(e)(\eps u)^{b/e}.
\]
Here $\mu(e)=(-1)^r$ if $e$ is a product of $r$ distinct primes, with
$\mu(1)=1$, and $\mu(e)=0$ otherwise. In positive cohomological degrees we
use the product formulas of Hersh and Reiner~\cite[Theorem~2.17,
(31)--(33)]{HR} with $\eps a_b(\eps u)=Q_b^\eps(u)/b$. The representation
in degree zero is trivial before the twist and corresponds to the
partition into $n$ blocks. For the underlying decompositions of the
cohomology of configuration spaces, see also Lehrer and
Solomon~\cite{LehrerSolomon}, Sundaram~\cite[Theorem~1.8 and Remark~1.8.1]{Sundaram1994}, and
Sundaram and Welker~\cite[Theorem~4.4(iii)]{SW}. We replace
$p_b$ by $(-1)^{b-1}p_b$ in the series for $A_n$ to account for $\sgn_n$,
so both products involve $1-p_b$.

The graded trace on a permutation of cycle type $(b^h)$ is
\[
b^hh![p_b^h]\Xi_\eps^{[bh]}(u)=\prod_{r=0}^{h-1}\bigl(Q_b^\eps(u)+br\bigr).
\]
We multiply the traces in $u$ and $v$ on the tensor square, noting that
for $A_n$ the two factors of $\sgn_n$ cancel and we restore
$(-1)^{(b-1)h}$ for the single twist in Table~\ref{tab:cases}. Both the
trace and the order of the centralizer factor over the cycle lengths, so
$\widehat{\mathcal C}=\prod_{b\ge1}\mathcal Z_b(p_b)$ with
\begin{equation}\label{dm:1}
 [p_b^h]\mathcal Z_b=
 \frac{\eps^{(b-1)h}}{b^hh!}
 \prod_{r=0}^{h-1}\bigl(Q_b^\eps(u)+br\bigr)\bigl(Q_b^\eps(v)+br\bigr).
\end{equation}
For example, specialize $p_b=(-\eps)^{b-1}x^b$, which in size five takes
the inner product with $\sgn_5$ for $C_5\otimes C_5$ and with the trivial
character for $A_5\otimes A_5\otimes\sgn_5$. The coefficients of
$x^5u^{5-a}v^{1+a}$ for $a=0,\ldots,4$ are $0,5,11,5,0$ for $C_5$ and
$0,3,8,3,0$ for $A_5$, matching Subsection~\ref{sub2.3}.

Only the factor for fixed points differs between $\widehat{\mathcal C}$
and $\widehat{\mathcal D}$. From the relation between the coefficients of
$z^f$ in Subsection~\ref{sub:squares}, we find
\[
 \widehat{\mathcal D}=\left(\sum_{f\ge0}\Psi_f z^f\right)\prod_{b\ge2}\mathcal Z_b(p_b),
 \qquad
 \Psi_f=\frac{\tau[z^f]\mathcal Z_1}{(u+\kappa f-\eps)(v+\kappa f-\eps)}.
\]
The series for $B_n$ satisfies $\Psi_f=(\tau/P)[z^f]\mathcal Z_1$,
whereas for $D_n$ we have $Q_1^1(u)=u$ and the factors with $r=f-1$ in
\eqref{dm:1} cancel when $f\ge1$. Thus for $D_n$ we have
\begin{equation}\label{dm:2}
 \Psi_0=\tau/P,\qquad
 \Psi_f=\frac{\tau}{f!}\prod_{r=0}^{f-2}(u+r)(v+r)\quad(f\ge1),
\end{equation}
and in particular $\Psi_1=\tau$. The coefficients of $\widehat{\mathcal
D^+}$ are polynomials in $u$ and $v$ for $\eps=\pm1$, since neither tensor
factor has degree greater than $n$ on $n$ labels.

\subsection{The logarithm of the generating series for forests}\label{sub3.3}

To obtain $\log\mathcal F$ we need only the terms of negative index in
$\log\mathcal C$, as we saw in Subsection~\ref{sub3.1}. In the grading by
vertices, a term of degree $d$ in $u$ and $v$ multiplying $p_b^h$ has
index $bh-d$. From $\log\widehat{\mathcal C}=\sum_{b\ge1}\log\mathcal Z_b$
we find
\[
 \log\widehat{\mathcal F}=
 \sum_{b,h\ge1}p_b^h\bigl([p_b^h]\log\mathcal Z_b\bigr)_{>bh},
\]
where $(\cdots)_{>bh}$ denotes the sum of the terms of total degree
greater than $bh$ in $u$ and $v$. The remaining terms sum to
$\log\widehat{\mathcal G}$, so both $\widehat{\mathcal F}$ and
$\widehat{\mathcal G}$ factor over the cycle lengths $b\ge1$.

Fix $b\ge1$, write $p=\eps^{b-1}p_b$ and $\theta_p=p\partial_p$, and
regard $U=Q_b^\eps(u)$ and $V=Q_b^\eps(v)$ as indeterminates. From
\eqref{dm:1} we have
\[
 b\partial_p\mathcal Z_b=(U+b\theta_p)(V+b\theta_p)\mathcal Z_b.
\]
With $\mathcal Y=b\theta_p\log\mathcal Z_b$, we multiply both sides by
$p/\mathcal Z_b$ and apply the product rule to find
\begin{equation}\label{dm:3}
 \mathcal Y=p\bigl((U+\mathcal Y)(V+\mathcal Y)+b\theta_p\mathcal Y\bigr).
\end{equation}
For instance,
\[
 \mathcal Y=pUV+p^2UV(U+V+b)+O(p^3),
\]
where the term $bUV$ in $[p^2]\mathcal Y$ has degree at most $2b$ in $u$
and $v$ and does not appear in $2b[p^2]\log\widehat{\mathcal F}$.

By induction on $h$ in \eqref{dm:3}, the coefficient $[p^h]\mathcal Y$ is
divisible by $UV$ and is a polynomial in $U,V$ of degree at most $h+1$
with nonnegative coefficients. Let $N_h(U,V)$ denote the homogeneous part
of degree $h+1$. Since $Q_b^\eps(u)$ and $Q_b^\eps(v)$ have degree $b$,
the terms of lower degree in $U,V$ have degree at most $bh$ in $u,v$, and
hence
\[
 bh[p^h]\log\widehat{\mathcal F}
   =\bigl(N_h(Q_b^\eps(u),Q_b^\eps(v))\bigr)_{>bh}\qquad(h\ge1).
\]
In computing $N_h$ we may omit $b\theta_p\mathcal Y$ from \eqref{dm:3}
since $[p^{h-1}]\mathcal Y$ has degree at most $h$ in $U,V$. Thus the
generating function for the $N_h$ satisfies
\[
 N=\sum_{h\ge1}N_h(U,V)p^h=p(U+N)(V+N),
\]
so $N_h$ is independent of $b$.
At $(U,V,p)=(u,v,z)$ write $N(u,v,z)=z\tau H$, where
\[
 H=\sum_{j\ge0} H_j(u,v)z^j=1+\sigma zH+\tau z^2H^2.
\]
The series $w=zH$ satisfies $w=z(1+uw)(1+vw)$. By Lagrange
inversion~\cite[Theorem~2.1.1]{Gessel} we have
\[
 H_j=\frac{[x^j](1+ux)^{j+1}(1+vx)^{j+1}}{j+1}
     =\sum_{r=0}^j\frac{\binom{j+1}{r}\binom{j+1}{r+1}}{j+1}u^rv^{j-r}.
\]
Hence
\[
 N_h(U,V)=UVH_{h-1}(U,V)=\sum_{r=0}^{h-1}\lambda_{h,r}U^{h-r}V^{r+1},
  \qquad\text{where }
 \lambda_{h,r}=\frac1h\binom hr\binom h{r+1},
\]
and we shall use the coefficients $\lambda_{h,r}$ in
Section~\ref{sec:few-fixed-points}.

At $b=1$ we have $p=z$ and $(U,V)=(u,v)$. Every term of $N_h(u,v)$ has
degree $h+1>h$. Since $H_{h-1}$ is symmetric and homogeneous of degree
$h-1$, we have
\[
 h[z^h]\log\widehat{\mathcal F}=\tau H_{h-1},\qquad
 h[z^h]\log\mathcal F=H_{h-1}\qquad(h\ge1).
\]
Neither logarithm contains products of distinct power sums $p_b$, so no
term involving $z$ contains $p_b$ with $b\ge2$. Since $\psi_j(\mathcal T)$
is independent of $z$ for $j>1$, we conclude from \eqref{dm:5} that
\[
 \partial_z\log\mathcal F=\partial_z\mathcal T=H,\qquad
 \partial_z\log\widehat{\mathcal F}=\tau H.
\]

\section{Reduction to total degrees at least \texorpdfstring{$n-1$}{n-1}}\label{sec:hooks}

A graph of index $-c<0$ has at least $c$ tree components, so $\mathcal
G=\mathcal C/\mathcal F$ has no terms of index $g<0$. By contrast, the
quotient $\mathcal D^+/\mathcal F$ contains terms of index $g<0$ whose
Schur coefficients can be negative. Nevertheless, Schur positivity of
$\mathcal D^+$ follows once we establish Schur positivity of this quotient
for $g\ge-1$ when $\eps=1$ and $\eps=-1$ in Table~\ref{tab:cases}.

\subsection{The two reductions}\label{sub4.3}

Write $\mathcal R^+=\mathcal D^+/\mathcal F$, and write $\mathcal R^+_D$
and $\mathcal R^+_B$ for the cases $\eps=1$ and $\eps=-1$ in
Table~\ref{tab:cases}, respectively. The initial terms of $\mathcal D^+$
at $u=v=0$ are $z+s_{(2)}$ for $D_n$ and $e_2+e_3$ for $B_n$, while
$\mathcal F$ begins with $1+z$ for both signs $\eps$. The
terms of $\mathcal R^+$ of size two for $D_n$ and size three for $B_n$
at $u=v=0$ are
\[
 s_{(2)}-z^2=-e_2,\qquad e_3-ze_2=-s_{(2,1)}.
\]
We recover the corresponding terms of $\mathcal D^+$ by adding $z^2$ and
$ze_2$, where the factor $z$ comes from the tree with one edge.

A forest of $r$ trees has index $-r$, so \eqref{dm:5} gives
\[
 \mathcal D^+=\mathcal F\mathcal R^+,\qquad
 \mathcal D^+_g=\sum_{r\ge0} b_r[\mathcal T]\mathcal R^+_{g+r}.
\]
The terms with $r<c$ vanish individually in $\mathcal C=\mathcal F\mathcal
G$ when $g=-c<0$, whereas in $\mathcal D^+$ these $c$ terms must be
grouped together.

\begin{proposition}\label{prop:both}
Suppose that $\mathcal R^+_{D,-1}$ is Schur positive. Then $\mathcal T$ is
Schur positive, and so is
\[
 \sum_{r=0}^{c-1} b_r[\mathcal T]\mathcal R^+_{r-c}
\]
for both $\eps=1$ and $\eps=-1$ in Table~\ref{tab:cases} and every integer
$c\ge1$.
\end{proposition}

It remains to prove the following proposition, which includes the
hypothesis of Proposition~\ref{prop:both}.

\begin{proposition}\label{thm:remainderD}
For $g\ge-1$, the series $\mathcal R^+_g$ is Schur positive for both
$\eps=1$ and $\eps=-1$ in Table~\ref{tab:cases}.
\end{proposition}

We prove Proposition~\ref{prop:both} in Subsections~\ref{sec:remove}
and~\ref{sub4.2}. The proof of Proposition~\ref{thm:remainderD} in
Sections~\ref{sec:fixed}--\ref{sec:all-exponents} is independent of
Proposition~\ref{prop:both}. We shall need the case $g=-1$ for $B_n$ in
the proof of Theorem~\ref{thm:natural} in
Subsection~\ref{sec:natural-proof}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{thm:remainderD} at $g=-1$ we may apply
Proposition~\ref{prop:both}, so $\mathcal T$ and all $b_r[\mathcal T]$ are
Schur positive. For $g+r\ge0$ the product $b_r[\mathcal T]\mathcal
R^+_{g+r}$ is Schur positive by Proposition~\ref{thm:remainderD}. The
remaining terms occur only when $g<0$ and $0\le r<-g$. Their sum is Schur
positive by Proposition~\ref{prop:both} with $c=-g$. When $\eps=-1$, we
apply $\iota$ in the variables $\mathbf x$ to remove the sign twist without
affecting Schur positivity. For $n\ge2$, strong equivariant log-concavity
of $B_n$ and $D_n$ follows from Lemma~\ref{lem:schur}, and we treated
$A_n$, $C_n$, $M_n$, and the case $n=1$ in Subsection~\ref{sub2.2}.
\end{proof}

\subsection{The terms of negative index}\label{sec:remove}

All terms of index $g<0$ in $\mathcal R^+$ come from $\mathcal D-\mathcal
D^+$, since we now verify that $(\mathcal D/\mathcal F)_g=0$ for $g<0$.
For $B_n$, the quotient $\mathcal D/\mathcal F$ equals $\mathcal G/P$,
and neither $\mathcal G$ nor $1/P$ has terms of index $g<0$. When
$\eps=1$, the denominator in \eqref{eq:divisions} depends on the number of
fixed points. To compute the Frobenius characteristic of the restriction from
$S_{n+1}$ to $S_n$, we differentiate with respect to $z=p_1$, replacing
$z^{f+1}/(f+1)!$ by $z^f/f!$. Thus $\partial_z\mathcal
D=\partial_z\mathcal D^+=\mathcal C$ by \eqref{eq:restrict}, with constant
term $1$ from $D_1$. Since $\theta=z\partial_z$ acts on $z^f$ by $f$, we
can write the identity in Subsection~\ref{sub:squares} as
\[
 \mathcal C=(1+u(\theta-1))(1+v(\theta-1))\mathcal D
           =P\mathcal D+\sigma z\mathcal C+\tau(\theta-2)z\mathcal C.
\]
We rearrange terms and divide by $\mathcal F$, which gives
\begin{equation}\label{dm:7}
 \begin{aligned}
 P\mathcal{D}
   &=(1-\sigma z)\mathcal{C}+\tau z(1-\theta)\mathcal{C},\\
 P\mathcal{D}/\mathcal{F}
   &=\mathcal{G}/H+\tau z(1-\theta)\mathcal{G},
 \end{aligned}
\end{equation}
where in the second line we used $(\theta\mathcal C)/\mathcal
F=\theta\mathcal G+zH\mathcal G$ and $1-\sigma z-\tau z^2H=1/H$. The first
identity follows from $\partial_z\log\mathcal F=H$ and the second from the
quadratic equation for $H$ in Subsection~\ref{sub3.3}. The series $H$ and
$\tau z$ have indices $0$ and $1$, respectively, and $\theta$ preserves
the index. Hence $(\mathcal D/\mathcal F)_g=0$ for $g<0$ in this case as
well.

For $\eps=\pm1$, we obtain $\mathcal R^+$ by
subtracting $(1+(1-\kappa)z)/(P\mathcal F)$ from $\mathcal D/\mathcal F$.
Introduce a variable $x$ with $\psi_j(x)=x^j$ to count trees and set
\[
 \Lambda(x)=\sum_{r\ge0}(-x)^re_r[\mathcal T],\qquad
 E_x=\Lambda(x)^\eps=\Exp(-\eps x\mathcal T),\qquad
 F_x=(1-(1-\kappa)xz)E_x.
\]
Since each tree uses at least one label, all three series are polynomials
in $x$ in each size. By \eqref{dm:5} we have $1/E_x=\sum_{r\ge0}(\eps x)^r
b_r[\mathcal T]$. We set $x=\eps$ only after applying the Adams
operations, so $\psi_j(x)$ evaluates to $\eps^j$ and we recover
$1/E_x=\mathcal F$ and $F_x=(1+(1-\kappa)z)/\mathcal F$. The coefficient
$[x^r]F_x$ has index $-r$, counting $z$ as one tree. When we multiply
$\eps^r[x^r]F_x$ by the term $\eps^{g+r}h_{g+r}(u,v)$ of $1/P$, we find
\begin{equation}\label{eq:correction}
 \left(\frac{\mathcal D-\mathcal D^+}{\mathcal F}\right)_g
 =\eps^g\sum_{r\ge0}h_{g+r}(u,v)[x^r]F_x,
\end{equation}
with $h_j(u,v)=0$ for $j<0$ as in Subsection~\ref{sub2.3}. Given a series
$F(x)$ that is polynomial in $x$ in each size, define the divided
difference $\Delta_x$ acting on $x$ with $u$ and $v$ held fixed by
\[
 \Delta_x\bigl(F(x)\bigr)=\frac{F(u)-F(v)}{u-v},\qquad
 \Delta_x(x^{j+1})=h_j(u,v)\quad(j\ge-1).
\]
When $g\ge-1$, we can write the right-hand side of \eqref{eq:correction}
as $\eps^g\Delta_x(x^{g+1}F_x)$.

For $g=-c$ with $c\ge1$, the left-hand side of \eqref{eq:correction}
equals $-\mathcal R^+_{-c}$. When $\eps=1$ we set $q=r-c$ and obtain
\[
 \mathcal R^+_{D,-c}=(-1)^{c+1}Y_c(\mathcal T),\qquad
 Y_c(T)=\sum_{q\ge0}(-1)^qh_q(u,v)e_{q+c}[T],
\]
where $T$ may be any formal series with zero constant term in $\mathbf x$.
For example, when $c=2$ and $\eps=1$, Pieri's rule gives
$h_1e_{q+1}-e_{q+2}=s_{(2,1^q)}$, so the sum in
Proposition~\ref{prop:both} is
\[
 \mathcal R^+_{D,-2}+\mathcal T\mathcal R^+_{D,-1}
 =\mathcal T Y_1(\mathcal T)-Y_2(\mathcal T)
 =\sum_{q\ge0}(-1)^q h_q(u,v)s_{(2,1^q)}[\mathcal T].
\]

More generally, when $c\ge1$ and $\eps=\pm1$, we apply
\eqref{eq:correction} at index $r-c$ for $0\le r<c$. The factor
multiplying $h_q(u,v)$ in $\mathcal R^+_{r-c}$ is $[x^{q+c-r}]F_x$ with
sign $-\eps^{r-c}=-\eps^c\eps^r$. Thus the sum in
Proposition~\ref{prop:both} equals
\[
 -\eps^c\sum_{q\ge0} h_q(u,v)[x^{q+c}]
 \left(F_x\sum_{r=0}^{c-1}(\eps x)^r b_r[\mathcal T]\right).
\]
We complete the inner sum to $1/E_x$ and subtract the terms with $r=c+j$
for $j\ge0$. Define
\[
 S_c(x)=E_x\sum_{j\ge0}\eps^j x^{j+1} b_{c+j}[\mathcal T],
\]
so that
\[
 F_x\sum_{r=0}^{c-1}(\eps x)^r b_r[\mathcal T]
   =\bigl(1-(1-\kappa)xz\bigr)\bigl(1-\eps^c x^{c-1}S_c(x)\bigr).
\]
The coefficient of $x^{q+c}$ in $1-(1-\kappa)xz$ is zero except when
$\eps=-1$ and $(q,c)=(0,1)$, in which case it is $-z$. In the term
involving $S_c(x)$, the two signs $-\eps^c$ cancel and we need the
coefficient of $x^{q+1}$ after removing $x^{c-1}$. Since $S_c(0)=0$ and
$\Delta_x(x^{q+1})=h_q(u,v)$, we sum over $q\ge0$ and find
$\Delta_x((1-(1-\kappa)xz)S_c(x))$.

We evaluate $[x^{q+1}]S_c(x)$ using the alternating identity
\[
 \sum_{j=0}^q(-1)^{q-j}e_{q-j}h_{c+j}=(-1)^q s_{(c,1^q)}.
\]
By Pieri's rule, for $0\le j<q$ the hook $(c+j+1,1^{q-j-1})$ occurs with
opposite signs in the terms indexed by $j$ and $j+1$, so only $(c,1^q)$ at
$j=0$ remains. We apply this identity directly when $\eps=1$. When
$\eps=-1$ we have $E_x=1/\Lambda(x)$ and $\eps^j=(-1)^j$, so we
interchange $e$ and $h$, conjugate the hook, and multiply by $(-1)^q$,
which yields
\[
 [x^{q+1}]S_c(x)=
 \begin{cases}
  (-1)^q s_{(c,1^q)}[\mathcal T]&\eps=1,\\
  s_{(q+1,1^{c-1})}[\mathcal T]&\eps=-1 .
 \end{cases}
\]
Define
\[
 \mathcal H_{r,c}(T)=\sum_{q\ge0}(-1)^q h_q(u,v)s_{(r,1^{q+c-1})}[T]
 \qquad(r,c\ge1),
\]
so that $\mathcal H_{1,c}(T)=Y_c(T)$ and the partial sum in
Proposition~\ref{prop:both} takes the form
\begin{equation}\label{dm:8}
 \sum_{r=0}^{c-1} b_r[\mathcal T]\mathcal R^+_{r-c}
 =
 \begin{cases}
   \mathcal H_{c,1}(\mathcal T)&\eps=1,\\
   \Delta_x\bigl((1-zx)S_c(x)\bigr)-\mathbf1_{c=1}z&\eps=-1.
 \end{cases}
\end{equation}

When $\eps=-1$ in \eqref{dm:8}, we compare $1-zx$ with the denominator
$\Lambda(x)$ of $S_c(x)$ at $x=u$ and $x=v$. At either point we have
$x^{j+1}=xh_j(u,v)-\tau h_{j-1}(u,v)$ for all $j\ge0$, and hence
$\Lambda(x)=1-xY_1(\mathcal T)-\tau Y_2(\mathcal T)$. Thus for any series
$S(x)$ that is polynomial in $x$ in each size, we have
\begin{equation}\label{eq:bridge}
 \Delta_x\bigl((1-zx)S(x)\bigr)=\Delta_x\bigl(\Lambda(x)S(x)\bigr)
 +(Y_1(\mathcal T)-z)\Delta_x\bigl(xS(x)\bigr)
 +\tau Y_2(\mathcal T)\Delta_x\bigl(S(x)\bigr).
\end{equation}
In particular, for $S(x)=S_c(x)$ and $\eps=-1$ we have
\[
 \Lambda(x)S_c(x)=\sum_{j\ge0}(-1)^jx^{j+1}e_{c+j}[\mathcal T],
 \qquad \Delta_x\bigl(\Lambda(x)S_c(x)\bigr)=Y_c(\mathcal T).
\]

\subsection{Compatible Lie brackets and Schur positivity}\label{sub4.2}

We have $\mathcal R^+_{D,-1}=Y_1(\mathcal T)$, where
\[
 Y_1(T)=T-\sigma e_2[T]+h_2(u,v)e_3[T]-\cdots .
\]
Consider two skew-symmetric brackets $[\, ,\, ]_1$ and $[\, ,\, ]_2$ of
weights $u$ and $v$, respectively. On two letters each bracket spans a
copy of the sign representation. Together they have Frobenius
characteristic $\sigma e_2$. The two brackets are \emph{compatible} if
every linear combination is again a Lie bracket~\cite[Section~1]{GDL}. In
addition to the Jacobi identity for each of the two brackets, we need the
mixed Jacobi relation
\[
 \sum_{\mathrm{cyc}(a,b,c)}
 \bigl([[a,b]_1,c]_2+[[a,b]_2,c]_1\bigr)=0,
\]
where we sum over the cyclic permutations of $(a,b,c)$. The left-hand side
is the coefficient of $s_1s_2$ in the Jacobi identity for $s_1[\, ,\,
]_1+s_2[\, ,\, ]_2$. Before we impose the Jacobi relations, the three
alternating sums in $a$, $b$, and $c$ have weights $u^2$, $uv$, and $v^2$
and span a space of characteristic $h_2(u,v)e_3$.

Given any nonempty finite set $B$, let $L(B)$ be the multilinear part of
the free Lie algebra on $B$ with two compatible brackets. The space
$L(B)$ is spanned by words in
which each letter of $B$ occurs once, modulo skew symmetry and the three
Jacobi relations. Let $L$ denote the generating series of the Frobenius
characteristics of $L([n])$ weighted by $u$ and $v$. Since
$h_j[-L]=(-1)^je_j[L]$, we can write the inversion formula of Gonz\'alez
D'Le\'on~\cite[Theorem~1.8]{GDL} for two weights as $Y_1(L)=p_1$.

In $Y_1(T)$ the partition in the term containing $h_q(u,v)$ is a column of
length $q+1$. We obtain $\mathcal H_{c,1}(T)$ by adding $c-1$ boxes to the
first row of each such diagram and $Y_c(T)$ by adding them to the first
column.

\begin{lemma}\label{lem:hooks}
Let $T$ be a series with zero constant term in $\mathbf{x}$. Suppose that
its part of size $n$ is a symmetric polynomial in $u,v$ with coefficients
in $\ch\VRep(S_n)$. If $Y_1(T)$ is Schur positive, then $T$ and
$\mathcal H_{r,c}(T)$ are Schur positive for all integers $r,c\ge1$.
\end{lemma}

For the proofs of Theorem~\ref{thm:hook-positive} and
Lemma~\ref{lem:hooks}, we construct a chain complex with Euler
characteristic $\mathcal H_{r,c}(L)$ for $r,c\ge1$. The term in degree $q$
has Frobenius characteristic
\[
 h_q(u,v)s_{(r,1^\ell)}[L]\qquad(\ell=q+c-1,\quad N=r+\ell).
\]
Let $U$ denote the two-dimensional space spanned by the brackets, with
basis $\xi_1,\xi_2$ of weights $u$ and $v$. The defining relations of
$L(B)$ do not depend on the choice of basis of $U$ because the brackets
are compatible, so $L(B)$ is a polynomial $\GL(U)$-module. The space
$\Sym^q U$ has character $h_q(u,v)$, and each linear factor in
$\xi_1,\xi_2$ specifies a bracket whose application to two words decreases
both $q$ and the number $N$ of blocks by one.

Given a finite set $S$ of size $N$, write $E_S=\Q^S/\Q\mathbf1$ for the
space of functions on $S$ modulo constants. As representations of the
symmetric group on $S$ we have
\begin{equation}\label{dm:9}
 \bigwedge^\ell E_S\cong V_{(N-\ell,1^\ell)}
 \qquad(0\le\ell<N).
\end{equation}
Indeed, $\bigwedge^\ell\Q^S$ has characteristic $h_{N-\ell}e_\ell$, while
the split exact sequence $0\to\Q\mathbf1\to\Q^S\to E_S\to0$ gives
$\bigwedge^\ell\Q^S\cong\bigwedge^\ell E_S\oplus\bigwedge^{\ell-1}E_S$ for
$\ell>0$. By Pieri's rule and induction on $\ell$, \eqref{dm:9} follows.

Now let $S$ be a nonempty finite set of arbitrary size. Write $\Pi_N(S)$
for the set of partitions of $S$ into $N$ blocks, and set
\begin{equation}\label{dm:10}
 K_q^{r,c}(S)=\Sym^q U\otimes
 \bigoplus_{\pi\in\Pi_N(S)}
 \left(\bigotimes_{B\in\pi}L(B)\ \otimes\ \bigwedge^\ell E_\pi\right).
\end{equation}
The total degree in $u,v$ is independent of the homological degree $q$, since
\[
 q+\sum_{B\in\pi}(|B|-1)=q+|S|-N=|S|-r-c+1.
\]
To see why the hook occurs, consider the direct sum over ordered
partitions of $S$ into $N$ blocks in Subsection~\ref{sub3.1}. The
corresponding series for the multiplicity spaces of $V_{(r,1^\ell)}$ is
$s_{(r,1^\ell)}[L]$. Since $V_{(r,1^\ell)}$ is self-dual, we may tensor
the direct sum with this Specht module and take $S_N$-invariants. The $N!$
orderings of the blocks of each partition $\pi\in\Pi_N(S)$ form a free
$S_N$-orbit. An invariant on this orbit is determined by its value at one
ordering, and we may choose that value arbitrarily. With this ordering we
identify $V_{(r,1^\ell)}$ with $\bigwedge^\ell E_\pi$ by \eqref{dm:9}.
Under a change of order, the tensor factors and the indicator functions of
the blocks are permuted together. Thus the element of
$(\bigotimes_{B\in\pi}L(B))\otimes\bigwedge^\ell E_\pi$ is independent of
the ordering. We obtain \eqref{dm:10} by summing over $\pi$ and tensoring
with $\Sym^q U$.

Fix a partition $\pi=\{B_1,\ldots,B_N\}\in\Pi_N(S)$, a word $y_i\in
L(B_i)$ on each block $B_i$, and the class $\eta_i\in E_\pi$ of the
function on $\pi$ that takes the value $1$ at $B_i$ and $0$ elsewhere.
When $r=c=q=1$, we send $\xi_\alpha\otimes(y_1,y_2)\otimes\eta_2$ to
$[y_1,y_2]_\alpha$. The map is independent of the ordering of the two
blocks since $\eta_1=-\eta_2$ and $[y_2,y_1]_\alpha=-[y_1,y_2]_\alpha$.

When $q>0$ and $i\ne j$, let $\pi/ij=\pi/ji$ be the partition obtained by
merging $B_i$ and $B_j$. Let $\delta_{ij}\in E_\pi^*$ be the linear
functional $\delta_{ij}(f)=f(B_j)-f(B_i)$, so that
$\delta_{ji}=-\delta_{ij}$. We pull functions back along $\pi\to\pi/ij$ to
identify $E_{\pi/ij}$ with $\ker\delta_{ij}$, which gives the
decomposition $E_\pi=\Q\eta_j\oplus E_{\pi/ij}$. The contraction
$\imath(\delta_{ij})$ has degree $-1$ and takes values in $\bigwedge
E_{\pi/ij}$ via $\imath(\delta_{ij})(\eta_j\wedge a+b)=a$ for
$a,b\in\bigwedge E_{\pi/ij}$. On $\eta_i\wedge\eta_j$ it satisfies
\[
 \imath(\delta_{ij})(\eta_i\wedge\eta_j)=-\imath(\delta_{ij})\bigl(\eta_j\wedge(\eta_i+\eta_j)\bigr)
 = -(\eta_i+\eta_j),
\]
where $\eta_i+\eta_j$ is the class in $E_{\pi/ij}$ of the indicator of
$B_i\cup B_j$. Given $\alpha\in\{1,2\}$ and $q>0$, define
$\partial_\alpha$ as the sum over $1\le i<j\le N$ of the map replacing
$y_i$ and $y_j$ by $[y_i,y_j]_\alpha\in L(B_i\cup B_j)$ and applying
$\imath(\delta_{ij})$ to $\bigwedge^\ell E_\pi$. Each summand depends only
on $\{i,j\}$ since both $[y_i,y_j]_\alpha$ and $\delta_{ij}$ change sign
when we interchange $i$ and $j$. Let
$\partial_{\xi_\alpha}=\partial/\partial\xi_\alpha$ act on $\Sym^q U$, and
define $\partial=0$ in degree $0$.

\begin{proposition}\label{prop:exact}
The maps
$\partial=\sum_{\alpha=1}^2\partial_{\xi_\alpha}\otimes\partial_\alpha$ on
\eqref{dm:10} form a $\GL(U)$-equivariant complex, natural under
bijections of $S$ and exact in positive degrees. For $r=c=1$ the zeroth
homology is $\Q$ if $|S|=1$ and zero otherwise.
\end{proposition}

\begin{proof}
By construction, $\partial$ commutes with bijections of $S$. The
derivatives on $\Sym U$ are the derivations extending the basis of $U^*$
dual to $\xi_1,\xi_2$. We pair each derivative with the corresponding
bracket by means of the identity tensor in $U^*\otimes U$, so $\partial$
is $\GL(U)$-equivariant.

To check that $\partial^2=0$, use the bracket $[\, ,\, ]=s_1[\, ,\,
]_1+s_2[\, ,\, ]_2$ over $\Q[s_1,s_2]$. At the end we may substitute the
commuting operators $\partial_{\xi_1},\partial_{\xi_2}$ for $s_1,s_2$. For
disjoint pairs $\{i,j\}$ and $\{k,l\}$, the terms from the two orders of
merging cancel because $\imath(\delta_{ij})$ and $\imath(\delta_{kl})$
anticommute. On three blocks $B_i$, $B_j$, and $B_k$, we obtain
$[[y_i,y_j],y_k]$ with contraction
$\imath(\delta_{jk})\imath(\delta_{ij})$. Here
$\delta_{jk}$ restricts to $f\mapsto f(B_k)-f(B_i\cup B_j)$ on
$E_{\pi/ij}$. Since $\delta_{ij}+\delta_{jk}+\delta_{ki}=0$, we have
\[
 \delta_{ij}\wedge\delta_{jk}=\delta_{jk}\wedge\delta_{ki}
 =\delta_{ki}\wedge\delta_{ij},
\]
so the contraction is the same in all three cyclic terms. Their sum is
zero by the Jacobi identity for $[\, ,\, ]$.

\smallskip
\noindent\emph{Proof of exactness.}
Choose a total order on $S$. In each bracket we place the subword
containing the smallest letter of that bracket on the left. An iterated
bracket of this form is a \emph{bicolored comb} if $i>j$ in every subword
$[a,[b,c]_j]_i$. The bicolored combs on $B$ form a basis of $L(B)$, a
result of Bershtein, Dotsenko, and Khoroshkin~\cite{BDK} discussed in
detail by Gonz\'alez D'Le\'on and Wachs~\cite[Section~5.1]{GDW}. Here we
follow the color ordering $i>j$ of Gonz\'alez D'Le\'on~\cite[(5.1) and
Theorem~5.7]{GDL}.

Order the blocks of $\pi=\{B_1,\ldots,B_N\}$ so that $\min B_1<\cdots<\min
B_N$. The classes $\eta_2,\ldots,\eta_N$ form a basis of $E_\pi$. A basis
of $K_q^{r,c}(S)$ consists of the vectors
\[
 v=\xi_1^a \xi_2^b\otimes (y_1,\ldots,y_N)\otimes
 \eta_{i_1}\wedge\cdots\wedge\eta_{i_\ell},
 \qquad a+b=q,\quad 1<i_1<\cdots<i_\ell\le N ,
\]
where $y_j$ is a bicolored comb on $B_j$ for $1\le j\le N$. Set $i_0=1$
and underline the $\ell+1=q+c$ words $y_{i_0},y_{i_1},\ldots,y_{i_\ell}$.
Write $m_0$ for the total number of letters in the words that are not
underlined, and set $m_{t+1}=|B_{i_t}|$ for $0\le t\le\ell$. We order the
basis vectors in degree $q$ lexicographically by
$(b,m_0,m_1,\ldots,m_{q+c})$ and break ties arbitrarily.

For example, when $(r,c,q)=(2,1,2)$, one term in the boundary is
\[
 \xi_1\xi_2\otimes(\underline{1},\underline{2},3,\underline{4})
 \quad\xrightarrow{\ \{2,4\},\,\alpha=2\ }\quad -\xi_1\otimes(\underline{1},\underline{[2,4]_2},3),
\]
with a minus sign from $\imath(\delta_{24})(\eta_2\wedge\eta_4)$. The
contraction $\imath(\delta_{ij})(\eta_2\wedge\eta_4)$ vanishes only for
$\{i,j\}=\{1,3\}$. For $\alpha=2$ the tuples for the other five pairs are
\[
 \begin{array}{c@{\qquad}ccc}
   \text{pair}&\{2,4\}&\{1,2\},\{1,4\}&\{2,3\},\{3,4\}\\
   (b,m_0,m_1,m_2)&(0,1,1,2)&(0,1,2,1)&(0,2,1,1)
 \end{array}.
\]
If we join $3$ to $2$ or $4$, then $m_0=2$, and among the three pairs with
$m_0=1$ only $\{2,4\}$ has $m_1=1$. At $\alpha=1$ we still have $b=1$, so
the first term comes from $\{2,4\}$ with $\alpha=2$.

\smallskip
\noindent\emph{The boundary of a marked vector.}
For a basis vector $v$ let $\alpha\in\{0,1,2\}$ be the largest index of a
variable dividing $\xi_1^a\xi_2^b$, with $\alpha=0$ in degree zero. Let
$\beta\in\{0,1,2\}$ be the color of the outer bracket of the last
underlined word $y_{i_\ell}$, with $\beta=0$ if $|B_{i_\ell}|=1$. Call $v$
\emph{marked} if $\alpha>\beta$, and pair each marked vector $v$ with the
first basis vector occurring in $\partial v$. The pair $(\alpha,\beta)$
changes from $(2,0)$ to $(1,2)$ in our example on $[4]$.

Suppose $v$ is marked, so that $q\ge1$ and $\ell+1=q+c\ge2$. Among the
terms of $\partial v$, those minimizing $b$ come from
$\partial_{\xi_\alpha}\otimes\partial_\alpha$. We distinguish three cases
for the contraction $\imath(\delta_{ij})$ on
$\eta_{i_1}\wedge\cdots\wedge\eta_{i_\ell}$ with $1\le i<j\le N$.
\begin{itemize}
\item Neither $i$ nor $j$ lies in $\{i_0,\ldots,i_\ell\}$, so $\imath(\delta_{ij})(\eta_{i_1}\wedge\cdots\wedge\eta_{i_\ell})=0$.
\item Exactly one of $i$ and $j$ lies in $\{i_0,\ldots,i_\ell\}$. If it is $i_0=1$, then $\imath(\delta_{1j})$ vanishes on $\eta_{i_1}\wedge\cdots\wedge\eta_{i_\ell}$. Otherwise it is $i_t$ for $1\le t\le\ell$, so the merged word is not underlined and $m_0$ increases by $|B_{i_t}|$.
\item Both words are underlined, say $i=i_s$ and $j=i_t$ with $0\le s<t\le\ell$. If $s=0$, the merged block is first. Otherwise the two indicator functions are replaced, up to sign, by $\eta_{i_s}+\eta_{i_t}$. The merged word remains underlined in either case, and $m_0$ is unchanged.
\end{itemize}
In the third case $\min(B_{i_s}\cup B_{i_t})=\min B_{i_s}$. Thus when we
expand $[y_{i_s},y_{i_t}]_\alpha$ in bicolored combs, $m_1,\ldots,m_s$
remain unchanged and $m_{s+1}$ increases by $|B_{i_t}|$ in every term. To
minimize $(b,m_0,m_1,\ldots,m_{q+c-1})$ we must take $s$ as large as
possible. Hence $(s,t)=(\ell-1,\ell)$ is the unique choice. Since $\min
B_{i_{\ell-1}}<\min B_{i_\ell}$ and $\alpha>\beta$, the bracket
$[y_{i_{\ell-1}},y_{i_\ell}]_\alpha$ is already a bicolored comb. The
coefficient of the resulting basis vector $v'$ is, up to sign, the
positive exponent of $\xi_\alpha$ in $\xi_1^a\xi_2^b$. The outer bracket
of the last underlined word in $v'$ has color $\alpha$. No variable of
larger index divides $\partial_{\xi_\alpha}(\xi_1^a\xi_2^b)$, so $v'$ is
unmarked.

\smallskip
\noindent\emph{The inverse pairing.}
Conversely, let $v'$ be an unmarked basis vector with $\beta>0$, and
write $a,b,\ell,\alpha,\beta$, $\pi=\{B_1,\ldots,B_N\}$, and $y_j$ for the
data of $v'$, with $i_0=1$ and exterior factor $1$ when $\ell=0$. Its last
underlined word has the form $y_{i_\ell}=[w',w'']_\beta$ for bicolored
combs $w'$ on $B'$ and $w''$ on $B''$ with $\min B'<\min B''$. We replace
$B_{i_\ell}$ by $B'$ and $B''$ and reorder the resulting $N+1$ blocks by
their minimum elements to form $\widetilde\pi$. Because
$\min B'=\min B_{i_\ell}<\min B''$, the blocks $B_1,\ldots,B_{i_\ell-1}$
keep their indices, $B'$ has index $i_\ell$, and $B''$ has an index
$i_{\ell+1}>i_\ell$. Write $\widetilde\eta_j\in E_{\widetilde\pi}$ for the
class of the indicator of the $j$th block of $\widetilde\pi$. With $w'$ on
$B'$ and $w''$ on $B''$, we form $v\in K_{q+1}^{r,c}(S)$ by multiplying
$\xi_1^a\xi_2^b$ by $\xi_\beta$ and taking the exterior factor to be
$\widetilde\eta_{i_1}$ when $\ell=0$ and
$\widetilde\eta_{i_1}\wedge\cdots\wedge\widetilde\eta_{i_\ell}\wedge\widetilde\eta_{i_{\ell+1}}$
when $\ell>0$. Thus both $w'$ and $w''$ are underlined in $v$, after all
other underlined blocks. The largest index of a variable dividing
$\xi_\beta\xi_1^a\xi_2^b$ is $\beta$ because $\alpha\le\beta$. Since
$[w',w'']_\beta$ is a bicolored comb, $w''$ is a single letter or has an
outer bracket of color less than $\beta$. Hence $v$ is the unique marked
basis vector paired with $v'$.

The only unpaired basis vectors satisfy $\alpha=\beta=0$ and lie in degree
zero. Let $K'_q$ denote the span of the marked basis vectors in degree
$q$. Because their boundaries have distinct leading terms, $\partial$ is
injective on $K'_q$. If we replace each unmarked vector in a pair by the
boundary of the corresponding marked vector, the matrix of the change of
basis is triangular with nonzero diagonal entries. We thus have the
direct-sum decomposition
\[
 K_q^{r,c}(S)=K'_q\oplus\partial K'_{q+1}\qquad(q>0).
\]
Since $\partial^2=0$, we have $\ker\partial=\partial K'_{q+1}$ in each
degree $q>0$. In degree zero the unpaired vectors span a complement to
$\partial K'_1=\partial K_1^{r,c}(S)$ by the same triangular change of
basis. Thus the classes of the unpaired vectors form a basis of the zeroth
homology. When $r=c=1$, a basis vector in degree zero consists of a single
word and is unpaired if and only if it is a single letter.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hook-positive}]
On any nonempty finite set $S$, the complex $K_\bullet^{r,c}(S)$ is
bounded since $r+q+c-1\le |S|$ whenever $K_q^{r,c}(S)\ne0$. By
Proposition~\ref{prop:exact}, the alternating sum of the characters of
$K_q^{r,c}(S)$ equals the character of the zeroth homology
$H_0(K_\bullet^{r,c}(S))$. Because this homology is a polynomial
$\GL(U)$-module with a commuting action of the symmetric group on $S$, the
series $\mathcal H_{r,c}(L)$ is Schur positive for all $r,c\ge1$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:hooks}]
By Proposition~\ref{prop:exact}, the zeroth homology of
$K_\bullet^{1,1}(S)$ is $\Q$ if $|S|=1$ and zero otherwise. Thus
$Y_1(L)=\mathcal H_{1,1}(L)=p_1$. Set $W=Y_1(T)$ and substitute
$p_j\mapsto\psi_j(W)$ into $Y_1(L)=p_1$ with $u$ and $v$ held fixed.
Because $\psi_i\psi_j(W)=\psi_{ij}(W)$, this substitution commutes with
$\psi_i$ and yields $Y_1(L[W])=W=Y_1(T)$. The series $T$ has zero constant
term, and a term of size $d$ in $T$ has size $id$ in $\psi_i(T)$. The part
of $e_j[T]$ of size $n$ for $j>1$ depends only on parts of $T$ of smaller
size, so we obtain $T=L[W]$ from $Y_1(L[W])=Y_1(T)$ by induction on $n$.
Each space $L([n])$ is a polynomial $\GL(U)$-module with a commuting
action of $S_n$, so $L$ is Schur positive. The series $\mathcal
H_{r,c}(L)$ is Schur positive for all $r,c\ge1$ by
Theorem~\ref{thm:hook-positive}. Since $W$ is Schur positive by
hypothesis, $s_\lambda[W]$ is Schur positive for every partition $\lambda$
as in Subsection~\ref{sub3.1}. We substitute $W$ into $L$ and $\mathcal
H_{r,c}(L)$ to conclude that $T$ and $\mathcal H_{r,c}(T)$ are Schur
positive for all $r,c\ge1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:both}]
The series $Y_1(\mathcal T)=\mathcal R^+_{D,-1}$ is Schur positive by
hypothesis, so Lemma~\ref{lem:hooks} implies that $\mathcal T$ and
$\mathcal H_{c,1}(\mathcal T)$ are Schur positive and proves the assertion
for $D_n$ via \eqref{dm:8}.

When $\eps=-1$, let $S(x)$ be a series whose part of each size is a
polynomial in $x$ with Schur positive coefficients. Since
$\Delta_x(x^{j+1})=h_j(u,v)$, both $\Delta_x(S(x))$ and $\Delta_x(xS(x))$
are Schur positive. Lemma~\ref{lem:hooks} implies that $Y_2(\mathcal T)$
is Schur positive, as is $Y_1(\mathcal T)-z$ since $z$ is the part of size
one in $Y_1(\mathcal T)$, so \eqref{eq:bridge} gives
$\Delta_x((1-zx)S(x))\succeq\Delta_x(\Lambda(x)S(x))$. Take
$S(x)=S_c(x)$, whose coefficients $s_{(q+1,1^{c-1})}[\mathcal T]$ are
Schur positive. Since $\Delta_x(\Lambda(x)S_c(x))=Y_c(\mathcal T)$, the
second expression in \eqref{dm:8} is Schur positive even after subtracting
$z$ when $c=1$. Finally, at
$S(x)=x/\Lambda(x)=\sum_{j\ge0}x^{j+1}h_j[\mathcal T]$, the same
inequality yields $\Delta_x(xF_x)\succeq\Delta_x(x)=1$ for
Subsection~\ref{sec:natural-proof}.
\end{proof}

\subsection{Naturality for configuration spaces}\label{sec:natural-proof}

We now combine the factorization of $\mathcal C$ with
Proposition~\ref{thm:remainderD} to establish naturality under partial
injections for $A$ and $C$.

\begin{proof}[Proof of Theorem~\ref{thm:natural}]
The edge $4$ forms a tree by itself in the graph of $x_{12}\otimes x_{23}$
on $[4]$. On a tensor of two monomials from the basis of
Subsection~\ref{sub3.1}, the projection $\pi_i$ acts as the identity if
neither monomial uses $i$ and as zero otherwise. The common kernel of the
maps $\pi_i$ is thus the sum over pairs of partitions with no common
singleton block. When we replace $\mathcal T$ by $\mathcal T-z$ in
\eqref{dm:5}, we find
\begin{equation}\label{eq:used}
 \mathcal{U}_C=\left(\sum_{r\ge 0}h_r[\mathcal{T}-z]\right)\mathcal{G}_D
 \qquad\text{and}\qquad
 \iota(\mathcal{U}_A)=\left(\sum_{r\ge 0}e_r[\mathcal{T}-z]\right)\mathcal{G}_B,
\end{equation}
where the subscripts $D$ and $B$ correspond to $\eps=1$ and $\eps=-1$ in
Table~\ref{tab:cases}, respectively. Equivalently, in the formula of
Subsection~\ref{sec:full-support} we divide by $\sum_{r\ge0}h_r$ for
$\mathcal U_C$ and by $\sum_{r\ge0}e_r$ for $\iota(\mathcal U_A)$ since
$\iota(h_r)=e_r$. Propositions~\ref{prop:both} and~\ref{thm:remainderD}
imply that $\mathcal T$ is Schur positive. Its part of size one is $z$, so
$\mathcal T-z\succeq0$.

Neither $\mathcal G_D$ nor $\mathcal G_B$ has terms of index $g<0$, so it
remains to prove $\mathcal G_{D,g}\succeq0$ and $\mathcal G_{B,g}\succeq0$
for $g\ge0$. To treat $C_n$, we differentiate $\mathcal D_D^+=\mathcal
F_D\mathcal R_D^+$ with respect to $z$ and divide by $\mathcal F_D$.
Because $\partial_z\mathcal D_D^+=\mathcal C_D$ and
$\partial_z\log\mathcal F_D=H$, we find
\[
 \mathcal{G}_{D,g}=\partial_z \mathcal{R}^+_{D,g-1}+H \mathcal{R}^+_{D,g}
 \qquad(g\ge 0).
\]
Here $g-1\ge-1$, so Proposition~\ref{thm:remainderD} applies at indices
$g-1$ and $g$. Both terms are Schur positive because $H=\partial_z\mathcal
T$ and $\partial_z$ corresponds to restriction of representations.

To treat $A_n$, we divide $\mathcal C_B=(1+\sigma+\tau)\mathcal D_B^++1+z$
by $\mathcal F_B$. Every term of $(1+z)/\mathcal F_B$ has nonpositive
index. For $g\ge1$ we thus have
\[
 \mathcal G_{B,g}=\mathcal R^+_{B,g}
       +\sigma \mathcal R^+_{B,g-1}+\tau \mathcal R^+_{B,g-2}
 \qquad(g\ge1),
\]
which is Schur positive by Proposition~\ref{thm:remainderD} because
$g-2\ge-1$. This expansion at $g=0$ would involve $\mathcal R^+_{B,-2}$.
Instead we use $(\mathcal G_B/P)_0=\mathcal G_{B,0}$, since $\mathcal G_B$
has no terms of index $g<0$ and $1/P$ has constant term $1$. By
\eqref{eq:correction} and the final inequality in the proof of
Proposition~\ref{prop:both}, we have
\[
 \mathcal G_{B,0}=\left(\frac{\mathcal D_B}{\mathcal F_B}\right)_0
 =\mathcal R^+_{B,0}+\Delta_x(xF_x)\succeq\mathcal R^+_{B,0}+1 .
\]

Both products in \eqref{eq:used} are Schur positive. Since $\iota$
permutes the Schur functions, $\mathcal U_A$ and $\mathcal U_C$ are Schur
positive.

Fix $X=A$ or $C$ and $n\ge0$. By \eqref{eq:binary}, the coefficient of
$s_{(b-1,a+1)}(u,v)$ in the part of size $n$ of $\mathcal U_X$ is
\[
 \ch\bigl((X^{a+1}\otimes X^{b-1})^\circ([n])\bigr)
 -\ch\bigl((X^a\otimes X^b)^\circ([n])\bigr)
 \qquad(0\le a<b-1).
\]
Each difference is thus the Frobenius characteristic of an actual
representation. In particular, $s_{(b-1,1)}(u,v)$ corresponds to
the step from $(0,b)$ to $(1,b-1)$. By complete reducibility over $\Q$, we
obtain an $S_n$-equivariant injection on tensors of full support from
bidegree $(a,b)$ to $(a+1,b-1)$ throughout this range. For $0\le i<j\le
k<\ell$ with $i+\ell=j+k$, we compose these maps to obtain an
$S_n$-equivariant injection
\[
 \phi_n\colon(X^i\otimes X^\ell)^\circ([n])\lhook\joinrel\longrightarrow
 (X^j\otimes X^k)^\circ([n])
\]
for all $n\ge0$. By Subsection~\ref{sec:full-support} applied to the
composite injections $\phi_n$, there is a split injection
$X^i\otimes X^\ell\hookrightarrow X^j\otimes X^k$ of $\FI$-modules.
\end{proof}

\section{Comparison with the identity}\label{sec:fixed}

We compare the value of a virtual character $\varphi$ of $S_n$ at the identity with $\sum_{w\ne1}|\varphi(w)|$ to prove Proposition~\ref{thm:remainderD}.
For permutations with at least two fixed points we delete fixed points
and argue by induction on $n$.
The character values on permutations with at most one fixed point
depend only on the constant and linear terms in $z=p_1$.

\subsection{The character inequality}\label{sub:comparison}

Fix $n\ge1$ and $g\ge-1$, and set $m=n+g$.
The components of size $n$ in $\mathcal D^+$ and $\mathcal F^{-1}$ have degree at most $n$ in each of $u$ and $v$, and the same bound holds for $\mathcal R^+=\mathcal D^+\mathcal F^{-1}$ by additivity of degree and size.
Thus the terms of total degree $m>2n$ vanish, and we may assume $g\le n$. In the grading by vertices of
Subsection~\ref{sub3.2}, set $d=n-g$. The partitions $(m-a,a)$ with
$0\le a\le m-a\le n$ correspond to the partitions $(d-i,i)$ with
$\max(0,-g)\le i\le d/2$ via $i=a-g$.
When $g=-1$, the additional shape $(n+1)$ has coefficient zero in the new
grading, since the degree in $v$ is at most $n$.
For each integer $i$ with $0\le2i\le d$, let $\varphi$ be the class function
on $S_n$ satisfying $\ch\varphi=[s_{(d-i,i)}(u,v)]\widehat{\mathcal R^+}_g$.
The coefficients of $\mathcal F^{-1}$ are integral virtual characters as shown in Subsection~\ref{sub3.1}.
Hence $\varphi$ is a virtual character of $S_n$ because \eqref{eq:binary} takes the difference of two coefficients of $\widehat{\mathcal D^+}\widehat{\mathcal F}^{-1}$.
For $t=g+1$ and $k=i-1$ define
\[
 I_{n,t,k}=\frac{\varphi(1)}{n!},\qquad
 U_{n,t,k}=\frac{1}{n!}\sum_{1\ne w\in S_n}|\varphi(w)|,
\]
omitting the subscripts when $n$, $t$, and $k$ are fixed.
Every irreducible character $\chi^\lambda$ of $S_n$ satisfies $|\chi^\lambda(w)|\le\chi^\lambda(1)$ for all $w\in S_n$, so
\[
 \frac{\langle\varphi,\chi^\lambda\rangle}{\chi^\lambda(1)}
 = I + \frac1{n!}\sum_{w\ne1}
    \varphi(w)\frac{\chi^\lambda(w)}{\chi^\lambda(1)}
 \ge I-U .
\]
Consequently, $\varphi$ is a character of $S_n$ whenever $I\ge U$, and contains every irreducible character of $S_n$ whenever $I>U$.

Let $f(w)$ denote the number of fixed points of $w\in S_n$.
When $n\ge2$, we split the sum in $U$ according to whether $f(w)\ge2$ and set
\[
 J_{n,t,k}=I-\frac1{n!}\sum_{\substack{w\ne1\\ f(w)\ge2}}|\varphi(w)|,\qquad
 K_{n,t,k}=\frac1{n!}\sum_{f(w)\le1}|\varphi(w)|.
\]
The difference $I-U$ equals $J-K$, and we establish a lower bound for $J$ in Section~\ref{sec:fixed-induction} and an upper bound for $K$ in Sections~\ref{sec:few-fixed-points} and~\ref{sec:all-exponents}.

The inequality $J\ge K$ can fail even when $\varphi$ is a character. Take $\eps=1$ and $(n,t,k)=(5,0,2)$ with $g=-1$ and $i=3$.
By \eqref{eq:binary}, the coefficient of $s_{(3,3)}(u,v)$ in $\widehat{\mathcal D^+}\widehat{\mathcal F}^{-1}$ is the difference of the coefficients of $u^3v^3$ and $u^2v^4$.
We multiply the coefficient of $p_\rho$ by $\mathfrak z_\rho$ for each partition $\rho\vdash5$ and list the resulting values in the following table.
\[
 \begin{array}{c|rrrrrrr}
 \rho&(5)&(4,1)&(3,2)&(3,1,1)&(2,2,1)&(2,1^3)&(1^5)\\ \hline
 120/\mathfrak z_\rho&24&30&20&20&15&10&1\\
 \varphi(\rho)&0&1&1&-1&1&1&65
 \end{array}
\]
The only nonidentity permutations in $S_5$ fixing at least two points are transpositions and $3$-cycles, so
\[
 120J=65-10-20=35,\qquad 120K=30+20+15=65.
\]
Although $J<K$, we have $\sum_{w\ne1}|\varphi(w)|^2=95$, and the Cauchy--Schwarz inequality gives
\[
 120\langle\varphi,\chi\rangle
 \ge 65\chi(1)-\sqrt{95\,(120-\chi(1)^2)}>-120
\]
for every irreducible character $\chi$ of $S_5$.
Because $\varphi$ is a virtual character, every inner product $\langle\varphi,\chi\rangle$ is an integer greater than $-1$ and hence nonnegative.

\subsection{Recurrences in the number of fixed points}\label{sub5.1}

Fix a partition $\nu$ with all parts at least two.
Vary the number $f$ of fixed points in the cycle type $1^f\nu$ so that $n=f+|\nu|$.
Set
\[
 X_{f,\nu,g}=[z^fp_\nu]\widehat{\mathcal R^+}_g,\qquad
 \mathbf I_{n,t}=X_{n,\varnothing,t-1}.
\]
The conjugacy class of type $1^f\nu$ has $n!/(f!\mathfrak z_\nu)$ elements, so the Frobenius formula yields
\[
 \delta_{n-g,i}X_{f,\nu,g}=\frac{\varphi(1^f\nu)}{f!\mathfrak z_\nu},
 \qquad
 \delta_{n-g,i}\mathbf I_{n,t}=I_{n,t,k}.
\]
We write $X_{f,g}$ for $X_{f,\nu,g}$ when $\nu$ is fixed, taking $[p_\nu]$ with respect to $p_2,p_3,\ldots$ while leaving $z=p_1$ free, so that $\nu=\varnothing$ sets $p_b=0$ for all $b\ge2$.

\smallskip
\noindent\emph{Nonnegative indices.}
The coefficients $\Psi_f$ in \eqref{dm:1}--\eqref{dm:2} follow the conventions of Table~\ref{tab:cases} at $n=0$ and $n=1$, so $\Psi_0=\tau/P$ and for $\kappa\in\{0,1\}$ we have
\[
 f\Psi_f=(u+f-1-\kappa)(v+f-1-\kappa)\Psi_{f-1}\qquad(f\ge1).
\]
Define $\theta_\kappa=z\partial_z-\kappa$, so that $\theta_\kappa z^j=(j-\kappa)z^j$.
Because the factors $\mathcal Z_b(p_b)$ with $b\ge2$ are independent of $z$, we have
\[
 \partial_z\widehat{\mathcal D}=(\theta_\kappa+u)(\theta_\kappa+v)\widehat{\mathcal D}.
\]

Let $\mathcal X=\widehat{\mathcal D}/\widehat{\mathcal F}$, where rational functions of $u$ and $v$ are expanded only after reversing the grading as in Subsection~\ref{sub3.2}.
For example, at $\eps=1$ the term of size one in $\mathcal D/\mathcal F$ is $z(1-1/P)$, which vanishes at $u=v=0$. In $\mathcal X$ it becomes $z\tau(1-\tau/P)$ and starts at index $-1$ in degree two.
From Table~\ref{tab:cases} we have
\[
 \mathcal X-\widehat{\mathcal{R}^+}
 =\frac{\tau}{P}\widehat{\mathcal{F}}^{-1}
 \bigl(1+(1-\kappa)\tau z\bigr).
\]
A forest of $r$ trees on $n$ labels has degree $n+r$ in $\widehat{\mathcal F}^{-1}$, and the factor $\tau z$ corresponds to a tree with one edge.
Every term of size $n$ in $\mathcal X-\widehat{\mathcal R^+}$ has degree at least $n+2$ because $\tau/P$ starts in degree $2$, so $\mathcal X_g=\widehat{\mathcal R^+}_g$ for $g\ge-1$.

Substitute $\widehat{\mathcal D}=\widehat{\mathcal F}\mathcal X$ into the differential equation for $\widehat{\mathcal D}$ and divide by $\widehat{\mathcal F}$.
Since $\partial_z\log\widehat{\mathcal F}=\tau H$, we have
\[
 (\partial_z+\tau H)\mathcal X
 =(\theta_\kappa+u+\tau zH)(\theta_\kappa+v+\tau zH)\mathcal X.
\]
The quadratic equation for $H$ gives
\[
 (u+\tau zH)(v+\tau zH)=\tau(1+\sigma zH+\tau z^2H^2)=\tau H,
\]
so after canceling $\tau H\mathcal X$ on both sides we find
\[
 \partial_z\mathcal X=\theta_\kappa^2\mathcal X+\sigma\theta_\kappa\mathcal X+
 \tau\bigl(\theta_\kappa(zH\mathcal X)+zH\theta_\kappa\mathcal X\bigr).
\]
Compare the coefficients of $z^{f-1}p_\nu$ in degree $n-g$ in $u$ and $v$.
The first term on the right involves $\mathcal X_{g-1}$, whereas the remaining terms involve $\mathcal X_g$ since $\sigma$ and $\tau zH$ have index $-1$.
Because $\theta_\kappa$ acts on $z^{f-1}$ by $f-1-\kappa$ after multiplication by $zH$ and on $z^jX_{j,g}$ by $j-\kappa$ before that product, we find for $f\ge1$ and $g\ge0$
\begin{equation}\label{dm:12}
\begin{aligned}
 fX_{f,g}
   &=(f-1-\kappa)^2X_{f-1,g-1}
      +(f-1-\kappa)\sigma X_{f-1,g}\\
   &\quad+\tau\sum_{j=0}^{f-2}(f+j-1-2\kappa)H_{f-j-2}X_{j,g}.
\end{aligned}
\end{equation}
For $B_n$ we have $\kappa=0$ and hence $X_{1,g}=0$, since at $f=1$ the first two terms vanish and the sum is empty.

\smallskip
\noindent\emph{Index $-1$.}
We cannot apply \eqref{dm:12} at $g=-1$ because $\mathcal X_{-2}$ need not equal $\widehat{\mathcal R^+}_{-2}$, so we compute $\mathcal R^+_{-1}$ directly from \eqref{eq:correction}.
The quotient $\mathcal D/\mathcal F$ has no terms of index $g<0$ before the change of grading.
Every symmetric homogeneous polynomial $F(u,v)$ of degree $n-1$ satisfies $\tau^n F(u^{-1},v^{-1})=\tau F(u,v)$, so
\[
 X(z)=\sum_{f\ge0}X_{f,-1}z^f=-\eps\tau[p_\nu]\Delta_x(F_x).
\]
Only the term $-\eps x\mathcal T$ of $\log E_x$ depends on $z$, with $\partial_z\mathcal T=H$.
Define
\[
 \nabla=\frac1H\partial_z,\qquad
 \omega=\sum_{f\ge0}\omega_{f,\nu}z^f
       =-\eps\tau[p_\nu]\frac{E_u-E_v}{u-v},
\]
so that $\nabla E_x=-\eps xE_x$.
Both $E_u$ and $E_v$ have index zero because $[x^r]E_x$ has index $-r$, and $\omega_{f,\nu}$ is symmetric of degree $n+1$ and divisible by $\tau$.
The operators $\nabla+\eps u$ and $\nabla+\eps v$ commute, annihilate $E_u$ and $E_v$, respectively, and commute with $[p_\nu]$ since $H$ is independent of $p_b$ for $b\ge2$.
With a prime denoting $\partial_z$, we have
\[
 (\nabla+\eps u)(\nabla+\eps v)\omega=0,
 \qquad\text{or equivalently}\qquad
 \left(\frac{\omega'}H+\eps\sigma\omega\right)'=-\tau H\omega.
\]

Write $\omega_f=\omega_{f,\nu}$.
For $f\ge2$ the coefficient of $z^{f-1}$ in $\omega'/H+\eps\sigma\omega$ is $-\tau[z^{f-2}](H\omega)/(f-1)$.
When we substitute $1/H=1-\sigma z-\tau z^2H$, we find
\begin{equation}\label{dm:13}
 f\omega_f=(f-1-\eps)\sigma\omega_{f-1}
   +\tau\sum_{j=0}^{f-2}\left(j-\frac{1}{f-1}\right)H_{f-j-2}\omega_j.
\end{equation}
The equality $F_x=E_x$ for $D_n$ gives $X_{f,-1}=\omega_f$.
We have $F_x=(1-xz)E_x$ and $\nabla E_x=xE_x$ for $B_n$, so the differential equation for $\omega$ yields
\[
 X=\omega-z\nabla\omega,\qquad
 X'=(1-1/H-\sigma z)\omega'+\tau zH\omega
    =\tau zH(z\omega)' .
\]
Hence $X_{0,-1}=\omega_0$ and $X_{1,-1}=0$, while
\begin{equation}\label{eq:xi}
 fX_{f,-1}=\tau\sum_{j=0}^{f-2}(j+1)H_{f-j-2}\omega_j
 \qquad(f\ge2).
\end{equation}
At the identity we set $p_b=0$ for all $b\ge2$, where $E_x=1-\eps xz+O(z^2)$ gives $\omega_0=0$ and $\omega_1=\tau$ for $\eps=\pm1$.

\subsection{The second part of the partition}\label{sub5.2}

Take a term of $\widehat{\mathcal R^+}=\widehat{\mathcal D^+}\widehat{\mathcal F}^{-1}$ with $s\ge1$ labels in the first factor and $r$ trees on the other $n-s$ labels.
Only $z\tau$ with $\eps=1$ occurs at $s=1$.
Then $g\ge-1$ gives $d=2+(n-1)+r\le n+1$, so $r=0$ and $n=1$.

Suppose $s\ge2$.
Both $B_s$ and $D_s$ vanish in degrees exceeding $s-2$, so the part of $\widehat{\mathcal D^+}$ of size $s$ is divisible by $\tau^2$. Each tree has a vertex of each color, so the product is divisible by $\tau^{r+2}$.
Since $\tau^j s_{(b,a)}(u,v)=s_{(b+j,a+j)}(u,v)$, the coefficient of $s_{(d-i,i)}(u,v)$ can be nonzero only if
\[
 r+2\le i,\qquad 2i\le d=n-g\le n+1.
\]
In particular $n\ge3$ and
\[
 -1\le g\le n-4,\qquad 2\le i\le(n-g)/2,
\]
which in terms of $t=g+1$ and $k=i-1$ amounts to
\[
 t\ge0,\qquad k\ge1,\qquad n\ge N=t+2k+1.
\]
The second part of the partition $(m-a,a)$ is $a=i+g=t+k$, so $N=a+k+1$.
At the identity we decrease the index from $g$ to $-1$ by taking the first term of \eqref{dm:12} at each of $t$ steps.

Consider first $i=2$, or equivalently $k=1$, where $r=0$ and only the term of size $n$ in $\widehat{\mathcal D^+}$ enters.
Here $m-a=n-2$, and since $B_n^{n-1}=D_n^{n-1}=0$, bidegree $(a-1,n-1)$ vanishes and $\varphi$ is the character of
\[
 D_n^a\otimes D_n^{n-2}\quad(\eps=1),\qquad
 \sgn_n\otimes B_n^a\otimes B_n^{n-2}\quad(\eps=-1).
\]
The Hilbert series at the identity from \eqref{eq:divisions} are
\[
 \prod_{j=1}^{n-2}(1+jx)\quad\text{for }D_n,\qquad
 \prod_{j=2}^{n-1}(1+jx)\quad\text{for }B_n,
\]
with leading coefficients $(n-2)!$ and $(n-1)!$.
From the dimensions of the factors and $n(n-1)I_{n,t,1}=\varphi(1)/(n-2)!$, we find
\[
 n(n-1)I_{n,t,1}=
 \begin{cases}
  e_a(1,\ldots,n-2)&(\eps=1),\\
  (n-1)e_a(2,\ldots,n-1)&(\eps=-1),
 \end{cases}
\]
where $e_a$ denotes the elementary symmetric polynomial of degree $a$.

Only permutations with at most one fixed point contribute to $U_{n,t,1}$.
Indeed, $Q_b^\eps(0)=0$ and $[u]Q_b^\eps(u)=\mu(b)$, so the product formula for $\Xi_\eps(u)$ in Subsection~\ref{sub3.2} gives
\[
 [u]\Xi_\eps(u)=[u]\log \Xi_\eps(u)
   =-\sum_{b\ge1}\frac{\mu(b)}b\log(1-p_b).
\]
Combined with \eqref{eq:reduced} for $B_n$, this formula yields in size $n$
\[
 \ch(C_n^{n-1})=\ch(\sgn_n\otimes B_n^{n-2})
 =\frac1n\sum_{b\mid n}\mu(b)p_b^{n/b}
 =\ch(\operatorname{Lie}_n),
\]
where $\operatorname{Lie}_n$ is the multilinear part of the free Lie algebra on $n$ letters~\cite[Theorems~2.7 and~2.16]{HR}.

Suppose $w\ne1$ has $f\ge2$ fixed points.
The cycle type of $w$ does not appear in $\ch(\operatorname{Lie}_n)$ because $w$ has cycles of different lengths, so $w$ has trace zero on $C_n^{n-1}$ and $B_n^{n-2}$.
From \eqref{eq:divisions} we have
\[
 (f-1)\operatorname{tr}(w\mid D_n^{n-2})
 =\operatorname{tr}(w\mid C_n^{n-1})=0.
\]
The trace of $w$ on $D_n^{n-2}$ also vanishes since $f\ge2$, so
$U_{n,t,1}=K_{n,t,1}$ for both $B_n$ and $D_n$. Early and
Reiner~\cite[Section~1 and Proposition~2]{ER} identified $D_n^{n-2}$ with
the Whitehouse representation $\sgn_n\otimes F_n^{(1)}$, whose Frobenius
characteristic $p_1\ch(\operatorname{Lie}_{n-1})-\ch(\operatorname{Lie}_n)$
vanishes away from the identity outside cycle types $(b^h)$ and $(1,b^h)$
with $b\ge2$.

To treat $B_n$ in the induction, we evaluate $\delta_{n+1,1}\omega_{f,\nu}$.
Recall that $Y_1(\mathcal T)=\mathcal R^+_{D,-1}$ and that at index $-1$ we reverse the grading by multiplying by $\tau$.
In size $n\ge2$ the resulting polynomial is divisible by $\tau^2$, so
$Y_1(\mathcal T)^{[n]}$ is divisible by $\tau$ and vanishes at $v=0$.
Hence $\left.Y_1(\mathcal T)\right|_{v=0}=z$, the term of size one.
The formula preceding \eqref{eq:bridge} gives $\Lambda(u)=1-uz$ and $\Lambda(v)=1$ at $v=0$, and since $E_x=1/\Lambda(x)$ for $\eps=-1$ we find
\[
 \left.\frac{\omega}{\tau}\right|_{v=0}
  =\left.[p_\nu]\Delta_x\bigl(1/\Lambda(x)\bigr)\right|_{v=0}
  =[p_\nu]\frac{z}{1-uz}.
\]
Hence $\delta_{n+1,1}\omega_{f,\nu}$ in size $n=f+|\nu|\ge1$ equals $1$ when $\nu=\varnothing$ and $0$ otherwise.

\subsection{The two estimates}\label{sub5.3}

When we group the permutations in $U$ by cycle type, we have
\[
 U_{n,t,k}=\sum_{\substack{f+|\nu|=n\\\nu\ne\varnothing,\ 1\notin\nu}}
 \bigl|\delta_{n-g,i}X_{f,\nu,g}\bigr|,
\]
where the terms with $f\in\{0,1\}$ sum to $K_{n,t,k}$.
As for $\mathbf I_{n,t}$, we collect the numbers $U_{n,t,k}$ and
$K_{n,t,k}$ in homogeneous polynomials $\mathbf U_{n,t}$ and
$\mathbf K_{n,t}$ of degree $d=n-g$ in $u,v$. In each case the
coefficient of $s_{(d-i,i)}$ is the corresponding number with $k=i-1$.
We take all three polynomials to be zero for $d<0$.

When $\eps=1$, we have $X_{f,\nu,-1}=\omega_{f,\nu}$. For $\eps=-1$ and
$t=0$, we write $I^\omega,U^\omega,J^\omega$, and $K^\omega$ for the
quantities obtained by replacing $X_{f,\nu,-1}$ by $\omega_{f,\nu}$, and
use the same superscript on the corresponding polynomials. Without the superscript
we always use $X_{f,\nu,g}$.

To motivate multiplying $J$ by $n(n-1)$, consider $D_n$ with $g=t-1$ and $1\le t\le n-3$.
The first summand at the identity in the expansion of $n(n-1)\mathbf I_{n,t}$ by \eqref{dm:12} is
\[
 n(n-1)\frac{(n-2)^2}{n} \mathbf I_{n-1,t-1}
  =(n-2)\bigl((n-1)(n-2)\mathbf I_{n-1,t-1}\bigr),
\]
where the expression in parentheses has the same form on $n-1$ labels.
After $t$ steps we reach index $-1$ with $f=n-t$ fixed points, which gives $(n-2)_t f(f-1)\omega_f$, where $(x)_j=x(x-1)\cdots(x-j+1)$ and $(x)_0=1$.
Since $\omega_1=\tau$, the summand for $j=1$ in the expansion of $f(f-1)\omega_f$ from \eqref{dm:13} equals
\[
 (f-1)\tau\left(1-\frac1{f-1}\right)H_{f-3}\omega_1
       =(f-2)\tau^2H_{f-3}.
\]

The term with $j=1$ thus yields $(n-2)_{t+1}\tau^2H_{n-t-3}$, and in Section~\ref{sec:fixed-induction} we prove that this lower bound persists with one exception after we subtract $n(n-1)(\mathbf U_{n,t}-\mathbf K_{n,t})$ from $n(n-1)\mathbf I_{n,t}$.
Given symmetric polynomials $F$ and $G$ in $u$ and $v$, we write
$F\succeq_{\Q} G$ if the Schur coefficients of $F-G$ are nonnegative
rational numbers, possibly nonintegral.
For $n\ge3$ and $0\le t\le n-3$ both cases satisfy
\begin{equation}\label{eq:lower}
 \mathbf V_t(n)=n(n-1)(\mathbf I_{n,t}-\mathbf U_{n,t}+\mathbf K_{n,t})
 \succeq_{\Q} (n-2)_{t+1}\tau^2 H_{n-t-3},
\end{equation}
except at $s_{(3,3)}$ for $D_5$ with $t=0$, where Subsection~\ref{sub:comparison} gives $20\cdot35/120=35/6$ on the left and $6$ on the right.

To bound $J$, we extract $[s_{(d-i,i)}(u,v)]$ on both sides of \eqref{eq:lower}.
Set $S(m,r)=\delta_{m,r}H_m$, with $S(m,r)=0$ outside $0\le2r\le m$.
From the formula for $H_m$ in Subsection~\ref{sub3.3}, the difference of consecutive coefficients equals
\begin{equation}\label{eq:forward}
 S(m,r)=\frac{m+1-2r}{(m+1)(m+2)}\binom{m+2}r\binom{m+2}{r+1}
 \qquad(0\le2r\le m).
\end{equation}
We define $R_{n,t,k}$ and $L_{n,t,k}$ only for
$t\ge0$ and $1\le k\le(n-t-1)/2$, with $a=t+k$.
The coefficient of $s_{(n-g-i,i)}(u,v)$ on the right of \eqref{eq:lower} is $R_{n,t,k}=(n-2)_{t+1}S(n-t-3,k-1)$.
At $k=1$ we have $R_{n,t,1}=(n-2)_a$, the largest term in
$e_a(1,\ldots,n-2)$. For both $B_n$ and $D_n$ we have $U=K$ at $k=1$,
so the left side has coefficient $n(n-1)I_{n,t,1}$, evaluated in
Subsection~\ref{sub5.2}.
The formula \eqref{eq:forward} at $(m,r)=(n-t-3,k-1)$ gives
\begin{equation}\label{eq:target}
 L_{n,t,k}=\frac{R_{n,t,k}}{n(n-1)}
 =\frac{(n-2)_{a-1}(n-a-k)}{n(n-1)k!}
      \binom{n-1-a+k}{k-1},
\end{equation}
so $J_{n,t,k}\ge L_{n,t,k}$ except for $D_5$ at $(n,t,k)=(5,0,2)$.

\section{Induction on the number of labels}\label{sec:fixed-induction}

The bound $J\ge L$ in \eqref{eq:target} does not suffice to prove $J>K$ in general, since at $(n,t,k)=(6,1,2)$ for $D_6$ we have $L_{6,1,2}=4/5$ and $K_{6,1,2}=241/180$.
We instead establish the stronger inequality $J_{n,t,k}\ge2L_{n,t,k}$ whenever $t>0$ and $k\ge2$ by applying induction on $n$ to the first two terms of \eqref{dm:12} at $(n-1,t-1)$ and $(n-1,t)$.

\subsection{The inequalities used in the induction}\label{sub:initial}

Write $J$, $K$, and $L$ for $J_{n,t,k}$, $K_{n,t,k}$, and $L_{n,t,k}$, where $t=g+1$ and $k=i-1$.
At $k=1$ we have $U=K$ for both $B_n$ and $D_n$ as in Subsection~\ref{sub5.2}, so we compare $I$ and $U$ directly.
When $k\ge2$, we compare $J$ and $K$ by deleting a fixed point when $t>0$ and by using the recurrence for $\omega$ when $t=0$.
Sections~\ref{sec:few-fixed-points} and~\ref{sec:all-exponents} establish the following bounds on $K$ independently of the induction.

\begin{lemma}\label{lem:few}
Let $t\ge0$ and $k\ge1$ be integers, and let $n\ge N=t+2k+1$.
\begin{enumerate}
\renewcommand{\labelenumi}{(\arabic{enumi})}
\item Suppose $k=1$. If $t=0$, then $K\le5/6$ for $D_n$ and $B_n$,
and $K^\omega\le5/6$. When $t>0$, we have $I>U$ for both $D_n$ and
$B_n$, except at five pairs $(n,t)$ for $D_n$ where $U-I$ takes the values
\[
\begin{array}{c|ccccc}
 (n,t)&(4,1)&(5,1)&(6,1)&(5,2)&(6,3)\\ \hline
 U-I&2/3&2/5&1/3&2/5&7/5
\end{array}.
\]
For $B_n$, the inequality $I>U$ holds even at $t=0$.
\item Suppose $t=0$ and $k\ge2$. For both $D_n$ and $B_n$ we have
\[
 \begin{aligned}
 K&< nL/4 &&(k=2,\ n\ge8),\\
 K&<29L/20 &&(k\ge3,\ n\ge8).
 \end{aligned}
\]
At $n=5$ and $n=6$, the only admissible value is $k=2$, and we have
$K\le25/24$ and $K\le707/360$, respectively. At $n=7$, we have
$K\le53/30$ for $k=2$ and $K\le383/144$ for $k=3$. All these bounds, including
those for $n\ge8$, hold for $K^\omega$ as well. Moreover, $D_7$
satisfies $K<1.47L$ for $k\in\{2,3\}$.
\item Suppose $t>0$ with $k\ge2$ and $n\ge7$. Then $K<2L$ holds for both
$D_n$ and $B_n$, except possibly when $k=2$ with $1\le t\le4$ and
$n\ge\max(11,t+8)$. In this exceptional range, both $D_n$ and $B_n$ satisfy
\[
 K< c_t L,\qquad (c_1,c_2,c_3,c_4)=(3.8,3.5,3,3).
\]
\end{enumerate}
\end{lemma}

We prove \eqref{eq:lower} and $I>U$ simultaneously by induction on $n$, with the following exceptions.
Subsections~\ref{sub5.2} and~\ref{sub5.3} give $J=I\ge L$ for $B_n$ and $D_n$ at $k=1$, and Lemma~\ref{lem:few}(1) gives $I>U$ for $B_n$.
For $D_n$ with $k=1$ and $t>0$, the inequality $I>U$ fails precisely at the five pairs $(n,t)$ in Lemma~\ref{lem:few}(1).
When $t=0$ and $k=1$, we have $I=(n-2)/(2n)$ for $D_n$ and $U=K\ge I$ for all $n\ge3$ by \eqref{eq:linearK} since $d_n\ge1$, although $\varphi$ is still the character of a tensor product.

For $k\ge2$, the only exception to $I>U$ is $D_5$ at $(n,t,k)=(5,0,2)$, where $\varphi$ is a character as shown in Subsection~\ref{sub:comparison} even though \eqref{eq:lower} fails by $1/6$ at $s_{(3,3)}$.

When $k=2$, the admissible values of $t$ for $D_6$ are $0$ and $1$.
From \eqref{dm:12}--\eqref{dm:13} and the constant and linear terms in \eqref{dm:24}, the values of $\varphi$ on the conjugacy classes of $S_6$ are
\[
\begin{array}{c|rrrrrrrrrrr}
 &1^6&1^4\,2&1^3\,3&1^2\,2^2&1^2\,4&1\,2\,3&1\,5&2^3&2\,4&3^2&6\\ \hline
 t=0&1054&6&-2&2&0&0&-1&-14&0&-5&1\\
 t=1&1444&4&1&-4&0&1&-1&-20&0&7&1
\end{array}.
\]
From the class sizes in $S_6$, we find
\[
 (J,K)=(397/360,337/360)\quad(t=0),\qquad
 (J,K)=(97/60,241/180)\quad(t=1),
\]
so $J/L$ equals $397/240$ at $t=0$ and $97/48$ at $t=1$.
For $B_6$ at $(n,t,k)=(6,1,2)$, only the cycle types $(2^3)$, $(3^2)$, and $(6)$ enter $K$, and we find $K=76/48+13/18+1/6$.

We prove the remaining inequalities by strong induction on the size
$n\ge3$. For $\omega$ at $\eps=-1$ and $t=0$, we prove
\eqref{eq:lower} for $\mathbf V^\omega_0(n)$ and $I^\omega>U^\omega$
for all admissible $k\ge1$, starting at $n=3$.
We have already treated $k=1$ for $B_n$ and $D_n$ for all $n\ge3$,
while $k\ge2$ requires $n\ge t+2k+1\ge5$. The induction for $k\ge2$ thus
begins at $n=5$ for $B_n$ and, since $D_5$ and $D_6$ have been checked
directly, at $n=7$ for $D_n$. Along with \eqref{eq:lower} and $I>U$
outside the exceptions already noted, our induction hypothesis at sizes
smaller than $n$ includes the following lower bounds on $J/L$ when
$k\ge2$.
\begin{itemize}
\item For $B_m$ with $m\ge5$ and for $D_m$ with $m\ge6$, we have $J/L\ge2$
whenever $t\ge1$, and at $k=2$ we have $J/L\ge3,3.5$, and $3.8$ whenever
$t\ge1$ and $m-t\ge8,9$, and $10$, respectively.
\item When $t=0$, we have $J/L\ge8/5$ for $D_m$ with $m\in\{6,7\}$,
$J/L\ge3/2$ for $D_m$ with $m\ge8$, and $J/L\ge m/4$ for $D_m$ at $k=2$
with $m\ge6$.
\end{itemize}
Note that $D_6$ satisfies these bounds since $397/240>8/5>6/4$ at $t=0$
and $97/48>2$ at $t=1$. At size $n$, we establish \eqref{eq:lower} in
Subsections~\ref{sub6.3}--\ref{sub6.5}, verify the lower bounds on $J/L$
in Subsections~\ref{sub6.4} and~\ref{sub:stronger}, and combine them with
Lemma~\ref{lem:few} to conclude that $J>K$ and $I>U$.

Given a symmetric polynomial $F$ in $u,v$, let $|F|_{\mathrm{Sch}}$ denote the polynomial obtained by replacing each Schur coefficient by its absolute value.
Pieri's rule and $s_{(a,b)}(u,v)=\tau^b h_{a-b}(u,v)$ give $|GF|_{\mathrm{Sch}}\preceq_{\Q} G|F|_{\mathrm{Sch}}$ whenever $G\succeq_{\Q}0$, which we apply for $w\ne1$ while keeping the signs at the identity.

\subsection{Deleting one fixed point}\label{sub6.3}

Suppose $t>0$, and delete one of the $f\ge2$ fixed points in the first two terms of \eqref{dm:12}.
Both terms vanish at $f=2$, because $\kappa=1$ annihilates $(f-1-\kappa)^2$ and $f-1-\kappa$ for $D_n$ while $X_{1,g}=X_{1,g-1}=0$ for $B_n$ by \eqref{dm:12} and $X_{1,-1}=0$.
Thus at least two fixed points remain whenever either term is nonzero.

The weights $(f-1-\kappa)^2/f$ and $(f-1-\kappa)/f$ are nonnegative and nondecreasing for $f\ge2$.
We apply the triangle inequality for $w\ne1$ and bound each weight by its value at $f=n$.
The factors $n(n-1)$ in $\mathbf V_t(n)$ and $(n-1)(n-2)$ in $\mathbf V_{t-1}(n-1)$ have ratio $n/(n-2)$, so the first term is at least
\[
 \frac{(n-1-\kappa)^2}{n-2}\mathbf V_{t-1}(n-1)
 \succeq_{\Q}(n-2)\mathbf V_{t-1}(n-1).
\]
Since $R_{n,t,k}=(n-2)R_{n-1,t-1,k}$, the coefficient of $s_{(d-i,i)}(u,v)$ in $(n-2)\mathbf V_{t-1}(n-1)$ divided by $R_{n,t,k}$ equals $J_{n-1,t-1,k}/L_{n-1,t-1,k}$.

Let $d_0=d-4=n-t-3$ be the degree remaining after $\tau^2$ is factored out of \eqref{eq:lower}.
The polynomial $X_{f-1,g}$ in the second term of \eqref{dm:12} is divisible by $\tau^2$ and vanishes at $d_0=0$ where its total degree is three.
When $d_0\ge1$, we have $(n-1-\kappa)/(n-2)\ge1$ and may add
$\sigma \mathbf V_t(n-1)$ to the lower bound. The same bound for the second term
applies to $(f-2)\sigma\omega_{f-1}$ in \eqref{dm:13} for $D_n$ when $t=0$
and $n\ge7$. Its weight $(f-2)/f$ vanishes at $f=2$ and increases with $f$
to $(n-2)/n$ at $f=n$, so this term contributes at least $\sigma \mathbf V_0(n-1)$
to $\mathbf V_0(n)$.
For $d_0\ge1$ we may replace $\sigma \mathbf V_t(n-1)$ in the lower bound by induction on $n$ with
\begin{equation}\label{eq:extra}
 (n-3)_{t+1}\tau^2\sigma H_{d_0-1}
\end{equation}
or retain $\sigma \mathbf V_t(n-1)$ itself as in Subsection~\ref{sub:stronger}.

No such term appears in \eqref{eq:xi} for $B_n$ at $t=0$.
When $\eps=-1$, the coefficient of $\sigma\omega_{f-1}$ in \eqref{dm:13} is $f$, so after division by $f$ this weight equals $1$ even at $f=2$, and we include permutations of $n-1$ labels fixing one point.
If we subtract the absolute values for derangements as well, we obtain the
lower bound $\sigma(\mathbf I^\omega_{n-1,0}-\mathbf U^\omega_{n-1,0})$ for
this part of $\mathbf V^\omega_0(n)/(n(n-1))$.
At $i=1$ we have $I^\omega=1$ and $U^\omega=0$ by Subsection~\ref{sub5.2}.
For $i\ge2$ we have $I^\omega>U^\omega$ by induction. At $n=3$ we need
only $\omega_2=\sigma\tau$ at the identity.

\subsection{Deleting two or more fixed points}\label{sub6.4}

When we delete $s\ge2$ fixed points from a permutation of type $1^f\nu$, we obtain a permutation of type $1^j\nu$ on $q=n-s$ labels with $j=f-s$.
In each of \eqref{dm:12}--\eqref{eq:xi}, write $fY_f$ for the left-hand side and $\tau H_{s-2}C(f,j)G_j$ for the summand indexed by $j$. Table~\ref{tab:weights} lists $Y_f$, $G_j$, and $C(f,j)$ for the three recurrences, with $\nu$ omitted from the notation.

\begin{table}[!ht]
\centering
\caption{Terms and weights in the three fixed-point recurrences.}\label{tab:weights}
\smallskip
$\displaystyle
\begin{array}{ccc}
 \toprule
 Y_f&G_j&C(f,j)\\ \midrule
 X_{f,g}\ (t>0)&X_{j,g}& f+j-1-2\kappa\\
 \omega_f&\omega_j& j-1/(f-1)\\
 X_{f,-1}\ (\eps=-1)&\omega_j& j+1 \\ \bottomrule
\end{array}
$
\end{table}

Each cycle type $1^j\nu$ on $q$ labels occurs once when $s$ is fixed, at $f=j+s$, and we apply the triangle inequality for $w\ne1$ before grouping the terms by $s$.

\begin{lemma}\label{lem:weights}
Let $s\ge2$ and $q=n-s\ge3$. Set $f=j+s$ for $0\le j\le q$.
Each of the three functions $C(f,j)$ in Table~\ref{tab:weights} satisfies
\begin{equation}\label{eq:multipliers}
 \frac nf|C(f,j)|\le C(n,q).
\end{equation}
In the lower bound for $\mathbf V_t(n)/(n-1)$ obtained by the triangle inequality, the terms for this value of $s$ contribute at least
\[
 \tau H_{s-2}C(n,q)(\mathbf I_{q,t}-\mathbf U_{q,t})
\]
with respect to $\succeq_{\Q}$. Within each row of Table~\ref{tab:weights}
we use the first column for $\mathbf V_t(n)$ and the second for
$\mathbf I_{q,t}$ and $\mathbf U_{q,t}$. For $\eps=-1$ we add the
superscript $\omega$ to the polynomials computed from an entry $\omega_f$
or $\omega_j$.
\end{lemma}

\begin{proof}
The ratios $C(f,f-s)/f$ for the three choices of $C(f,j)$ in Table~\ref{tab:weights} are
\[
 2-\frac{s+1+2\kappa}{f},\qquad
 1-\frac{s}{f}-\frac1{f(f-1)},\qquad
 1-\frac{s-1}{f},
\]
each of which increases with $f$.
A ratio can be negative only for $f=s$ in the second row or for $f=s=2$ with $\kappa=1$ in the first.
There $|C(s,0)|=1/(s-1)$ and
\[
 \frac n{s(s-1)}\le\frac{q+2}2\le q-\frac1{n-1}\le C(n,q),
\]
so \eqref{eq:multipliers} holds for $0\le j\le q$.
At the identity we have $f=n$ and $j=q$, while on all other conjugacy classes in $S_q$ we combine \eqref{eq:multipliers} with $|\tau H_{s-2}G_j|_{\mathrm{Sch}}\preceq_{\Q}\tau H_{s-2}|G_j|_{\mathrm{Sch}}$ and sum over classes.
\end{proof}

Both $\mathbf I_{q,t}$ and $\mathbf U_{q,t}$ vanish when $3\le q<t+3$, since $q-g<4$ and $\tau^2$ divides $X_{j,g}$ as in Subsection~\ref{sub5.2}.
It remains to consider $q\le2$, where the three series $G_j$ vanish at $q=0$ and $X_{q,g}=0$ at the identity for $q\in\{1,2\}$ and $g\ge0$.
Away from the identity, only the cycle type $(2)$ occurs, where $\omega_{0,(2)}=X_{0,(2),-1}$ and $X_{0,(2),g}$ has degree at most three for $g\ge-1$ and vanishes by divisibility by $\tau^2$.
The recurrence \eqref{dm:13} gives $\omega_2=(1-\eps)\sigma\tau/2$ at the identity, so the summand for $q=2$ is Schur positive at $t=0$ as well.
The identity $\omega_1=\tau$ at $q=1$ implies that in the last two rows of Table~\ref{tab:weights} the corresponding term in the lower bound satisfies
\[
 (n-1)C(n,1)\tau^2 H_{n-3}\succeq_{\Q}(n-2)\tau^2H_{n-3},
\]
matching the lower bound in \eqref{eq:lower} at $t=0$.

Consider $B_n$. For $3\le q\le n-2$ the difference in
Lemma~\ref{lem:weights} is $\mathbf I_{q,t}-\mathbf U_{q,t}$ when $t>0$ and
$\mathbf I^\omega_{q,0}-\mathbf U^\omega_{q,0}$ when $t=0$.
Both are nonnegative with respect to $\succeq_{\Q}$ by induction and the
values at $i=1$ in Subsection~\ref{sub5.2}. Thus we may omit
all terms with $q\ge3$.
At $t=0$ we have $C(n,1)=2$ in the third row of Table~\ref{tab:weights},
so from $q=1$ alone we obtain $J\ge 2(n-1)L/(n-2)$ for $B_n$.
When $t>0$ and $k\ge2$ for $B_n$, we delete one fixed point as in
Subsection~\ref{sub6.3} and apply the induction hypothesis at $(n-1,t-1,k)$
to obtain $J\ge2L$.

For $\omega$ at $\eps=-1$ and $k\ge2$, the terms at $q=1$ and $q=2$ are
$(n-2)\tau^2 H_{n-3}$ and $(2n-3)\tau^2\sigma H_{n-4}$, respectively. In
Subsection~\ref{sub:stronger} we deduce the inequality
$b^\sigma_{d_0,r}\ge1/2$ directly from \eqref{eq:forward}, independently
of the induction on $n$. At $d_0=n-3$ this inequality yields
$\sigma H_{n-4}\succeq_{\Q} H_{n-3}/2$, and hence $J^\omega\ge2L$.

At $k=1$ we have $J^\omega\ge1$. Indeed, by Pieri's rule we may retain
just the coefficient at $i=1$ in $\mathbf I^\omega_{n-1,0}-\mathbf U^\omega_{n-1,0}$
when we multiply by $\sigma$ in Subsection~\ref{sub6.3}, and this coefficient
is $1$. Since $K^\omega$ equals $K$ for $D_n$ by \eqref{eq:linearK},
we conclude from Lemma~\ref{lem:few}(1) that
\[
 I^\omega-U^\omega=J^\omega-K^\omega\ge1-5/6=1/6.
\]
More generally, by Subsection~\ref{sub5.2} we have
$[s_{(q,1)}(u,v)](\mathbf I^\omega_{q,0}-\mathbf U^\omega_{q,0})=1$
for $1\le q\le n-2$.
The contribution of this shape alone is $\tau s_{(q,1)}(u,v)H_{n-q-2}=\tau^2h_{q-1}(u,v)H_{n-q-2}$, and after removing $\tau^2$ we extract the Schur coefficient with second part $k-1$.
At $t=0$ we set $v=1$ in \eqref{eq:binary} and use
$(1-u)h_{q-1}(u,1)=1-u^q$. From the third row of Table~\ref{tab:weights},
we find for $B_n$
\begin{equation}\label{eq:omegaextra}
 J\ge\frac1n\sum_{q=1}^{n-2} C(n,q)
 [u^{k-1}]\bigl((1-u^q)H_{n-q-2}(u,1)\bigr).
\end{equation}
Similarly, $J^\omega$ satisfies \eqref{eq:omegaextra} with $C(n,q)$ taken
from the second row. Each coefficient is nonnegative by Pieri's rule, so
the bound for $B_n$ is at least that for $\omega$ since $q+1>q-1/(n-1)$.

For $k=2$, the formula in Subsection~\ref{sub3.3} shows that the coefficient in \eqref{eq:omegaextra} equals $\binom{n-q-1}2-\mathbf1_{q=1}$, so $J^\omega$ is at least $13/20,61/30$, and $185/42$ at $n=5,6$, and $7$, respectively.
At $(n,k)=(7,3)$, the coefficients for $q=1,\ldots,5$ are $10,5,1,0$, and $0$, so $J^\omega\ge61/21$.
When $(n,k)=(5,2)$, the bound for $B_5$ is $J\ge7/5$. For $\omega$ we
retain the term from Subsection~\ref{sub6.3}. By Pieri's rule we have
\[
 [s_{(3,3)}]\sigma(\mathbf I^\omega_{4,0}-\mathbf U^\omega_{4,0})
 =J^\omega_{4,0,1}-K^\omega_{4,0,1}\ge1-1/4,
\]
where the value of $K^\omega_{4,0,1}$ follows from \eqref{eq:linearK}.
Thus $J^\omega\ge13/20+3/4=7/5$.
Lemma~\ref{lem:few} then gives $J>K$ for $B_n$ and $J^\omega>K^\omega$
when $t=0$ and $n\le7$. For $B_6$ at $(n,t,k)=(6,1,2)$ we obtain
$J\ge(25/6)(7/5)>K$ from the first term of \eqref{dm:12}.
When $k=2$, we apply Vandermonde's identity in \eqref{eq:omegaextra} with
$C(n,q)\ge q(n-2)/(n-1)$ to both $B_n$ and $\omega$, and find
\[
 \min(J,J^\omega)\ge \frac{n-2}{n(n-1)}\left(\binom n4-1\right)\ge\frac n4 L
 \qquad(n\ge8,\ t=0,\ k=2).
\]
In Subsection~\ref{sub:stronger} we prove $J\ge nL/4$ for $D_n$ as well.

\subsection{The remaining terms for \texorpdfstring{$D_n$}{Dn}}\label{sub6.5}

We may assume $n\ge7$ and $i\ge3$ for $D_n$, so $d_0=n-t-3\ge2$.
Every nonzero summand with $s\ge2$ for $t\ge4$ satisfies $q-g\ge4$ since $\tau^2$ divides $X_{j,g}$, so $q\ge t+3\ge7$ and $\mathbf I_{q,t}-\mathbf U_{q,t}\succeq_{\Q}0$ holds by induction.
For $0\le t\le3$ some Schur coefficients of $\mathbf I_{q,t}-\mathbf U_{q,t}$ can be negative, and we cancel them against \eqref{eq:extra}.

To compare the terms with different values of $q$, we first derive an inequality for the coefficients of $H$. From $H=1+\sigma zH+\tau z^2H^2$ we have
\[
 1+\sigma zH^2-H
 =\sigma zH(H-1)-\tau z^2H^2
 =z^2H^2(\sigma^2-\tau+\sigma\tau zH).
\]
Since $\sigma^2-\tau=s_{(2)}(u,v)$ is Schur positive, we have $\sigma[z^{d_0-3}]H^2\succeq_{\Q} H_{d_0-2}$ by comparing the coefficients of $z^{d_0-2}$ for $d_0\ge3$. Hence
\begin{equation}\label{eq:growth}
 \sigma H_{d_0-1}
 =\sigma^2H_{d_0-2}+\tau\sigma[z^{d_0-3}]H^2
 \succeq_{\Q}2\tau H_{d_0-2}.
\end{equation}
At $d_0=2$ we have $\sigma H_1=\sigma^2\succeq_{\Q}\tau H_0$, so we set $\beta_2=1$ and $\beta_{d_0}=2$ for $d_0\ge3$.

Write $[x]_+=\max(x,0)$ and $s=n-q$.
For $3\le q\le n-2$ and $2\le h\le(q-g)/2$, consider the coefficient of $s_{(q-g-h,h)}(u,v)$ in the lower bound obtained by the triangle inequality. Before we multiply by $(n-1)\tau H_{s-2}$, its negative part is
\[
 \mathcal L_{q,h}=\left[
 \sum_{\substack{j+|\nu|=q,\ \nu\ne\varnothing\\1\notin\nu}}
 \frac{n|C(j+s,j)|}{j+s}\,
 |\delta_{q-g,h}G_{j,\nu}|-C(n,q)I_{q,t,h-1}\right]_+,
\]
where $G_{j,\nu}$ denotes $G_j$ in Table~\ref{tab:weights} with the dependence on $\nu$ indicated.
By Lemma~\ref{lem:weights}, $\mathcal L_{q,h}\le C(n,q)[U_{q,t,h-1}-I_{q,t,h-1}]_+$. In particular, $\mathcal L_{q,h}=0$ whenever $I_{q,t,h-1}\ge U_{q,t,h-1}$.
Since $h\ge2$, we have $s_{(q-g-h,h)}(u,v)\preceq_{\Q}\tau^2\sigma^{q-g-4}$ by Pieri's rule. We apply $\sigma H_j\preceq_{\Q} H_{j+1}$ successively, starting at $j=s-2$. Since $s-2+q-g-4=d_0-2$, we deduce from \eqref{eq:growth} that
\[
 \tau H_{s-2}s_{(q-g-h,h)}
 \preceq_{\Q} \tau^3 H_{d_0-2}
 \preceq_{\Q} \beta_{d_0}^{-1}\tau^2\sigma H_{d_0-1}.
\]
To cancel all negative contributions against \eqref{eq:extra}, it suffices to show that
\begin{equation}\label{eq:loss}
 \sum_{q,h}\mathcal L_{q,h}\le\frac{\beta_{d_0}(n-3)_{t+1}}{n-1}.
\end{equation}

\smallskip
\noindent\emph{Positive values of $t$.}
Only $h=2$ can contribute when $t>0$ by induction and Lemma~\ref{lem:few}(1), and all nonidentity summands with $j\ge2$ in $\mathcal L_{q,2}$ vanish as in Subsection~\ref{sub5.2}.
The weights for $j\in\{0,1\}$ are $n|1-3/s|$ and $n(s-1)/(s+1)$, both at most $n$, whereas the weight at the identity is $C(n,q)=n+q-3$.
Only $q=t+3$ can contribute when $t\in\{2,3\}$, and Lemma~\ref{lem:few} gives $\sum_q \mathcal L_{q,2}\le 2n/5$ at $t=2$ and $\sum_q \mathcal L_{q,2}\le 7n/5$ at $t=3$.
In both cases \eqref{eq:loss} holds even with $\beta_{d_0}=1$, because $n\ge t+5$ and $(n-3)_{t+1}/(n(n-1))$ increases with $n$.

At $t=1$, we need only $q\in\{4,5,6\}$ with $q\le n-2$.
Both $|1-3/s|$ and $1-2/(s+1)$ are at most $1-2/n$ since $2\le s\le n-4$, and with $I_q=I_{q,1,1}$ and $U_q=U_{q,1,1}$ we have
\begin{equation}\label{eq:Lq2}
 \mathcal L_{q,2}\le\bigl[(n-2)(U_q-I_q)-(q-1)I_q\bigr]_+ .
\end{equation}
For $q=4,5$, and $6$, we have $I_q=1/6,11/20$, and $7/6$ and $U_q-I_q=2/3,2/5$, and $1/3$, respectively.
At $n=7$, the right-hand side of \eqref{eq:Lq2} equals $17/6,0$, and $0$ for $q=4,5$, and $6$, respectively.
With the term for $q=6$ included, the sum of these three bounds increases by at most $2/3+2/5+1/3=7/5$ when $n$ increases by $1$.
The right-hand side $2(n-3)(n-4)/(n-1)$ of \eqref{eq:loss} equals $4$ at $n=7$ and increases from $n$ to $n+1$ by $2-12/(n(n-1))>7/5$.
Thus \eqref{eq:loss} holds together with $\sum_q\mathcal L_{q,2}\le 4+7(n-7)/5<7(n-4)/5$.

\smallskip
\noindent\emph{The case $t=0$.}
Consider first $h=2$, and let $K_j(q)$ be the part of $K_{q,0,1}$ from permutations with $j$ fixed points, computed in \eqref{eq:linearK} from $\log E_u$ independently of the induction.
Since $U=K$ and $I=(q-2)/(2q)$, the second row of Table~\ref{tab:weights} gives
\[
 \mathcal L_{q,2}=\left[
 \frac{n}{s(s-1)}K_0(q)+\frac{n(s-1)}{s(s+1)}K_1(q)
 -\left(q-\frac1{n-1}\right)\frac{q-2}{2q}\right]_+.
\]
At $q=3$ we have $(K_0(3),K_1(3))=(1/3,1/2)$ and $s=n-3\ge4$, so $s^2-2s-7\ge0$ gives
\[
 \mathcal L_{3,2}=\frac{s^3+s^2+s+5}{s(s-1)(s+1)(s+2)}
 \le\frac1s\le\frac14.
\]
The proof of Lemma~\ref{lem:weights} bounds the first weight by $(q+2)/2$ for all $q$.
For odd integers $q\ge5$ write $n=(s+5)+(q-5)$, so the second weight is at most $(q+4)/6$ because $(s+5)(s-1)/(s(s+1))\le3/2$ and $(s-1)/(s(s+1))\le1/6$ for $s\ge2$.
When $q\ge5$ is odd, we have
\[
 \frac{q+2}{10}+\frac{q+4}{12}
 \le \left(q-\frac16\right)\frac{q-2}{2q}
\]
since $K_0(q)\le1/5$ and $K_1(q)=1/2$, so $\mathcal L_{q,2}=0$.

Suppose now that $q$ is even, so that $K_1(q)=0$.
For $q\ge12$ we have $K_0(q)\le2/3$ and $(q+2)/3\le(q-1/(n-1))(q-2)/(2q)$, which gives $\mathcal L_{q,2}=0$.
The values $K_0(q)=1/4,3/8$, and $3/5$ at $q=4,8$, and $10$, respectively, likewise give $\mathcal L_{q,2}=0$.
We have $\mathcal L_{6,2}=0$ because $K_0(6)=2/3$, except at $s=2$ where $\mathcal L_{6,2}=5/7$.

The only remaining pair with $h\ge3$ is $(q,h)=(5,3)$, where the table for $S_5$ in Subsection~\ref{sub:comparison} gives $\sum_{f(w)=0}|\varphi(w)|=20$ and $\sum_{w\ne1}f(w)|\varphi(w)|=115$.
The inequality $C(s+j,j)/(s+j)\le j/(s+2)$ holds for $j\ge2$ because $C(s+j,j)\le j$ and for $j=1$ because $(s-1)(s+2)<s(s+1)$.
Since $n=s+5$ and $s\ge2$, we have
\[
 120\mathcal L_{5,3}\le\left[20\cdot\frac72+115\cdot\frac74-65\cdot\frac{29}6\right]_+=0.
\]
Thus $\sum_{q,h}\mathcal L_{q,h}\le1/4$ except at $n=8$, where the sum is at most $1/4+5/7<1$.
Hence \eqref{eq:loss} holds since $2(n-3)/(n-1)>1$ for $n\ge7$.

\subsection{A stronger lower bound}\label{sub:stronger}

Now assume $k\ge2$, and set $d_0=n-t-3$ and $r=k-1$.
The ratio $J/L$ is the coefficient of $s_{(d-i,i)}(u,v)$ in $\mathbf V_t(n)$ divided by $(n-2)_{t+1}S(d_0,r)$.
We need the coefficients of $s_{(d_0-r,r)}(u,v)$ in $\sigma H_{d_0-1}$ and $\tau H_{d_0-2}$. After division by $S(d_0,r)$ they are, respectively,
\[
 b^\sigma_{d_0,r}=\frac{S(d_0-1,r)+S(d_0-1,r-1)}{S(d_0,r)},
 \qquad b^\tau_{d_0,r}=\frac{S(d_0-2,r-1)}{S(d_0,r)}.
\]
From \eqref{eq:forward} we have $b^\sigma_{d_0,r}-1/2=(d_0-2r)(d_0-2r+2)/(2d_0(d_0+2))\ge0$, while
\[
 b^\tau_{d_0,r}=\frac{r(r+1)(d_0+2-r)(d_0+1-r)}{d_0(d_0-1)(d_0+1)(d_0+2)}
\]
increases with $r$ for $1\le r\le\lfloor d_0/2\rfloor$.
Let $j=\lceil d_0/2\rceil$. The maximum at $r=\lfloor d_0/2\rfloor$ is $(j+1)(j+2)/(4(2j-1)(2j+1))$, a decreasing function of $j$. Thus $b^\tau_{d_0,r}\le1/5$ for $d_0\ge3$ and $b^\tau_{d_0,r}\le1/7$ for $d_0\ge5$.

Set $\mathcal L=\sum_{q,h}\mathcal L_{q,h}$ for $D_n$ with $n\ge7$.
The sum over $3\le q\le n-2$ in $[s_{(d-i,i)}(u,v)]\mathbf V_t(n)$ is at least $-(n-1)\mathcal L S(d_0-2,r-1)$ as in Subsection~\ref{sub6.5}, while $q=1$ gives $(n-2)S(d_0,r)$ at $t=0$.
By Pieri's rule, $[s_{(d-i,i)}(u,v)]\sigma \mathbf V_t(n-1)$ is the sum of the coefficients of $s_{(d-i-1,i)}(u,v)$ and $s_{(d-i,i-1)}(u,v)$ in $\mathbf V_t(n-1)$, with the first omitted when $d=2i$.
Suppose each of these coefficients is at least $c$ times the bound in \eqref{eq:lower}.
Then $(n-3)_{t+1}/(n-2)_{t+1}=d_0/(n-2)$ gives
\begin{equation}\label{eq:retain}
 \frac{J}{L}\ge
 \begin{cases}
 1 &(t=0),\\
 J_{n-1,t-1,k}/L_{n-1,t-1,k}&(t>0)
 \end{cases}
 +\frac{cd_0}{n-2}b^\sigma_{d_0,r}-\frac{(n-1)\mathcal L}{(n-2)_{t+1}}b^\tau_{d_0,r},
\end{equation}
where for $r=1$ we may use the exact coefficient at $i=2$ of Subsection~\ref{sub5.2}.

\smallskip
\noindent\emph{The case $t=0$.}
The ratio $J/L$ equals $(n-1)/2$ at $i=2$, while Subsection~\ref{sub:initial} gave $J/L=397/240$ at $(n,i)=(6,3)$.
At $n=7$, we set $c=397/240$ in \eqref{eq:retain} with $\mathcal L\le1/4$ and $b^\tau_{4,r}\le1/5$, which gives $J/L\ge1+(397/240)(2/5)-3/50=961/600>8/5$.
At $n=8$, we take $c=8/5$ with $\mathcal L\le1$ and $b^\tau_{5,r}\le1/7$, and find $J/L\ge1+2/3-1/6=3/2$.
When $n\ge9$, we take $c=3/2$ by induction and $\mathcal L\le1/4$, so
\[
 \frac JL\ge 1+\frac{3d_0}{4(d_0+1)}-\frac{d_0+2}{28(d_0+1)}>\frac32.
\]

\smallskip
\noindent\emph{The case $t=1$.}
At $d_0=2$ we already have $J/L=97/48$.
For $d_0\ge3$ we take $c=2$ in \eqref{eq:retain} by induction on $n$, using $e_2(1,\ldots,m)\ge2m(m-1)$ at $i=2$ with $m=n-3\ge4$.
We claim that $\mathcal L b^\tau_{d_0,r}\le d_0/5$.
At $d_0=3$ and $d_0=4$, corresponding to $n=7$ and $n=8$, we evaluate \eqref{eq:Lq2} for $q\in\{4,5,6\}$ and find $\mathcal L\le17/6$ and $\mathcal L\le7/2+1/5=37/10$, respectively, so $\mathcal L\le d_0$ and $b^\tau_{d_0,r}\le1/5$.
For $d_0\ge5$ we have $\mathcal L\le7d_0/5$ and $b^\tau_{d_0,r}\le1/7$.
Since $n=d_0+4$ and $b^\sigma_{d_0,r}\ge1/2$, we substitute these bounds into \eqref{eq:retain} and find
\[
 \frac JL\ge\frac{J_{n-1,0,k}}{L_{n-1,0,k}}+
 \frac{d_0}{d_0+2}\left(1-\frac{d_0+3}{5(d_0+1)}\right).
\]
The second term increases with $d_0$, so the right-hand side is at least $8/5+21/50>2$ for $d_0\in\{3,4\}$ and at least $3/2+11/21>2$ for $d_0\ge5$.

For $t\ge2$ the first term of \eqref{dm:12} is at least $2L$ by induction.
Because \eqref{eq:loss} cancels all negative terms against \eqref{eq:extra}, we have $J\ge2L$ whenever $t>0$ and $k\ge2$.

\smallskip
\noindent\emph{The case $k=2$.}
It remains to establish $J\ge nL/4$ for $D_n$ at $(t,k)=(0,2)$, as well as the sharper bounds $J\ge3L,3.5L$, and $3.8L$ for $t\ge1$ when $n-t\ge8,9$, and $10$, respectively.
Set $J_n^*=n(n-1)J_{n,0,2}$ for $D_n$.
When we retain both shapes in Pieri's rule for $\sigma \mathbf V_0(n-1)$, we find
\[
 J_n^*\ge J_{n-1}^*+\binom{n-2}2+R_{n,0,2}-(n-1)\mathcal L.
\]
Here $R_{n,0,2}=(n-2)(n-4)(n-1)/2$ and $J_6^*=397/12>6R_{6,0,2}/4$.
For $n\ge7$ we substitute $(n-1)R_{n-1,0,2}/4$ for $J_{n-1}^*$ and $1$ for $\mathcal L$.
The resulting lower bound exceeds $nR_{n,0,2}/4$ by $(3n^2-25n+30)/8>0$, which proves $J_n^*\ge nR_{n,0,2}/4$ by induction.

We now have $J\ge nL/4$ at $(t,k)=(0,2)$ for both $B_n$ and $D_n$ when $n\ge8$.
Let $(t,k)=(1,2)$ and $n\ge9$, and set $m=n-3$.
For $D_n$, we retain the coefficient $e_2(1,\ldots,m)$ of $\mathbf V_1(n-1)$ at $i=2$ and the lower bound $2R_{n-1,1,2}$ at $i=3$, and bound the negative terms using $\mathcal L\le7(n-4)/5$.
In the case of $B_n$, the coefficient at $i=2$ is at least $e_2(1,\ldots,m)$ and no negative terms occur. Thus both cases satisfy
\[
 \frac JL\ge\frac{n-1}4+
 \frac{2R_{n-1,1,2}+e_2(1,\ldots,m)-7(m+2)(m-1)/5}{R_{n,1,2}}.
\]
From \eqref{eq:target} and $e_2(1,\ldots,m)=m(m-1)(m+1)(3m+2)/24$ we have
\[
 e_2(1,\ldots,m)-\frac15 R_{n,1,2}
 =\frac{m(m+1)(3m^2+7m+14)}{120}>\frac75(m+2)(m-1).
\]
Indeed, the two sides are $287/5$ and $56$ at $m=6$, while $3m^2+7m+14>168$ and $m(m+1)>(m+2)(m-1)$ for $m\ge7$.
Thus
\[
 \frac JL>\frac{n-1}4+\frac15+2\frac{R_{n-1,1,2}}{R_{n,1,2}}
 =\frac{n-1}4+\frac15+2\frac{n-3}{n-2}\frac{n-4}{n-2}\frac{n-6}{n-5}.
\]
The right-hand side increases with $n$.
At $n=9,10$, and $11$, it exceeds $3$, equals $3.5$, and exceeds $3.8$, respectively.
By Subsection~\ref{sub6.3} and \eqref{eq:loss}, each bound continues to hold when $n$ and $t$ both increase by one, so $J/L$ exceeds $3,3.5$, and $3.8$ for all $t\ge1$ whenever $n-t\ge8,9$, and $10$, respectively.
In Lemma~\ref{lem:few}(3), the condition $n\ge\max(11,t+8)$ implies that $n-t$ is at least $10,9,8$, and $8$ for $t=1,2,3$, and $4$, respectively, so $J\ge c_t L$ throughout that range.

We conclude from Lemma~\ref{lem:few} and these lower bounds that $J>K$ and hence $I>U$ outside the cases treated in Subsection~\ref{sub:initial}, which completes the induction.

\begin{proof}[Proof of Proposition~\ref{thm:remainderD}]
When $n\ge3$, Subsection~\ref{sub5.2} restricts attention to $-1\le g\le n-4$ and $2\le i\le(n-g)/2$, corresponding to $(n-i,i+g)$ before the change of grading in Subsection~\ref{sub3.2}.
Whenever $I>U$, the inequality in Subsection~\ref{sub:comparison} shows that $\varphi$ is a character.
At $i=2$ it is the character of a tensor product, and for $D_5$ at $(n,t,k)=(5,0,2)$ Subsection~\ref{sub:comparison} verified directly that all multiplicities are nonnegative.
Finally, at $n=2$ every nonzero term of $\widehat{\mathcal R^+}$ is divisible by $\tau^2$ and has degree at least four whereas $n-g\le3$, and the components of $\mathcal R^+$ of sizes zero and one are $0$ and $\kappa z$, respectively.
\end{proof}

\section{Permutations with at most one fixed point}\label{sec:few-fixed-points}

The sum $K_{n,t,k}$ depends only on the constant and linear terms in $z=p_1$.
We evaluate $K_{n,t,k}$ explicitly when $a=t+k=1$, and express the coefficients of $\mathcal G$ for $a\ge2$ in terms of Charlier polynomials.

\subsection{The constant and linear terms in \texorpdfstring{$z$}{z}}\label{sub7.1}

Let $\nu$ be a partition of $\ell>0$ into parts of size at least two, so that any permutation of type $1^f\nu$ moves $\ell$ labels.
Write $E_{x,\nu}=[z^0p_\nu]E_x$, where $E_x=\Lambda(x)^\eps$ and $x$ takes the values $u$ and $v$ as in Subsection~\ref{sec:remove}.

Let $G_{\nu,r}$ denote the part of $[z^0p_\nu]\mathcal G$ of index $r\ge0$, which is homogeneous of degree $\ell+r$ in $u$ and $v$.
When $g\ge-1$ and $t=g+1$, we have modulo $z^2$
\begin{equation}\label{dm:24}
 [p_\nu]\mathcal R^+_g\equiv\eps^g\Delta_x\left[
 (1-\kappa xz)
 \left(\sum_{0\le r<t}\eps^r x^{t-r}G_{\nu,r}-x^tE_{x,\nu}\right)\right].
\end{equation}

We first examine $\mathcal D/\mathcal F$ before subtracting \eqref{eq:correction}.
The series $\mathcal G$ factors over the cycle lengths as in Subsection~\ref{sub3.3}.
Its factor for fixed points has no linear term because a graph with one edge is a tree, so $[z]\mathcal G=0$.
For $D_n$, we have $1/H\equiv1-\sigma z$ modulo $z^2$, and \eqref{dm:7} yields
\[
 \frac{\mathcal D}{\mathcal F}
 \equiv\frac{1-(\sigma-\tau)z}{P}\mathcal G
 =\left(\frac{1-z}{P}+z\right)\mathcal G .
\]
When $\eps=-1$, the quotient $\mathcal D/\mathcal F$ equals $\mathcal G/P$, so $\mathcal D/\mathcal F\equiv((1-\kappa z)/P+\kappa z)\mathcal G$ modulo $z^2$ in both cases.

The series $1/P$ has constant term $1$, so the two terms in $zG_{\nu,t}$ cancel at index $g$ and only $G_{\nu,r}$ with $r<t$ enters.
The constant and linear terms in $z$ at index $g$ pair $G_{\nu,r}$ with the homogeneous parts of $1/P$ of degrees $g-r$ and $g-r+1$, and $\kappa\eps=\kappa$ gives
\[
 \eps^{g+r}G_{\nu,r}\bigl(h_{g-r}(u,v)-\kappa z h_{g-r+1}(u,v)\bigr)
 =\eps^{g+r}G_{\nu,r}\Delta_x\bigl((1-\kappa xz)x^{t-r}\bigr).
\]
Because $[p_\nu]E_x\equiv(1-\eps xz)E_{x,\nu}$ modulo $z^2$ and $1-\kappa+\eps=\kappa$, we have $[p_\nu]F_x\equiv(1-\kappa xz)E_{x,\nu}$ modulo $z^2$.
When we subtract $\eps^g\Delta_x(x^t[p_\nu]F_x)$ as in \eqref{eq:correction}, we obtain \eqref{dm:24}.

Set
\[
 G_{\ell,q,r}=\sum_\nu\bigl|[u^qv^{\ell+r-q}]G_{\nu,r}\bigr|,\qquad
 E_{\ell,q}=\sum_\nu\bigl|[u^qv^{\ell-q}]E_{u,\nu}\bigr|,
\]
where both sums run over partitions of $\ell$ into parts of size at least two.
We multiply \eqref{dm:24} by $v-u$ to clear the denominator of $\Delta_x$ and extract the coefficient of $z^fu^av^{n+t-a}$ as in \eqref{eq:binary}.
Write $\ell=n-f$ and $p=a-t-f=k-f$ for $f\in\{0,1\}$, so that in $G_{\nu,r}$ we take the terms of degree $a$ in $u$ at $x=v$ and of degree $a-(t-r+f)=p+r$ at $x=u$.
Since $[u^av^{\ell-a}]E_{v,\nu}=[u^{\ell-a}v^a]E_{u,\nu}$, the triangle inequality gives
\begin{equation}\label{dm:25}
 K_{n,t,k}\le
 \sum_{f=0}^1\left(E_{\ell,p}+E_{\ell,\ell-a}
       +\sum_{0\le r<t}(G_{\ell,a,r}+G_{\ell,p+r,r})\right).
\end{equation}
The coefficient of $z$ in $\mathcal R^+$ vanishes for $B_n$, and at $t=0$ we obtain \eqref{dm:25} for $K^\omega$ by dividing $\omega_{0,\nu}=-\eps\tau\Delta_x(E_{x,\nu})$ and $\omega_{1,\nu}=\tau\Delta_x(xE_{x,\nu})$ by $\tau$.

\subsection{The logarithm of \texorpdfstring{$E_u$}{Eu}}\label{sub7.2}

The series $\mathcal T$ of Subsection~\ref{sub3.1} is independent of $\eps$.
Since $\log E_u=\eps\log\Lambda(u)$, we first take $\eps=1$.
We set $z=0$ only after applying $\psi_c$ because $\psi_c(z)=p_c$ for $c>1$.
Thus \eqref{dm:5} gives $[z^0]\log\Lambda(u)=-\sum_{c\ge1}u^c[z^0]\psi_c(\mathcal T)/c$, where $[z^0]\psi_c(\mathcal T)/c$ is the part of $[z^0]\log\mathcal F$ of index $-c$.
A term $u^\alpha v^\beta$ of size $j$ in $[z^0]\log\widehat{\mathcal F}$ with $c=\alpha+\beta-j>0$ becomes $u^{j-\alpha}v^{j-\beta}$ in $[z^0]\log\mathcal F$, and $-u^c\cdot u^{j-\alpha}v^{j-\beta}=-u^\beta v^{j-\beta}$ in $\log\Lambda(u)$.

Let $j=bh$ with $b\ge2$ and $h\ge1$, and consider the term $\lambda_{h,r}U^{h-r}V^{r+1}$ of $N_h(U,V)$ in Subsection~\ref{sub3.3} at $U=Q_b^1(u)$ and $V=Q_b^1(v)$.
The total degree is $j+b$ if we choose $u^b$ or $v^b$ in every factor, whereas $x^{b/e}$ has degree at most $b/2$ for every divisor $e>1$ of $b$.
Consequently, $c>0$ holds only when at most one of the $h+1$ factors has degree less than $b$.

The exponent $\beta=b(r+1)$ does not change when we choose $u^{b/e}$ in one of the $h-r$ factors $U$, and $\sum_{e\mid b}\mu(e)=0$ implies that $[u^\beta v^{j-\beta}]j[p_b^h]\log E_u$ equals $\lambda_{h,r}$ times
\[
 -1-(h-r)\sum_{\substack{e\mid b\\e>1}}\mu(e)=h-r-1.
\]
If instead we choose $v^{b/e}$ in one of the $r+1$ factors $V$, then $\beta=br+b/e$ and $\lambda_{h,r}$ is multiplied by $-(r+1)\mu(e)$.
For $\eps=1$ and $0\le r<h$, we use the formula for $\lambda_{h,r}$ in Subsection~\ref{sub3.3} to compute the following coefficients.
\begin{equation}\label{dm:26}
 \begin{array}{cc}
 \toprule
 \text{Exponent of }u & \text{Coefficient in }j[p_b^h]\log E_u\\ \midrule
 b(r+1)&\binom h r\binom{h-1}{r+1}\\
 br+b/e\quad(e\mid b,\ e>1)&-\mu(e)\binom h r\binom{h-1}r\\
 \bottomrule
  \end{array}
\end{equation}
The second column changes sign when $\eps=-1$, and every monomial in \eqref{dm:26} with a nonzero coefficient is divisible by $\tau$.

Suppose $a=1$, and write $q$ for the number of labels and $K_f(q)$ for the sum in $K$ over permutations with $f$ fixed points as in Subsection~\ref{sub6.5}.
Set $d_q=\sum_{b\mid q,\ b>1}|\mu(b)|$.
For $D_q$ with $q\ge3$, we show that
\begin{equation}\label{eq:linearK}
 (K_0(q),K_1(q))=
 \begin{cases}
 (d_q/q,\,1/2)&(q\text{ odd}),\\
 (1/2+(d_q-2)/q,\,0)&(q\text{ even}).
 \end{cases}
\end{equation}
The same formula holds for $(K^\omega_0(q),K^\omega_1(q))$.
For $B_q$ the value of $K_0(q)$ is unchanged and $K_1(q)=0$.

The relation $a=t+i-1=1$ with $i\ge2$ forces $t=0$, so only the terms of $[z^0]E_u$ that are linear in $u$ or in $v$ enter \eqref{dm:24}.
Because $\tau$ divides $[z^0]\log E_u$ by \eqref{dm:26}, these linear terms have the same coefficients in $[z^0]E_u$ and in $[z^0]\log E_u$.
The exponents of $u$ and $v$ in the first row of \eqref{dm:26} are multiples of $b\ge2$, while in the second row $br+b/e=1$ holds precisely at $(r,e)=(0,b)$ and $j-br-b/e=1$ holds precisely at $(r,b,e)=(h-1,2,2)$.
When we multiply by $\eps/j$, the corresponding coefficients in $[z^0p_b^h]\log E_u$ are $-\eps\mu(b)/j$ and $\eps/2$.

At $f=0$ we have $j=q$, and the two terms share the same cycle type only when $q$ is even and the type is $(2^{q/2})$.
In that case the absolute value of their difference is $|1/2-1/q|$ rather than $1/2+1/q$ for both signs $\eps$.
At $f=1$ we have $j=q-1$.
Only the term linear in $v$ enters \eqref{dm:24} at $\eps=1$ and $\omega_{1,\nu}$ at $\eps=-1$, and its coefficient is $\pm1/2$ when $q$ is odd and $0$ when $q$ is even.
The corresponding term in $\mathcal R^+_B$ vanishes for all $q$ because $\kappa=0$, and \eqref{eq:linearK} follows.

Let $r$ denote the number of distinct prime divisors of $q$, so that $d_q=2^r-1$.
By induction on $r\ge2$, we have $2^r-1\le3\cdot5^{r-2}$ and $2^r-3\le5^{r-2}$, while $q\ge15\cdot5^{r-2}$ when $q$ is odd and $q\ge6\cdot5^{r-2}$ when $q$ is even.
Thus $K_0(q)\le1/5$ for odd integers $q\ge5$ and $K_0(q)\le2/3$ for even integers $q\ge4$, and both bounds hold at $r=1$ as well since $d_q=1$.
At $q=3$ we have $K_0(3)=1/3$, so together with $K_1(q)$ from \eqref{eq:linearK} we have $K\le5/6$ at $t=0$ as in Lemma~\ref{lem:few}(1).

\subsection{A bilinear generating function for Charlier polynomials}\label{sub7.3}

Because $\mathcal G$ factors over the cycle lengths, it suffices to compute $G_{(b^h),r}$ for $b\ge2$.
Let $\xi$ mark the number of cycles, $x$ the exponent of $u$ before the change of grading, and $y$ the index.
Set $Y=xy$, and let $\mathcal Z_b^*$ be the series obtained from \eqref{dm:1} by substituting $(u,v,p_b)=(1/Y,1/y,\xi Y^b)$, under which $u^\alpha v^\beta p_b^h$ becomes $x^{bh-\alpha}y^{bh-\alpha-\beta}\xi^h$.

To express the two products in \eqref{dm:1} in terms of rising factorials, set
\[
 \lambda=b\eps^{b-1},\qquad
 c(X)=\lambda X^b,\qquad
 s(X)=\sum_{\substack{e\mid b\\e>1}}\mu(e)(\eps X)^{b-b/e},
 \qquad \alpha_X=\frac{1+s(X)}{c(X)}.
\]
Write $A^{\overline h}=A(A+1)\cdots(A+h-1)$ with $A^{\overline0}=1$, so that $Q_b^\eps(1/X)=\eps^{b-1}X^{-b}(1+s(X))=b\alpha_X$ gives
\[
 \mathcal Z_b^*=\sum_{h\ge0}
 \alpha_Y^{\overline h}\alpha_y^{\overline h}
 \frac{(c(Y)\xi)^h}{h!}.
\]

As in Gessel and Jayawant~\cite{GJ}, write $\mathsf C_j(A,r)=\sum_{\ell=0}^j\binom j\ell A^{\overline\ell}r^{j-\ell}$ for the Charlier polynomial of degree $j$ in $r$, and set
\[
 W_j(X)=c(X)^j\mathsf C_j(\alpha_X,-1/c(X)).
\]
The exponential generating function of $W_j(X)$ is
\[
 \sum_{j\ge0}W_j(X)\frac{w^j}{j!}=e^{-w}(1-c(X)w)^{-\alpha_X}.
\]
The first two polynomials are $W_0(X)=1$ and $W_1(X)=s(X)$.
When we multiply the derivative of this series by $1-c(X)w$ and compare the coefficients of $w^j/j!$ for $j\ge1$, we find
\begin{equation}\label{eq:radius}
 W_{j+1}(X)=(s(X)+jc(X))W_j(X)+jc(X)W_{j-1}(X).
\end{equation}
The exponents of $X$ in $s(X)$ lie between $b/2$ and $b-1$, so by induction on $j$ in \eqref{eq:radius} we have $bj/2\le m\le bj-1$ whenever $j\ge1$ and $[X^m]W_j(X)\ne0$.

Let $R$ be the unique power series in $\xi$ such that $R(0)=0$ and
\[
 R=\xi(1+R)(1+x^bR),
\]
and set $T=R/c(y)$.
We apply the bilinear formula in Gessel and Jayawant~\cite[Eq.~(3)]{GJ} with parameters $(\alpha_Y,-1/c(Y))$ and $(\alpha_y,-1/c(y))$ at the argument $c(Y)c(y)T$.
Since
\[
 \frac{c(Y)c(y)T}{(1+c(Y)T)(1+c(y)T)}=c(Y)\xi,
\]
we find
\[
 \mathcal Z_b^*=
 e^{-T}(1+x^bR)^{\alpha_Y}(1+R)^{\alpha_y}
 \sum_{j\ge0}\frac{W_j(Y)W_j(y)}{j!}T^j.
\]

We work in $\Q(x,y)[[\xi]]$, taking ordinary formal exponentials and
logarithms in the $\xi$-adic completion since $R$ and $T$ have zero
constant term in $\xi$. Each coefficient of $\xi^h$ in every factor on the
right-hand side, as well as in the logarithm of that factor, belongs to
$\Q[x,y,y^{-1}]$ and is a Laurent polynomial in $y$ since
$x^b\alpha_Y=(1+s(Y))/c(y)$. The index is the exponent of $y$, so the
negative and nonnegative powers of $y$ in $\log\mathcal Z_b^*$ separate
uniquely into the logarithms of the $b$-cycle factors of $\mathcal F$ and
$\mathcal G$ from Subsection~\ref{sub3.3}. The logarithm of
$e^{-T}(1+x^bR)^{\alpha_Y}(1+R)^{\alpha_y}$ equals
\[
 -T+\alpha_Y\log(1+x^bR)+\alpha_y\log(1+R),
\]
which has only negative powers of $y$ since $R\in\xi\Q[x][[\xi]]$ is
independent of $y$ and the powers of $y$ in $x^b\alpha_Y$ and $\alpha_y$
have exponents of the form $-b$ or $-b/e$. In the sum over $j\ge0$, each
term belongs to $\Q[x,y][[\xi]]$ because $y^{bj}$ divides $W_j(Y)W_j(y)$.
Since the $j=0$ term is $1$ and $T\in\xi\Q[x,y^{-1}][[\xi]]$, the entire
sum over $j\ge0$ has constant term $1$, so the logarithm of this sum also
belongs to $\Q[x,y][[\xi]]$. The sum over $j\ge0$ is thus the factor of
$\mathcal G$ for cycles of length $b$. With $G_{\varnothing,0}=1$ and
$G_{\varnothing,r}=0$ for $r>0$, we have
\begin{equation}\label{dm:4}
 \sum_{h,q,r\ge0}[u^qv^{bh+r-q}]G_{(b^h),r}\,x^qy^r\xi^h
 =\sum_{j\ge0}\frac{W_j(Y)W_j(y)}{j!}
                 \left(\frac R{\lambda y^b}\right)^j .
\end{equation}

\section{An upper bound for the character sum}\label{sec:all-exponents}

Every permutation in the sum $K$ of Lemma~\ref{lem:few} moves $n-1$ or $n$ labels.
For any fixed $b\ge2$, if we know the number of cycles of each length $c\ge2$ with $c\ne b$, then the number of $b$-cycles is uniquely determined because $n-1$ and $n$ are distinct modulo $b$.
We use this observation to separate the dependence on $n$ in \eqref{dm:25} from the estimates for the Charlier polynomials.

\subsection{Counting cycles}\label{sub8.1}

Fix $a\ge2$ and $0\le t<a$, so that $i=a-t+1$.
We estimate the terms involving $G$ in \eqref{dm:25} by a linear combination of $\binom{n-2}{d-1}$ for $1\le d\le a$ with nonnegative coefficients independent of $n$.

Let $\zeta$ mark the number $n-f$ of labels moved by a permutation.
We set $\xi=\zeta^b$ in \eqref{dm:4} for cycles of length $b\ge2$ and define
\[
 Z_b=\sum_{\ell\ge1}\zeta^{b\ell}=\frac{\zeta^b}{1-\zeta^b}.
\]
The series $Z=\zeta/(1-\zeta)$ satisfies $[\zeta^{n-1}]Z^d=\binom{n-2}{d-1}$ for $n\ge2$ and $d\ge1$.

Regard $Z$ as an indeterminate and let $R_b(x,Z)$ be the unique power series in $Z$ satisfying
\[
 R_b=Z\bigl(1+x^bR_b(1+R_b)\bigr).
\]
The equation for $R$ in Subsection~\ref{sub7.3} is equivalent to $(1-\xi)R=\xi(1+x^bR(1+R))$.
Hence $R=R_b(x,\xi/(1-\xi))$, and in particular $R=R_b(x,Z_b)$ at $\xi=\zeta^b$.
The constant term $[x^0]R_b$ equals $Z$, and for $m>0$ the coefficient $[x^{bm}]R_b$ equals $Z$ times $[x^{b(m-1)}](R_b+R_b^2)$.
By induction on $m$, the polynomial $[x^{bm}]R_b$ in $Z$ has degree at most $1+2m$, and hence
\begin{equation}\label{eq:Rdegree}
 \deg_Z[x^{bm}]R_b^j\le j+2m\qquad(j\ge1,\ m\ge0).
\end{equation}

The parameter $a$ in \eqref{dm:25} is the same for $f=0$ and $f=1$, so we combine the coefficients of $\zeta^n$ and $\zeta^{n-1}$ by multiplying by $1+\zeta$.
Adopt the convention $\binom mr=0$ whenever $r>m\ge0$.
Let $d\ge1$ and $n\ge2$, and let $b_1,\ldots,b_d$ be integers at least two. We claim that
\begin{equation}\label{eq:cycle-eval}
 [\zeta^n](1+\zeta)\prod_{j=1}^d Z_{b_j}
 \le \binom{\lfloor n/2\rfloor-1}{d-1}
 \le 2^{1-d}\binom{n-2}{d-1}.
\end{equation}
The coefficient on the left counts tuples $(\ell_1,\ldots,\ell_d)$ of positive integers with $\sum_j b_j\ell_j\in\{n-1,n\}$.
We map $(\ell_1,\ldots,\ell_d)$ to the set of partial sums $s_j=\ell_1+\cdots+\ell_j$ for $1\le j<d$, which is a $(d-1)$-element subset of $\{1,\ldots,\lfloor n/2\rfloor-1\}$ since $\sum_j\ell_j\le\lfloor n/2\rfloor$.
List its elements in increasing order and set $s_0=0$, so that $\ell_j=s_j-s_{j-1}$ for $1\le j<d$.
At most one choice of $\ell_d$ remains because $n-1$ and $n$ are distinct modulo $b_d$, so the map is injective.
The middle term in \eqref{eq:cycle-eval} vanishes when $d>\lfloor n/2\rfloor$, and otherwise the second inequality follows from $2(\lfloor n/2\rfloor-j)\le n-1-j$ for $1\le j<d$.

Consider a polynomial in the variables $Z_b$ with nonnegative coefficients and zero constant term.
By \eqref{eq:cycle-eval} applied to each monomial, the sum of its coefficients at $\zeta^n$ and $\zeta^{n-1}$ is at most twice the coefficient of $\zeta^{n-1}$ after we substitute $Z/2$ for each variable $Z_b$.

\smallskip
\noindent\emph{Graphs with no tree components.}
Set $c^\ast(X)=bX^b$ and $s^\ast(X)=\sum_{e\mid b,\,e>1}|\mu(e)|X^{b-b/e}$ for $b\ge2$, and define $W_j^\ast$ by replacing $c$ and $s$ with $c^\ast$ and $s^\ast$ in \eqref{eq:radius} and its initial conditions.
By induction on $j$, we have $|[X^m]W_j(X)|\le[X^m]W_j^\ast(X)$ for $\eps=\pm1$.
Let $\mathsf G_b(x,y,Z)$ denote the series on the right of \eqref{dm:4} with $R_b(x,Z)$, $b$, and $W_j^\ast$ in place of $R$, $\lambda$, and $W_j$, respectively.
Because $\mathcal G$ has one factor for each cycle length, for $\ell>0$ we have
\begin{equation}\label{eq:cycles}
 G_{\ell,q,r}\le [x^qy^r\zeta^\ell]\prod_{b\ge2}\mathsf G_b(x,y,Z_b),
 \qquad
 1+\mathsf G(x,y,Z)=\prod_{b\ge2}\mathsf G_b(x,y,Z),
\end{equation}
where $\mathsf G$ uses the same indeterminate $Z$ for every cycle length $b$.

Fix $j\ge1$ in the sum for $\mathsf G_b(x,y,Z)$, and choose monomials $Y^\alpha$, $y^\beta$, and $x^{bm}Z^d$ in $W_j^\ast(Y)$, $W_j^\ast(y)$, and $R_b^j$, respectively.
Since $Y=xy$, the quotient $Y^\alpha y^\beta x^{bm}/y^{bj}$ has degree $q=\alpha+bm$ in $x$ and degree $r=\alpha+\beta-bj$ in $y$.
The bounds $bj/2\le\alpha,\beta\le bj-1$ and \eqref{eq:Rdegree} imply $0\le r<q$ and $d\le j+2m\le2q/b\le q$, and by additivity of degree the same inequalities $r<q$ and $d\le q$ hold for every monomial $x^qy^rZ^d$ in $\mathsf G$.
Only factors with $b\le2q$ enter in degree $q$, so \eqref{eq:cycle-eval} and \eqref{eq:cycles} yield
\[
 G_{n,q,r}+G_{n-1,q,r}
 \le 2[x^qy^r\zeta^{n-1}]\mathsf G(x,y,Z/2).
\]

By Lagrange inversion applied to $R=\xi(1+R)(1+x^bR)$, we have
\begin{equation}\label{eq:Rcoeff}
 [\xi^h x^{bm}] R^j=\frac jh\binom hm\binom h{m+j}
 \qquad(h,j\ge1,\ m\ge0).
\end{equation}
The constant term $[x^0]R_b(x,Z)^j$ is $Z^j$, and for $m\ge1$ we apply Lagrange inversion in $x^b$ to $w=R_b-Z=x^b Z(Z+w)(1+Z+w)$ and expand $(1+Z+w)^m$ in powers of $Z+w$, which gives
\begin{equation}\label{eq:Rpoly}
 [x^{bm}]R_b(x,Z)^j
 =\frac jm\sum_{d=0}^m\binom md\binom{m+j+d-1}{m-1}Z^{m+j+d}
 \qquad(m,j\ge1).
\end{equation}

\subsection{Comparison with the lower bound}\label{sub8.2}

Suppose $k=i-1\ge2$ and $t\ge1$, so that $a=t+k$.
Let $K_G$ denote the sum of the terms involving $G$ in \eqref{dm:25}.
All summands are nonnegative, so for $0\le j<t$ we may include the coefficients of $u^a$ as well as $u^{k+j}$ and $u^{k-1+j}$ for both $f=0$ and $f=1$.

Write $G_{q,j}(Z)=[x^q y^j]\mathsf G(x,y,Z)$ and define
\begin{equation}\label{eq:paired}
 Q_{a,t}(Z)=\sum_{j=0}^{t-1}
   \bigl(G_{a,j}(Z)+G_{k+j,j}(Z)+G_{k-1+j,j}(Z)\bigr).
\end{equation}
The polynomial $Q_{a,t}(Z)$ has degree at most $a$ by the bound $d\le q$ in Subsection~\ref{sub8.1}.
With $q_d=[Z^d]Q_{a,t}(Z)$, the inequalities \eqref{eq:cycle-eval} give
\begin{equation}\label{eq:single}
 K_G\le\sum_{d=1}^a q_d\binom{\lfloor n/2\rfloor-1}{d-1}
 \le\sum_{d=1}^a 2^{1-d}q_d\binom{n-2}{d-1}.
\end{equation}
The series $R^j$ is divisible by $\zeta^{bj}$ at $\xi=\zeta^b$, and every
power of $x$ in $W_j^\ast(xy)$ has exponent at least $bj/2$. Let
$\mathsf G_b^{(\le n)}(x,y,Z)$ denote the partial sum of
$\mathsf G_b(x,y,Z)$ over $0\le bj\le\min(n,2a)$ for a given size $n$. Set
$\mathsf G^{(\le n)}(x,y,Z)=\prod_{b\ge2}\mathsf G_b^{(\le n)}(x,y,Z)-1$,
and define $Q_{a,t}^{(\le n)}(Z)$ by \eqref{eq:paired} using
$\mathsf G^{(\le n)}$ in place of $\mathsf G$. Both bounds in
\eqref{eq:single} remain valid with $[Z^d]Q_{a,t}^{(\le n)}(Z)$ in place
of $q_d$, and $Q_{a,t}^{(\le n)}(Z)=Q_{a,t}(Z)$ whenever $n\ge2a$ because
every term in \eqref{eq:paired} has degree at most $a$ in $x$.

The last binomial coefficient in \eqref{eq:single} is $\beta_{n,a}=\binom{n-2}{a-1}$, which we compare with $L=L_{n,t,k}$ in \eqref{eq:target}.

\begin{lemma}\label{lem:minimum}
Fix $2\le k<a$ and set $t=a-k$ and $N=a+k+1$.
The ratio $\binom{n-2}{d-1}/L$ is nonincreasing in $n$ for $n\ge N$ whenever $1\le d\le a$, and $L/\beta_{n,a}\ge12$ for $a\ge8$ and $n\ge N$.
\end{lemma}
\begin{proof}
The ratio $\binom{n-2}{d-1}/\beta_{n,a}$ changes by the factor $(n-a)/(n-d)\le1$ when $n$ increases by $1$, so it suffices to prove that $L/\beta_{n,a}$ is nondecreasing in $n$.
When we set $s=n-N=n-a-k-1$ in \eqref{eq:target}, we have
\[
 \frac{L}{\beta_{n,a}}
 =\frac{(a-1)!}{k!}\frac{s+1}{(a+k+s)(a+k+s+1)}\binom{2k+s}{k-1}.
\]
The fractions $(s+1)/(a+k+s)$ and $(2k+s)/(a+k+s+1)$ increase with $s$, as do the remaining factors of the falling factorial $(2k+s)_{k-1}$.

For the second assertion it suffices to take $s=0$.
With $a$ held fixed, the ratio of $L/\beta_{n,a}$ at $k+1$ to its value at $k$ is
\[
 \frac{2(2k+1)(a+k)}{k(k+2)(a+k+2)},
\]
which is less than $1$ for $k\ge3$.
Thus the minimum occurs at $k=2$ or $k=a-1$.
Along $k=2$ and $k=a-1$, the ratios of the values at $a+1$ and $a$ are
\[
 \frac{a(a+2)}{a+4}\qquad\text{and}\qquad
 \frac{4a^2}{a^2-1}\,\frac{(2a-1)^2}{(2a+1)(2a+2)},
\]
respectively.
Both ratios exceed $1$ for $a\ge8$, and at $a=8$ the smaller of the two values of $L/\beta_{n,a}$ is $1001/80>12$.
\end{proof}

We record the log-concavity properties of $L$ needed in Subsection~\ref{sub:finite}.
The binomial coefficient in \eqref{eq:target} equals $\binom{n-1-a+k}{n-a}$ when $a$ and $n$ are fixed, so $L$ is a positive constant times $1/k!$ multiplied by positive linear factors in $k$ and is log-concave in $k$.
Both $(n-2)/n$ and $(n-3)/(n-1)$ are log-concave in $n$ when $a$ and $k$ are fixed.
The remaining factors are constant or positive and linear in $n$, so $L$ is log-concave in $n$.

Now fix $n$ and regard $L$ as a function of $a$.
The falling factorial $(n-2)_{a-1}$ and the linear factors $n-a-2$ and $n-a+1$ are log-concave in $a$ at $k=2$.
Along the boundary $a=n-k-1$, we have
\begin{equation}\label{eq:minsizeL}
 L=\frac{(n-2)!}{n(n-1)}\frac{\binom{2k}{k-1}}{(k!)^2},
\end{equation}
where the ratio of the value at $k+1$ to that at $k$ is $2(2k+1)/(k(k+1)(k+2))$.
This ratio decreases with $k$, so $L$ is log-concave in $k$ and hence in $a$.
The sequence $(c^ju_j)$ is likewise log-concave for any positive constant $c$ whenever $(u_j)$ is one of these sequences.

\subsection{The case of a tensor product}\label{sub:boundary}

Suppose $k=1$ as in Lemma~\ref{lem:few}(1).
For $B_n$ and $D_n$ we have $U=K$ by Subsection~\ref{sub5.2}.
At $t=0$ we know from \eqref{eq:linearK} that $K\le5/6$ and $K^\omega\le5/6$.
For $B_n$ we have $I=(n-1)/2-1/n>K_0(n)=K$ for all $n\ge3$.

Assume now that $t>0$ so that $a=t+1\ge2$, and set $m=n-2$.
Only permutations $w$ of type $(1^f,b^h)$ with $f\in\{0,1\}$ and $b\ge2$ enter the sum as shown in Subsection~\ref{sub5.2}, with $f=0$ for $B_n$.
Set $\ell=h-1$ and $P_b(x)=\sum_{e\mid b}\mu(e)x^{b-b/e}$.
We claim that the coefficients of $D_n(w,x)$ and, when $f=0$, of $B_n(w,x)$ are bounded in absolute value by the corresponding coefficients of
\begin{equation}\label{eq:rectangular}
 (1+x)^{m-b\ell}\prod_{j=1}^{\ell}\bigl((1+x)^b+bjx^b\bigr).
\end{equation}
Up to sign, the factors for cycles of length $b$ after reversing the grading in Subsection~\ref{sub3.2} are $P_b(\eps x)+\eps^{b-1}bjx^b$ for $0\le j\le\ell$.
For $f=0$ we divide the factor at $j=0$ by $1-\eps x$ as in \eqref{eq:divisions}, and $P_b(1)=0$ yields
\[
 [x^r]\frac{P_b(x)}{1-x}
 =\sum_{s=0}^r[x^s]P_b(x)=-\sum_{s=r+1}^{b-1}[x^s]P_b(x).
\]
The coefficients of $P_b(x)$ lie in $\{0,1,-1\}$, so $|[x^r](P_b(x)/(1-x))|\le\min(r+1,b-1-r)\le\binom{b-2}r$ for $0\le r\le b-2$.
When $f=1$, each coefficient of $P_b(x)$ is bounded in absolute value by the corresponding coefficient of $(1+x)^{b-1}$, and since $m-b\ell=b+f-2$ the bound \eqref{eq:rectangular} holds in both cases.

For $\ell>0$ the arithmetic mean of $b,2b,\ldots,\ell b$ is $bh/2\le n/2$,
so the classical Maclaurin inequality gives
$e_r(b,2b,\ldots,\ell b)\le\binom{\ell}r(n/2)^r$ for $1\le r\le\ell$, with
equality at $r=0$ for all $\ell\ge0$.
We choose $bjx^b$ from $r$ factors of \eqref{eq:rectangular} and $(1+x)^b$ from the remaining $\ell-r$ factors, and obtain $e_r(b,2b,\ldots,\ell b)\binom{m-br}{a-br}$ as the coefficient of $x^a$ for $0\le r\le\min(\ell,\lfloor a/b\rfloor)$.
The coefficient of $x^a$ in \eqref{eq:rectangular}, divided by $\binom ma$, is thus at most
\[
 \sum_{r=0}^{\lfloor a/b\rfloor}\binom{\ell}r
  \left(\frac n2\right)^r\frac{(a)_{br}}{(m)_{br}}
 \le\left(1+\frac n2\left(\frac{a-1}{m-1}\right)^{b-1}\right)^{a/b}.
\]
To verify this inequality, we group the factors of $(a)_{br}/(m)_{br}$ into $r$ blocks of length $b$ and pair the first factor of each block with the factor $\ell-j$ of $(\ell)_r$.
Since $b\ell\le m$, for $0\le j<r$ we have
\[
 (\ell-j)\frac{a-bj}{m-bj}\le \frac ab-j,
\]
while each of the remaining $b-1$ factors is at most $(a-1)/(m-1)$.
At $x=(n/2)((a-1)/(m-1))^{b-1}$, the sum is bounded by the Taylor polynomial of degree $\lfloor a/b\rfloor$ of $(1+x)^{a/b}$ at $0$, whose remainder is nonnegative on $[0,\infty)$ because the derivative of order $\lfloor a/b\rfloor+1$ is nonnegative there.

Set $d=d_n+d_{n-1}$, where $d_q$ is defined in Subsection~\ref{sub7.2}.
The weight of $(1^f,b^h)$ in $K$ in Subsection~\ref{sub5.2} is $|\mu(b)|/(n-f)$, so only squarefree divisors $b>1$ of $n-f$ enter.
Since one of $n$ and $n-1$ is odd, $b=2$ occurs at most once.
The upper bound is nonincreasing in $b$ because $0<(a-1)/(m-1)\le1$.
We may thus replace $b$ with $3$ whenever $b\ge3$ and set $\rho=(a-1)/(m-1)$, so that
\[
 \frac{n(n-1)K}{\binom ma}
 \le \mathsf F_n(a)=n\left((1+n\rho/2)^{a/2}
              +(d-1)(1+n\rho^2/2)^{a/3}\right).
\]
For $c>0$ the second derivative of $a\log(1+c(a-1)^p)$ on $[2,m]$ has the sign of $2+c(a-2)$ at $p=1$ and of $3a-2+c(a-1)^2(a-2)$ at $p=2$.
Each summand of $\mathsf F_n(a)$ is thus log-convex on $[2,m]$, and so is $\mathsf F_n(a)$ by H\"older's inequality.
On the other hand, $e_a(1,\ldots,m)/\binom ma$ is log-concave by Newton's
inequalities, and $n(n-1)I\ge e_a(1,\ldots,m)$ holds for both $D_n$ and
$B_n$ as in Subsection~\ref{sub5.2}.
To establish $I>K$ for $3\le a\le m$, it suffices to check $\mathsf F_n(a)<e_a(1,\ldots,m)/\binom ma$ at the endpoints $a=3$ and $a=m$.

Assume $n\ge9$, and note that $e_a(1,\ldots,m)/\binom ma$ equals $m(m+1)^2/8$ at $a=3$ and $m!$ at $a=m$.
We have $d=2$ at $n=9$ and $d=4$ at $n=10$, so $\mathsf F_9(3)<50$ and $\mathsf F_{10}(3)<81$.
For $10\le n\le14$ the bound $d\le4$ gives $\mathsf F_n(3)/n\le\mathsf F_{10}(3)/10$, whereas $m(m+1)^2/(8n)$ increases with $n$.
As $b$ runs over the divisors of $q$ exceeding $1$, the quotients $q/b$ are distinct integers at most $q/2$, so $d\le\lfloor n/2\rfloor+\lfloor(n-1)/2\rfloor=n-1$.
When $n\ge15$, the estimates $(1+n/(n-3))^{3/2}\le27/8<4$ and $1+2n/(n-3)^2\le29/24<5/4$ give
\[
 \mathsf F_n(3)\le n(4+5(n-2)/4)<m(m+1)^2/8.
\]
At the other endpoint $a=m$, the quotient $\mathsf F_n(m)/m!$ is less than $0.80,0.42$, and $0.17$ for $n=9,10$, and $11$, respectively, and for $n\ge12$ it satisfies
\[
 \frac{\mathsf F_n(m)}{m!}\le\frac{n(n-1)(1+n/2)^{(n-2)/2}}{(n-2)!}.
\]
The right-hand side is less than $0.62$ at $n=12$, and since $(1+1/(n+2))^{(n-2)/2}<e^{1/2}$, the ratio of its value at $n+1$ to that at $n$ is at most
\[
 \frac{n+1}{(n-1)^2}\sqrt{\frac{n+3}2}\,e^{1/2}<1.
\]

At $a=2$, we estimate $|[x^2]D_n(w,x)|$ and $|[x^2]B_n(w,x)|$ directly.
When $b=2$ we have $P_2(x)=1-x$ and obtain the bound $\binom{\lceil m/2\rceil}2+\lfloor m/2\rfloor(\lfloor m/2\rfloor+1)$ in both cases, while at $b=3$ we have $P_3(x)=1-x^2$ and obtain the bound $h\le n/3$.
If $b\ge5$ is squarefree, then $[x^1]P_b(x)=[x^2]P_b(x)=0$, so the coefficient of $x^2$ in the character vanishes for $f=1$ and equals $\pm1$ for at most $n/2$ divisors $b>1$ of $n$ when $f=0$.
From the formula for $e_2(1,\ldots,m)$ in Subsection~\ref{sub:stronger}, we have for $n\ge9$
\[
 n(n-1)K\le n\left(\frac{(n-1)(n-3)}8+
 \frac{n(n-2)}4+\frac n3+\frac n2\right)
 <e_2(1,\ldots,m).
\]

We compute $K$ directly for $4\le n\le8$ by taking the absolute value of the coefficient of $x^a$ in
\[
 \frac{P_b(\eps x)}{(1-\eps x)^{1-f}}
 \prod_{j=1}^{h-1}\bigl(P_b(\eps x)+\eps^{b-1}bjx^b\bigr)
\]
and summing with weights $|\mu(b)|/(n-f)$ over $f\in\{0,1\}$ and all divisors $b>1$ of $n-f$ with $h=(n-f)/b$.
For $B_n$, we omit $f=1$ and use the formula for $I$ in Subsection~\ref{sub5.2}, which gives
\[
 \begin{array}{c|ccccc}
 n&4&5&6&7&8\\ \hline
 \min_{2\le a\le n-2}(I-K)&1&23/5&32/3&22&143/4
 \end{array}.
\]
The difference $I-K$ for $D_n$ equals $-2/3$ at $n=4$, takes the values $(-2/5,-2/5)$ at $n=5$ and $(-1/3,1/3,-7/5)$ at $n=6$ in increasing order of $a$, and has minimum $1/21$ at $n=7$ and $5/4$ at $n=8$.
Consequently, for $D_n$ with $t>0$ we have $I-K<0$ precisely at the five pairs $(n,t)$ listed in part~(1) of Lemma~\ref{lem:few}.

\subsection{The contribution of \texorpdfstring{$E_u$ and $E_v$}{Eu and Ev}}\label{sub:logest}

We work at $p_1=0$ and first estimate the absolute values of the coefficients of $\log E_u$.
Define
\[
 \gamma_{\ell,q}=\sum_{\substack{bh=\ell\\ b\ge2}}
   \bigl|[u^qv^dp_b^h]\log E_u\bigr|
\]
for $q,d\ge0$ with $q+d=\ell\ge2$.
We show that
\begin{equation}\label{eq:logbound}
 \ell\gamma_{\ell,q}\le \tfrac12\binom\ell q.
\end{equation}
For each divisor $b\ge2$ of $\ell$, at most one term in \eqref{dm:26} has exponent $q$ in $u$, because the residues $0$ and $b/e$ for $e>1$ are distinct modulo $b$.
Here $\gamma_{\ell,q}$ vanishes when $qd=0$, and at $q=1$ at most $\lfloor\ell/2\rfloor$ divisors $b>1$ of $\ell$ enter $\ell\gamma_{\ell,1}$, each with weight at most $1$.
When $d=1$, only $b=2$ can occur, with weight $\ell/2$ for even $\ell$.
We evaluate $\max_{q,d\ge2}\ell\gamma_{\ell,q}/\binom\ell q$ for $4\le\ell\le13$ directly from \eqref{dm:26} and obtain, in increasing order of $\ell$,
\[
 1/3,\quad0,\quad2/5,\quad0,\quad9/28,\quad1/12,\quad1/3,\quad0,\quad83/220,\quad0.
\]

Suppose now that $\ell\ge14$.
The only possible values of $b$ in \eqref{dm:26} at $d=2$ are $2$ in the first row and $3$ or $4$ in the second, so $\ell\gamma_{\ell,q}\le\ell^2/8+\ell/3+\ell/4$.
For $d=3$ the term with $b=2$ occurs only when $\ell=2h$ and equals
$\binom h2(h-1)\le(3/8)\binom\ell3$. The candidate $b=e=4$ in the second
row for $d=3$ has coefficient $\mu(4)=0$, and the terms for $b=3$ in the
first row and $b=6$ in the second sum to at most $\ell^2/18+\ell/6$.
Thus $\ell\gamma_{\ell,q}\le\frac12\binom\ell d$ holds for $d\in\{2,3\}$.

Now assume $q\ge2$ and $d\ge4$.
Given $b\ge3$, set $p=2r+1$ in the first row of \eqref{dm:26} and $p=2r$ in the second, so that the product of binomial coefficients is at most $\binom{2h-1}p$ by Vandermonde's identity.
Here $q-p$ equals $(b-2)(r+1)+1$ in the first row and $(b-2)r+b/e$ in the second, so $q-p\ge2$ in both cases since $q\ge2$.
To bound $q-p$ from the other side, write $\ell-2h-(q-p)=d-(2h-p)$.
If $2h-p\le3$, then $d-(2h-p)\ge1$ since $d\ge4$.
Otherwise $h-r\ge3$ in the first row and $h-r\ge2$ in the second, so $d-(2h-p)$ equals $(b-2)(h-r-1)-1\ge1$ or $(b-2)(h-r)-b/e\ge1$.
Hence $q-p\le\ell-2h-1$, and by Vandermonde's identity for $\ell=(2h-1)+(\ell-2h+1)$ we have
\[
 \frac{\binom{2h-1}p}{\binom\ell q}
 \le\frac1{\binom{\ell-2h+1}{q-p}}
 \le\frac1{\binom{\ell-2h+1}2}.
\]
Set $m=\ell-2h$. Because $h\le\ell/4$ for $b\ge4$, we sum over all integers $1\le h\le\ell/4$ and find
\[
 \sum_{1\le h\le\ell/4}\frac{2}{m(m+1)}
 <\sum_{1\le h\le\ell/4}\left(\frac1{m-1}-\frac1{m+1}\right)
 \le\frac2{\ell-2}-\frac1{\ell-1}.
\]
At $b=3$ we have $m=\ell/3$, so the sum over all $b\ge3$ in $\ell\gamma_{\ell,q}/\binom\ell q$ is at most
\[
 \frac{\ell}{(\ell-2)(\ell-1)}+\frac{18}{\ell(\ell+3)}<\frac16
 \qquad(\ell\ge14).
\]

It remains to treat $b=2$ when $\ell=2h$.
When $q=2r+2$, the entry in \eqref{dm:26} is at most $\binom hr\binom h{r+2}$.
The terms for $i\in\{r,r+1,r+2\}$ in $\binom{2h}q=\sum_i\binom hi\binom h{q-i}$ sum to $2\binom hr\binom h{r+2}+\binom h{r+1}^2\ge3\binom hr\binom h{r+2}$, so the term for $b=2$ in $\ell\gamma_{\ell,q}/\binom\ell q$ is at most $1/3$.
If $q=2r+1$, the entry in \eqref{dm:26} equals $((r+1)/h)\binom hr\binom h{r+1}$, and the middle terms at $i=r$ and $i=r+1$ in the expansion of $\binom{2h}q$ both equal $\binom hr\binom h{r+1}$.
At $i=r-1$ and $i=r+2$, the ratio of the $i$th summand to $\binom hr\binom h{r+1}$ satisfies
\[
\frac{r(h-r-1)}{(r+2)(h-r+1)}\ge\frac{r}{2(r+2)}
\]
since $h-r\ge3$. We retain these four terms to bound the term for $b=2$ in $\ell\gamma_{\ell,q}/\binom\ell q$ by
\[
 \frac{r+1}h\left(2+\frac r{r+2}\right)^{-1}
 =\frac{(r+1)(r+2)}{h(3r+4)}<\frac13,
\]
since $h\ge r+3$.
Together with the estimate $1/6$ for $b\ge3$, this bound gives \eqref{eq:logbound} in both cases.

In $E_u=\exp(\log E_u)$ we apply \eqref{eq:logbound} to each factor of $(\log E_u)^j$ and use $2^{-j}\le1/2$ for $j\ge1$.
Since $\gamma_{\ell,0}=\gamma_{\ell,\ell}=0$, we may omit $u^\ell$ and $v^\ell$ from $(u+v)^\ell$.
By the identity
\[
 \exp\left(\sum_{\ell\ge1}\frac{(u+v)^\ell-u^\ell-v^\ell}{\ell}\right)
 =\frac{(1-u)(1-v)}{1-u-v}=1+\frac{uv}{1-u-v}
\]
we have $E_{\ell,q}\le\frac12\binom{\ell-2}{q-1}$ for $0<q<\ell$, which is symmetric in $q$ and $\ell-q$.
Let $K_E$ denote the sum of the four terms involving $E_{\ell,q}$ in \eqref{dm:25}.
For $k\ge2$ we have $k\le\min(a,n-a-1)$.
We apply $E_{\ell,q}\le\frac12\binom{\ell-2}{q-1}$ to all four terms, replace $k$ with $a$ in the first two, and use Pascal's identity, which gives
\begin{equation}\label{eq:fourE}
 K_E\le B_{n,a,k}=\frac12\left(
 \binom{n-2}{k-1}+\binom{n-3}{k-2}
 +\binom{n-2}{a-1}+\binom{n-3}{a-1}\right)
 \le\frac32\binom{n-2}{a-1}.
\end{equation}

\smallskip
\noindent\emph{Index $-1$.}
Now suppose $t=0$, so that $a=k$ and $K_G=0$. By \eqref{dm:25}
we have $K\le K_E$ for both algebras and $K^\omega\le K_E$ for
$\eps=-1$. Thus the following estimates for $K_E$ apply to all three sums.
Both $\gamma_{\ell,1}$ and $\gamma_{\ell,\ell-1}$ are at most $1/2$ for $\ell\ge2$ by \eqref{eq:logbound}.
Consider first $k=2$, where $\tau$ divides $\log E_u$ and hence $E_{n-1,1}=\gamma_{n-1,1}\le1/2$.
To estimate $E_{n,2}$ and $E_{n,n-2}+E_{n-1,n-3}$, we need only $\log E_u+\frac12(\log E_u)^2$ in the expansion of $E_u$.
In \eqref{dm:26} with $n=bh$, the exponent of $u$ equals $2$ precisely when $b=2$ and $r=0$ in the first row, or when $r=0$ and $b=2e\ge4$ in the second.
The first row gives at most $1/2$ in $\gamma_{n,2}$.
The second row has at most $\lfloor n/4\rfloor$ choices of $h$ of weight at most $1/n$, so $\gamma_{n,2}\le1/2+1/4=3/4$.
In the quadratic term $\frac12(\log E_u)^2$, we take the coefficient of $u$ in each factor, so the sum of absolute values in degree $n$ is at most $\frac12\sum_{\ell=2}^{n-2}\gamma_{\ell,1}\gamma_{n-\ell,1}\le(n-3)/8$.

Consider $\gamma_{\ell,\ell-2}$ for $\ell\in\{n-1,n\}$. The term with $b=2$ occurs only when $\ell$ is even and is at most $(n-2)/8$.
At each cycle length $b\in\{3,4\}$, at most one of $n-1$ and $n$ is divisible by $b$, with weight at most $1/b$.
Because $\gamma_{j,j-1}=0$ for odd integers $j\ge3$, the coefficient of $v^2$ in $\frac12(\log E_u)^2$ involves only ordered pairs of positive even integers with sum $n$ or $n-1$.
At most $(n-2)/2$ such pairs exist, so
\[
 E_{n,2}\le\frac34+\frac{n-3}8,\qquad
 E_{n,n-2}+E_{n-1,n-3}\le\frac{3(n-2)}{16}+\frac13+\frac14.
\]
Together with $E_{n-1,1}\le1/2$, we find $K\le5n/16+13/12<(n-2)(n-4)/8=nL/4$ for $n\ge9$.

When $k\ge3$, the ratio
\[
 \frac{L}{\binom{n-2}{k-1}}=\frac{n-2k}{n^2(n-1)}\binom nk
\]
is log-concave in $k$ with $n$ fixed and increases with $n$ at $k=3$.
Along the upper boundary $k=\lfloor(n-1)/2\rfloor$, the quotient of its value at $(n+2,k+1)$ by its value at $(n,k)$ equals
\[
 \frac{n^2(n-1)}{(n+2)(k+1)(n-k+1)}>1.
\]
For $n=14$ the endpoint values of $L/\binom{n-2}{k-1}$ are $8/7$ and
$33/14$, and for $n=15$ they are $13/10$ and $143/70$.
Thus $L/\binom{n-2}{k-1}>15/14$ for all $n\ge14$ and
$3\le k\le\lfloor(n-1)/2\rfloor$.
From this lower bound and \eqref{eq:fourE}, we find $K\le7L/5<29L/20$.

To treat the remaining values of $n$, set $\Gamma_\ell(x)=\sum_q\ell\gamma_{\ell,q}x^q$ and define $\mathcal E_\ell(x)$ by
\[
\sum_{\ell\ge0}\mathcal E_\ell(x)\zeta^\ell
 =\exp\left(\sum_{j\ge2}\Gamma_j(x)\frac{\zeta^j}j\right).
\]
When we differentiate with respect to $\zeta$ and compare coefficients, we find
\begin{equation}\label{eq:Esizes}
 \mathcal E_0(x)=1,\quad \mathcal E_1(x)=0,\qquad
 \ell \mathcal E_\ell(x)=\sum_{j=2}^\ell \Gamma_j(x) \mathcal E_{\ell-j}(x)\qquad(\ell\ge2).
\end{equation}
For example, $\Gamma_2(x)=\Gamma_3(x)=x$ and $\Gamma_4(x)=x+2x^2+2x^3$, so $\mathcal E_4(x)=\Gamma_4(x)/4+x^2/8$.
Write $\mathcal E_{\ell,q}=[x^q]\mathcal E_\ell(x)$.
If we multiply the term for each pair $(b,h)$ in $\Gamma_{bh}(x)$ by $p_b^h$ before exponentiating, then by the triangle inequality the coefficient of $p_\nu x^q$ in the resulting polynomial $\mathcal E_\ell(x)$ is at least $|[u^qv^{\ell-q}]E_{u,\nu}|$.
At $p_b=1$ for all $b\ge2$, we find $E_{\ell,q}\le \mathcal E_{\ell,q}$, and hence
\begin{equation}\label{eq:Eshort}
 K_E\le B'_{n,a,k}=\mathcal E_{n,k}+\mathcal E_{n-1,k-1}+\mathcal E_{n,n-a}+\mathcal E_{n-1,n-1-a}.
\end{equation}
The values of $B'_{n,k,k}$ in \eqref{eq:Eshort} for $n=5,6,7$, and $8$, in increasing order of $k\ge2$, are
\[
 25/24,\qquad 707/360,\qquad (53/30,383/144),\qquad (7949/3360,7579/1440).
\]
At $n=8$, these bounds are less than $nL/4=3$ for $k=2$ and less than $29L/20=87/16$ for $k=3$.
Whenever $9\le n\le13$ and $3\le k\le\lfloor(n-1)/2\rfloor$, we have $B'_{n,k,k}<L$.
At $n=9$, the ratio $B'_{9,k,k}/L$ equals $9257/15120$ for $k=3$ and $36451/39200$ for $k=4$.
For $n=10,11,12$, and $13$, the maxima of $B'_{n,k,k}/L$ over $3\le k\le\lfloor(n-1)/2\rfloor$ occur at $k=3,5,3$, and $3$ and are less than $0.60,0.33,0.35$, and $0.20$, respectively.
We retain the signs for type $(2^3,1)$ in Subsection~\ref{sub:finite} to establish $K<1.47L$ for $D_7$.

\subsection{Bounds for the Charlier polynomials}\label{sub:weightsbound}

Suppose $t\ge1$ and $k\ge2$. We estimate $y^{t-1}Q_{a,t}^{(\le n)}(w)$ by
a single coefficient.
Set
\[
 j_{\max}=\min(a,\lfloor n/2\rfloor),\qquad
 w=\frac23,\qquad x_0=\frac5{12},\qquad
 y=\min\left\{\frac7{15},\,x_0\sqrt{\frac{14}{j_{\max}}}\right\}.
\]
Thus $j_{\max}$ is the largest index $j$ needed in \eqref{dm:4} for $b=2$, and $j_{\max}\,y^2\le14x_0^2$.

With $\vartheta$ an indeterminate and $\mathsf G^{(\le n)}$ as in
Subsection~\ref{sub8.2}, set
\[
 P(x;\vartheta)=\left(1+\frac{x(1+x)}{1-x\vartheta}\right)
 \mathsf G^{(\le n)}(x,\vartheta,w),\qquad P(x)=P(x;y).
\]
We claim that
\begin{equation}\label{eq:onevar}
 y^{t-1}Q_{a,t}^{(\le n)}(w)\le [x^a]P(x).
\end{equation}
Fix $0\le j<t$ and set $d=t-j$. The three summands for $j$ in
$Q_{a,t}^{(\le n)}(w)$ are the coefficients of
$x^a\vartheta^j,x^{a-d}\vartheta^j$, and $x^{a-d-1}\vartheta^j$ in
$\mathsf G^{(\le n)}(x,\vartheta,w)$. In the product defining
$P(x;\vartheta)$, we use the constant term $1$ for the first monomial and
the two terms of $(x^d+x^{d+1})\vartheta^{d-1}$ for the other two,
respectively. We obtain $x^a\vartheta^{t-1}$ in both of those cases. After we set $\vartheta=y$, the first coefficient
has weight $y^j\ge y^{t-1}$ and the other two have weight $y^{t-1}$. All
remaining contributions are nonnegative, which proves \eqref{eq:onevar}.

\begin{lemma}\label{lem:charlierbound}
If $j_{\max}\ge14$, then
\[
 x_0^a[x^a]P(x)\le P(x_0)<15(8/5)^{j_{\max}-14}.
\]
For $8\le a=j_{\max}\le13$ we have $x_0^a[x^a]P(x)<6/25$.
\end{lemma}

\begin{proof}
Suppose first that $j_{\max}\ge14$. Fix a cycle length $b\ge2$ and set $Y=x_0y$.
For $X\in\{y,Y\}$, set
\[
 \sigma_X=\frac{s^\ast(X)}{\sqrt{c^\ast(X)}},\qquad
 w_{-1}(X)=0,\qquad
 w_j(X)=\frac{W_j^\ast(X)}{\sqrt{j!\,c^\ast(X)^j}}\quad(j\ge0).
\]
The $j$th term in $\mathsf G_b^{(\le n)}(x_0,y,w)$ is
\[
 w_j(y)w_j(Y)\bigl(x_0^{b/2}R_b(x_0,w)\bigr)^j,
\]
and by \eqref{eq:radius} we have
\begin{equation}\label{eq:normalizedW}
 w_{j+1}(X)=r_j(X)w_j(X)+\sqrt{\frac j{j+1}}\,w_{j-1}(X),
 \qquad\text{where}\quad r_j(X)=\frac{\sigma_X+j\sqrt{c^\ast(X)}}{\sqrt{j+1}} .
\end{equation}
Let $\lambda>1$ and suppose $r_j(X)\le\lambda-\lambda^{-1}$.
If $w_i(X)\le A\lambda^i$ for $i\in\{j-1,j\}$, then $w_{j+1}(X)\le A\lambda^j(\lambda-\lambda^{-1}+\lambda^{-1})=A\lambda^{j+1}$.
The choice of $\lambda$ depends on whether $b\ge3$ or $b=2$.

\smallskip
\noindent\emph{Cycles of length at least three.}
By the Cauchy--Schwarz inequality,
\[
 r_j(X)^2\le \sigma_X^2+jc^\ast(X)\le \sigma_X^2+2j_{\max}\,X^b,
\]
where $bj\le2j_{\max}$ since we use \eqref{eq:normalizedW} only for $b(j+1)\le\min(n,2a)\le2j_{\max}+1$.
We claim that $\sigma_X\le7/10$.
At $b=3,4,5$, and $6$, we have $s^\ast(X)=X^2,X^2,X^4$, and $X^3+X^4+X^5$, respectively, and $X\le x_0$.
When $b\ge7$, the exponents in $X^{-b/2}s^\ast(X)$ are nonnegative and differ by at least $1$, so $\sigma_X\le1/(\sqrt b(1-X))\le7/10$.

Since $2j_{\max}\,y^b\le28x_0^b$ and $2j_{\max}\,Y^b\le28x_0^{2b}$, we have
\[
 r_j(y)\le 2-\frac12,\qquad r_j(Y)\le\frac32-\frac23,
\]
where for $b=3$ we use $\sigma_y^2=y/3$ in place of $49/100$ in the first inequality.
At $j=1$ and $j=2$, we have $w_1(X)=\sigma_X$ and $\sqrt2\,w_2(X)=1+\sigma_X(\sigma_X+\sqrt{c^\ast(X)})$.
Since $c^\ast(y)\le3x_0^3$ and $c^\ast(Y)\le3x_0^6$, by induction on $j$ in \eqref{eq:normalizedW} we find
\[
 w_j(y)\le\frac7{20}2^j,\qquad
 w_j(Y)\le\frac12(3/2)^j\qquad(j\ge1)
\]
whenever $bj\le\min(n,2a)$.
When $b\ge3$, the right-hand side of $R_b=w(1+x_0^bR_b(1+R_b))$ is at most $73/100$ whenever $0\le R_b\le73/100$.
If we iterate this equation starting from $0$, we find $R_b(x_0,w)\le73/100$.
Set $\rho=3(73/100)x_0^{3/2}<0.59$, so that for $j\ge1$ the $j$th term of $\mathsf G_b^{(\le n)}(x_0,y,w)$ is at most $(7/40)(\rho x_0^{(b-3)/2})^j$.
We sum the geometric series and apply $\log(1+u)\le u$.
Since $1-\rho x_0^{(b-3)/2}\ge1-\rho\sqrt{x_0}$ for $b\ge4$, we separate the term $b=3$ and find
\begin{equation}\label{eq:longcycles}
 \log\prod_{b\ge3}\mathsf G_b^{(\le n)}(x_0,y,w)
 \le\frac7{40}\left(
 \frac{\rho}{1-\rho}+
 \frac{\rho\sqrt{x_0}}{(1-\sqrt{x_0})(1-\rho\sqrt{x_0})}\right)
 <\log(9/5).
\end{equation}

\smallskip
\noindent\emph{Transpositions.}
Now let $b=2$, so that $r_j(X)=(1+2jX)/\sqrt{2(j+1)}$.
Set $C_X=\sqrt{2j_{\max}}X$ and $u=1/\sqrt{j+1}$, so that for $j+1\le j_{\max}$ we have
\[
 r_j(X)\le C_X(1-u^2)+u/\sqrt2\le C_X+\frac1{8C_X}.
\]
Since $C_y=\sqrt{28}\,x_0$ and $C_Y=\sqrt{28}\,x_0^2$, we may take $\lambda_y=8/3$ and $\lambda_Y=5/3$ in $r_j(X)\le\lambda_X-\lambda_X^{-1}$.
Set $p_0=177/500$. At $R_2=p_0/x_0$ the right-hand side of the equation for $R_2(x_0,w)$ is at most $p_0/x_0$, so
\[
 p=x_0R_2(x_0,w)\le p_0,\qquad\text{and}\qquad
 p_0\lambda_y\lambda_Y<\frac85 .
\]

Define $a_j(X)=X^{-j}W_j^\ast(X)$ for $j\ge0$, so that $w_j(X)=a_j(X)/\sqrt{2^j j!}$ and
\begin{equation}\label{eq:apoly}
 a_0(X)=a_1(X)=1,\qquad a_{j+1}(X)=(1+2jX)a_j(X)+2j a_{j-1}(X)\qquad(j\ge1).
\end{equation}
Because $a_j(X)$ has nonnegative coefficients, we have $a_j(y)\le a_j(x_0)$ and $a_j(Y)\le a_j(x_0^2)$ for $0\le j\le14$.
Take $\lambda=8/3$ at $Z=x_0$ and $\lambda=5/3$ at $Z=x_0^2$.
Set
\[
 A(Z)=\max\{a_{14}(Z),\,(53/10)\lambda a_{13}(Z)\},
\]
where $\sqrt{2^{14}14!}/\sqrt{2^{13}13!}=\sqrt{28}<53/10$.
From \eqref{eq:apoly} we have $a_2(X)=3+2X$ and $a_3(X)=7+14X+8X^2$, and from the same recurrence through $j=14$ we find
\[
 \sum_{j=0}^{14}\frac{a_j(x_0)a_j(x_0^2)p_0^j}{2^j j!}<\frac{23}5,\qquad
 \frac{A(x_0)A(x_0^2)p_0^{14}}{2^{14}14!}<\frac9{10}.
\]
The quantities $w_{14}(X)$ and $\lambda_X w_{13}(X)$ are both bounded by $A(Z)/\sqrt{2^{14}14!}$ for $(X,Z)=(y,x_0)$ and $(X,Z)=(Y,x_0^2)$.
We apply \eqref{eq:normalizedW} at $y$ and $Y$ to the remaining terms.
By induction the term for $j=14+i$ is at most $(9/10)(8/5)^i$ for $1\le i\le j_{\max}-14$, so
\[
 \mathsf G_2^{(\le n)}(x_0,y,w)\le\frac{23}5+\frac9{10}\sum_{i=1}^{j_{\max}-14}(8/5)^i
 \le\frac{23}5(8/5)^{j_{\max}-14}.
\]
Because $1+x_0(1+x_0)/(1-x_0y)\le12/7$ and $(12/7)(9/5)(23/5)<15$, we conclude from \eqref{eq:longcycles} that $P(x_0)<15(8/5)^{j_{\max}-14}$.

\smallskip
\noindent\emph{The range $8\le a=j_{\max}\le13$.}
Since $P(x;\vartheta)$ has nonnegative coefficients in $x$ and $\vartheta$, we may increase $y$ to $\eta=7/15$ and include all terms with $bj\le26$.
We set $x=x_0s$ with an auxiliary variable $s$, compute modulo $s^{14}$, and write
\[
 g_b(s)=\sum_{0\le bj\le26}
 \frac{W_j^\ast(x_0s\eta)W_j^\ast(\eta)}{j!\,(b\eta^b)^j}R_b(x_0s,w)^j,
 \qquad
 g(s)=\prod_{b=2}^{26}g_b(s)-1 .
\]
Write $R_b(x_0s,w)=\sum_{m\ge0}r_m(x_0s)^{bm}$, where the defining equation for $R_b$ gives
\[
 r_0=w,\qquad r_m=w\left(r_{m-1}+\sum_{i=0}^{m-1}r_i r_{m-1-i}\right)
 \quad(m\ge1).
\]
When $14\le b\le26$, the sum for $g_b(s)$ contains only the terms with $j\in\{0,1\}$.
We use \eqref{eq:radius} for $W_j^\ast$ to compute $g_2(s)\cdots g_{26}(s)$ modulo $s^{14}$, and find that $\lceil1000[s^i]g(s)\rceil$ for $i=1,\ldots,13$ equals
\[
 (139,161,132,125,99,108,90,100,97,108,114,133,149).
\]
For example, only $b=2,3$, and $4$ enter $[s^2]g(s)$, and
\[
 [s^2]g(s)=x_0^2\left(\frac{3(3+2\eta)}8w^2+
 w\left(\frac\eta3+\frac14\right)\right).
\]
To estimate $1000x_0^a[x^a]P(x)$, we multiply $\sum_{i=1}^{13}\lceil1000[s^i]g(s)\rceil s^i$ by
\[
 1+\frac{x_0s(1+x_0s)}{1-x_0\eta s}
 =1+\frac5{12}s+\frac{55}{216}\frac{s^2}{1-7s/36}
\]
and extract the coefficient of $s^a$ in the product.
The maximum over $8\le a\le13$ occurs at $a=13$ and is less than $240$, so $x_0^a[x^a]P(x)<6/25$.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:few}}\label{sub:finite}

By Subsections~\ref{sub:boundary} and~\ref{sub:logest}, only Lemma~\ref{lem:few}(3) and the bound $K<1.47L$ for $D_7$ in Lemma~\ref{lem:few}(2) remain.
For $a\ge8$, Lemma~\ref{lem:minimum} and \eqref{eq:fourE} give $K_E\le L/8$, so we need only bound $K_G$.

\begin{lemma}\label{lem:Gmajor}
Let $a=t+k$ with $t\ge1$ and $k\ge2$, and suppose $n\ge a+k+1$.
If $n\ge2a$ with $a\ge8$, or if $28\le n<2a$, then $K_G<9L/5$.
\end{lemma}

\begin{proof}
To apply \eqref{eq:onevar}, we estimate $\binom{\lfloor n/2\rfloor-1}{d-1}$ in \eqref{eq:single} by $B(n,a)w^d$, with $w$ as in Subsection~\ref{sub:weightsbound} and $B(n,a)$ given by
\[
 \begin{aligned}
 B_1(n,a)&=\tfrac9{20}(5/2)^{(n-2)/2} &&(n\le4a),\\
 B_2(n,a)&=\tfrac32(3/4)^{a-1}\beta_{n,a} &&(n\ge4a).
 \end{aligned}
\]
Set $m=\lfloor n/2\rfloor-1$, so that for $1\le d\le a$ we have
\[
 w^{-d}\binom m{d-1}
 =\frac32(5/2)^m[s^{d-1}](2/5+3s/5)^m .
\]
Each coefficient for $m+1$ is a convex combination of two adjacent coefficients for $m$, so the maximum over $d$ is nonincreasing in $m$.
Since $m\ge7$ and the maximum at $m=7$ is $4536/15625<3/10$, we have $\binom m{d-1}\le B_1(n,a)w^d$.
When $n\ge4a$, the sequence $\binom ms(3/2)^s$ increases for $0\le s\le a-1$, and \eqref{eq:cycle-eval} at $d=a$ gives $\binom m{d-1}\le B_2(n,a)w^d$.
At $n=4a$, we shall use $B_1(n,a)$ and $B_2(n,a)$ in turn.

By \eqref{eq:single} for $Q_{a,t}^{(\le n)}$ we have
$K_G\le B(n,a)Q_{a,t}^{(\le n)}(w)$, and \eqref{eq:onevar} yields
\begin{equation}\label{eq:scaledG}
 \frac{K_G}{L}\le\frac{x_0^a[x^a]P(x)}{\Theta_{n,a,k}},
 \qquad
 \Theta_{n,a,k}=\frac{x_0^a y^{t-1}L}{B(n,a)}.
\end{equation}
It suffices by Lemma~\ref{lem:charlierbound} to show that
\begin{equation}\label{eq:scaledL}
 \Theta_{n,a,k}>
 \begin{cases}
 2/15 &(8\le a=j_{\max}\le13),\\
 9(8/5)^{j_{\max}-14} &(j_{\max}\ge14).
 \end{cases}
\end{equation}

\smallskip
\noindent\emph{The range $n\ge2a$.}
Here $j_{\max}=a$.
The factor $B_1(n,a)$ is a constant times $(5/2)^{n/2}$ on $2a\le n\le4a$, so $\Theta_{n,a,k}$ is log-concave in $n$ and attains its minimum at $n=2a$ or $4a$.
For $n\ge4a$ the factor $B_2(n,a)$ is proportional to $\beta_{n,a}$, so by Lemma~\ref{lem:minimum} we need only check $n=4a$.
Since $\Theta_{n,a,k}$ is log-concave in $k$, it suffices to check $k=2$ and $k=a-1$ in all three cases.

By \eqref{eq:target} with $n=pa$ and $p\in\{2,4\}$, we have
\begin{equation}\label{eq:extremeL}
 \begin{aligned}
 \left.\frac L{\beta_{pa,a}}\right|_{k=2}
 &=(a-1)!\frac{((p-1)a-2)((p-1)a+1)}{2pa(pa-1)},\\
 \left.\frac L{\beta_{pa,a}}\right|_{k=a-1}
 &=\frac{a-1}{(p-1)a}\frac{(p-2)a+1}{pa(pa-1)}\beta_{pa,a}.
 \end{aligned}
\end{equation}
The smallest of the six values at $a=8$ exceeds $0.136$ and occurs at $(n,k)=(32,2)$ with $B=B_1$, while at $a=14$ the minimum exceeds $9.4$ and occurs at $(n,k)=(28,13)$.
We show in each case that $\Theta_{pa,a,k}$ increases by a factor of at least $8/5$ from $a$ to $a+1$.

The quotient $\beta_{p(a+1),a+1}/\beta_{pa,a}$ equals
\[
 \frac{pa-1}{a}\prod_{i=0}^{p-2}\frac{pa+i}{(p-1)a+i},
\]
which is at least $15/4$ at $p=2$ and exceeds $25/3$ at $p=4$ since each factor in the product is at least $13/10$.
Hence $\beta_{pa,a}/B(pa,a)$ increases from $a$ to $a+1$ by a factor of at least $4/3$ for both $B=B_1$ and $B=B_2$.

At $k=2$, the rational function multiplying $(a-1)!$ in \eqref{eq:extremeL} increases with $a$.
Write $y_a$ for $y$ at $j_{\max}=a$, so that $ay_{a+1}^{a-2}/y_a^{a-3}=7a/15>3$ for $8\le a\le10$.
For $a\ge11$ we have $y_{a+1}/y_a\ge\sqrt{a/(a+1)}$ and $(a+1)y_a\ge12\cdot7/15$.
Since $e^{-1/2}>3/5$, we have
\[
 a\frac{y_{a+1}^{a-2}}{y_a^{a-3}}
 \ge a y_a\left(\frac a{a+1}\right)^{(a-2)/2}
 \ge (a+1)y_a e^{-1/2}>3.
\]
Thus $\Theta_{p(a+1),a+1,2}/\Theta_{pa,a,2}>3x_0(4/3)>8/5$.

At $k=a-1$ we have $t=1$ and $y^{t-1}=1$, and only the factor $1/(pa(pa-1))$ in \eqref{eq:extremeL} decreases with $a$.
The ratio of its value at $a+1$ to its value at $a$ exceeds $39/50$ for $a\ge8$.
Hence $\Theta_{p(a+1),a+1,a}/\Theta_{pa,a,a-1}$ exceeds
\[
 x_0\frac43\frac{15}4\frac{39}{50}>\frac85,
\]
which proves \eqref{eq:scaledL} for $n\ge2a$.

\smallskip
\noindent\emph{The range $28\le n<2a$.}
Fix $n$ and write $h=j_{\max}=\lfloor n/2\rfloor\ge14$, including the boundary $a=h$ when $n=2h$.
Because $\Theta_{n,a,k}$ is log-concave in $k$, we need only consider $k=2$ and $k=n-a-1$.
Along either boundary $x_0^a y^{a-k-1}$ is a constant times a power of $x_0y$ or $x_0y^2$.
Since $L$ is log-concave in $a$ as shown in Subsection~\ref{sub8.2}, the minimum occurs at one of the three pairs
\[
 (a,k)=(\lceil n/2\rceil,2),\quad
 (\lceil n/2\rceil,h-1),\quad\text{and}\quad(n-3,2).
\]
When $n=2h$, the first two pairs lie on the boundary $n=2a$, which we have already treated, while at $(2h-3,2)$ the formula \eqref{eq:minsizeL} gives $L=(2h-2)!/(2h(2h-1))$ and $\Theta_{28,25,2}>10$.
Write $y=y_h$, so that $y_{h+1}/y_h=\sqrt{h/(h+1)}$ and $hy^2=14x_0^2$.
Since $(h/(h+1))^{h-2}>1/3$ and $2h(2h-1)/((2h+2)(2h+1))>3/4$ for $h\ge14$, the quotient $\Theta_{2h+2,2h-1,2}/\Theta_{2h,2h-3,2}$ equals
\[
 \frac25 x_0^2 y^2\left(\frac h{h+1}\right)^{h-2}
 (2h)(2h-1)\frac{2h(2h-1)}{(2h+2)(2h+1)}>\frac85.
\]

Each pair $(a,k)$ becomes $(a+1,k)$ when $n$ increases from $2h$ to $2h+1$, and \eqref{eq:target} gives the ratio of the two values of $\Theta_{n,a,k}$ as
\[
 \frac{x_0y(2h-1)^2}{(2h+1)\sqrt{5/2}}>1
\]
because $(2h-1)^2/(2h+1)>2h-3$ and $(2h-3)/\sqrt h$ increases with $h$.
Hence \eqref{eq:scaledL} holds for odd integers $n$ as well.
From \eqref{eq:scaledG} and Lemma~\ref{lem:charlierbound}, we find $K_G/L<9/5$ for $8\le j_{\max}\le13$ and $K_G/L<5/3$ for $j_{\max}\ge14$.
\end{proof}

From Lemma~\ref{lem:Gmajor} and the bound $K_E\le L/8$, we have
\[
 K\le K_E+K_G<\left(\frac18+\frac95\right)L=\frac{77}{40}L<2L.
\]

\smallskip
\noindent\emph{Exponents at most seven.}
Assume $3\le a\le7$ with $1\le t\le a-2$ and $n\ge n_0=\max(11,2a)$.
By \eqref{eq:single} and \eqref{eq:fourE},
\[
 \frac KL\le\frac1L\left\{\binom{n-2}{a-1}+\frac12\binom{n-1}{k-1}
     +\sum_{d=1}^a 2^{1-d}q_d\binom{n-2}{d-1}\right\}.
\]
Because $n\ge n_0\ge2a$, we have $Q_{a,t}^{(\le n)}(Z)=Q_{a,t}(Z)$, so the
coefficients $q_d=[Z^d]Q_{a,t}(Z)$ are independent of $n$. We expand
$\binom{n-1}{k-1}$ by Pascal's identity, and by Lemma~\ref{lem:minimum}
each term divided by $L$ is nonincreasing in $n$ for $n\ge n_0$.

The following table gives upper bounds on this ratio at $n=n_0$ to two decimal places, listed in increasing order of $t$.
\[
\begin{array}{c|r|l}
 a&n_0&\text{upper bounds}\\ \hline
 3&11&3.72\\
 4&11&1.83,\ 3.21\\
 5&11&2.05,\ 1.83,\ 2.78\\
 6&12&2.90,\ 1.58,\ 1.46,\ 2.13\\
 7&14&1.18,\ 0.63,\ 0.50,\ 0.54,\ 0.90
\end{array}
\]
Write $W_j^\ast(X)=\sum_\alpha c_{j,\alpha}X^\alpha$ for each cycle length $b$, so that the $j$th term of $\mathsf G_b$ is
\begin{equation}\label{eq:shortprod}
 \frac{1}{j!\,b^j}
 \sum_{\alpha,\beta,m} c_{j,\alpha}c_{j,\beta}
 x^{\alpha+bm}y^{\alpha+\beta-bj}
 \bigl([x^{bm}]R_b(x,Z)^j\bigr).
\end{equation}
Because $\alpha\ge bj/2$, only terms with $b(j+2m)\le14$ in \eqref{eq:shortprod} enter in degrees at most $7$ in $x$.
We substitute \eqref{eq:Rpoly} for $[x^{bm}]R_b^j$ when $m>0$, multiply the factors modulo $x^8$, and subtract $1$ to compute the table.
For example, \eqref{eq:paired} at $a=3$ gives $Q_{3,1}(Z)=11Z/12+9Z^2/4+73Z^3/48$.

Only $(a,t)=(5,1)$ and $(6,1)$ give entries exceeding $2$ with $k>2$, and at $n=n_0+1$ those two bounds are at most $1.03$ and $0.94$.
At $n=n_0$, we combine the first inequality in \eqref{eq:single} with \eqref{eq:fourE} and find $K/L<1.27$ at $(n,a)=(11,5)$ and $K/L<1.76$ at $(n,a)=(12,6)$.
Every remaining entry exceeding $2$ has $k=2$ and satisfies $K<c_t L$ as in Lemma~\ref{lem:few}(3).

\smallskip
\noindent\emph{Estimates at a fixed size.}
We return to \eqref{dm:25} when $11\le n\le27$ with $n<2a$ and when $7\le n\le10$.
The two powers of $x$ in each summand of $K_G$ are distinct because $k-f+j<a$ for $j<t$, so we can bound the sum of their coefficients by setting $x=1$.

With $y$ again an indeterminate, set $A_{b,h}(y)=[\xi^h]\mathsf G_b(1,y,\xi/(1-\xi))$ for $h$ cycles of length $b$.
Since $\sum_m\binom hm\binom h{m+j}=\binom{2h}{h-j}$ in \eqref{eq:Rcoeff}, we have $A_{b,0}(y)=1$ and
\begin{equation}\label{eq:Atotal}
 A_{b,h}(y)=\sum_{j=1}^h
 \frac jh\binom{2h}{h-j}\frac{W_j^\ast(y)^2}{j!\,b^j y^{bj}}
 \qquad(h\ge1).
\end{equation}
Consider the cycle types on $m$ labels with at most one fixed point and all cycles of length at most $b$.
For each type let $h_j$ be the number of $j$-cycles and let $c_{b,m}(y)$ be the sum of $\prod_{j=2}^b A_{j,h_j}(y)$ over these types, so that $c_{1,m}(y)=[\zeta^m](1+\zeta)$.
When we group these types by the number $r$ of $b$-cycles, we find
\[
 c_{b,m}(y)=\sum_{r=0}^{\lfloor m/b\rfloor}
    A_{b,r}(y)c_{b-1,m-br}(y)\qquad(b\ge2).
\]
Every coefficient is nonnegative, so $T_{n,0}=0$ and
\begin{equation}\label{eq:total}
 K_G\le T_{n,t}=\sum_{0\le j<t}[\vartheta^j]c_{n,n}(\vartheta)
 \le y^{1-t}c_{n,n}(y)\qquad(0<y\le1).
\end{equation}

We evaluate \eqref{eq:total} at $y=1/2$ when $15\le n\le27$ and $n<2a$.
By \eqref{eq:apoly} and \eqref{eq:Atotal}, the first three values of $A_{2,r}(1/2)$ for $r\ge1$ are $1/2,3$, and $95/6$.
Set $h=\lfloor n/2\rfloor$.
We minimize $2^{1-t}L$ first in $k$ and then in $a$ along the two boundaries as in the proof of Lemma~\ref{lem:Gmajor}, which leaves the three pairs
\[
 (a,k)=(h+1,2),\quad(h+1,n-h-2),\quad\text{and}\quad(n-3,2).
\]
For $7\le h\le13$, the following table gives strict upper bounds on $4^{-h}c_{n,n}(1/2)$ and lower bounds on $4^{-h}2^{1-t}L$.
Each column covers both $n=2h$ and $n=2h+1$, except at $h=7$ where we need only $n=15$.
\[
\begin{array}{l|rrrrrrr}
 h&7&8&9&10&11&12&13\\ \hline
 \text{Upper bound on }4^{-h}c_{n,n}(1/2)&4/3&9/4&9/2&8&16&34&75\\
 \text{Lower bound on }4^{-h}2^{1-t}L&4/3&2&7&28&100&380&1400
\end{array}
\]
The ratio in every column is at most $9/8$, so \eqref{eq:total} gives $K_G/L<9/8$.
Since $K_E\le L/8$ for $a\ge8$, we have $K<2L$.

For $11\le n\le14$ with $n<2a$, the bounds \eqref{eq:fourE} and \eqref{eq:total} give $K\le T_{n,t}+B_{n,a,k}$.
We compute $c_{b,m}(y)$ modulo $y^t$ for $m\le n$, where $r\le2$ whenever $b\ge5$.
Since $t+2k+1\le n<2(t+k)$, we need only
\[
 \max(2,\lfloor n/2\rfloor+1-t)\le k\le\lfloor(n-t-1)/2\rfloor .
\]
To evaluate $T_{11,2}$ we compute modulo $y^2$. A cycle of length
$b\in\{7,9,11\}$ can occur at most once, and by \eqref{eq:Atotal} we have
\[
 A_{7,1}(y)=y^5/7,\qquad A_{9,1}(y)=y^3/9,\qquad A_{11,1}(y)=y^9/11.
\]
Thus the contribution from each of these types is zero. We group the
remaining types by their largest parts $2,3,4,5,6,8$, and $10$, in that
order, and find
\[
 T_{11,2}=\frac{4451403+194170+70800+5760+16880+1200+1152}{11520}
 =\frac{316091}{768}.
\]
The maxima of $(T_{n,t}+B_{n,a,k})/L$ for $n=11,12,13$, and $14$ occur at $(t,k)=(2,4),(3,4),(2,5)$, and $(3,5)$ and are less than $1.75,1.81,0.65$, and $0.63$, respectively.

\smallskip
\noindent\emph{The contribution of transpositions.}
For $7\le n\le10$ we retain the signs for type $(2^h,1^f)$, where $h=\lfloor n/2\rfloor$ and $f=n-2h$.
The corresponding term in \eqref{eq:Atotal} is $A_{2,h}(y)$.
Define $\mathcal E^{(2)}_\ell(x)$ by \eqref{eq:Esizes} using only $b=2$ in $\Gamma_j(x)$, let $g_{q,j}^{(\eps)}$ be the coefficient of $x^qy^j\xi^h$ in \eqref{dm:4} at $b=2$, and set $e_q^{(\eps)}=[u^qv^{2h-q}z^0p_2^h]E_u$.
By \eqref{dm:24}, the exact term for $(2^h,1^f)$ in $K$ equals
\begin{equation}\label{eq:transp}
 v_\eps=\kappa^f\left|
 \sum_{0\le j<t}\eps^j\bigl(g_{a,j}^{(\eps)}-g_{k-f+j,j}^{(\eps)}\bigr)
 -e_{2h-a}^{(\eps)}+e_{k-f}^{(\eps)}\right|.
\end{equation}
Here $\kappa^0=1$, and \eqref{dm:26} at $b=2$ gives $e_q^{(1)}=[x^q]\mathcal E^{(2)}_{2h}(x)$.
We obtain $e_q^{(-1)}$ by changing the sign of each polynomial $\Gamma_j(x)$ restricted to $b=2$ before applying \eqref{eq:Esizes}.
When $n$ is odd, we have $v_{-1}=0$ because $f=1$ and $\kappa=0$ for $B_n$.

Write $W_j(X)=X^j\widetilde a_j(X)$ in \eqref{eq:radius} at $b=2$.
For $D_n$, we have $\widetilde a_j(X)=(-1)^j a_j(-X)$ by \eqref{eq:apoly}, whereas for $B_n$ we have $\widetilde a_0=\widetilde a_1=1$ and $\widetilde a_{j+1}(X)=(1-2jX)\widetilde a_j(X)-2j\widetilde a_{j-1}(X)$.
We take $\lambda=2\eps$ in \eqref{dm:4} and compute $[\xi^h]R^j$ from \eqref{eq:Rcoeff} for $j\le h\le5$.

Set $T'_{n,t}=T_{n,t}-\sum_{0\le j<t}[y^j]A_{2,h}(y)$ and $\mathcal E^{(2)}_{\ell,q}=[x^q]\mathcal E^{(2)}_\ell(x)$.
As in the derivation of \eqref{eq:Eshort}, the upper bound for type $(2^h,1^f)$ in $B'_{n,a,k}$ is $\mathcal E^{(2)}_{2h,2h-a}+\mathcal E^{(2)}_{2h,k-f}$.
We subtract these bounds for $(2^h,1^f)$ from $T_{n,t}$ and $B'_{n,a,k}$ and replace them by \eqref{eq:transp}, which yields
\begin{equation}\label{eq:tiny}
 K\le T'_{n,t}+B'_{n,a,k}
 -\mathcal E^{(2)}_{2h,2h-a}-\mathcal E^{(2)}_{2h,k-f}+\max_{\eps=\pm1}v_\eps.
\end{equation}
For $n=7,8,9$, and $10$, we divide the right-hand side of \eqref{eq:tiny} by $L$ and take the maximum over $1\le t\le n-5$ and $2\le k\le\lfloor(n-t-1)/2\rfloor$.
The maxima occur at $(t,k)=(2,2),(1,3),(1,2)$, and $(1,2)$ and equal
\[
 \frac{11207}{7200},\qquad
 \frac{85813}{54000},\qquad
 \frac{14029}{13720},\qquad
 \frac{345649}{313600},
\]
each of which is less than $2$. At $(n,k)=(7,2)$, we find $v_1=25/24$ for $t=1$ and $v_1=7/12$ for $t=2$.

Finally, for $D_7$ at $t=0$ we have $v_1=7/12$ at $k=2$ and $v_1=11/16$ at $k=3$, so by \eqref{eq:tiny} the ratio $K/L$ is at most $301/225$ and $1757/1200$, respectively, both less than $1.47$.

\paragraph*{Acknowledgments.}
We thank Tao Gui for helpful discussions and suggestions, in particular for suggesting the formulation of Lemma~\ref{lem:schur}.

\paragraph*{Declaration of Generative AI.}
During the preparation of this manuscript, the authors used AI-assisted
tools to explore possible proofs, to check calculations, and to improve
the exposition. The authors have reviewed part of the manuscript and
will continue to check the proofs and refine the exposition. They take
full responsibility for the content of the manuscript.

\begingroup\small
\makeatletter
\renewcommand{\@biblabel}[1]{[\textcolor{blue}{#1}]}
\makeatother

\endgroup

\bigskip
\begingroup\small
\noindent\begin{minipage}[t]{0.53\linewidth}\raggedright
\noindent\textsc{Alice L. L. Gao and Yun Li}\\
School of Mathematics and Statistics,\\
Northwestern Polytechnical University,\\
Xi'an, Shaanxi 710072, P.R. China\\
\href{mailto:llgao@nwpu.edu.cn}{\texttt{llgao@nwpu.edu.cn}}\\
\href{mailto:liyun091402@163.com}{\texttt{liyun091402@163.com}}
\end{minipage}\hfill
\begin{minipage}[t]{0.43\linewidth}\raggedright
\noindent\textsc{Matthew H. Y. Xie}\\
School of Mathematical Sciences,\\
Tianjin University of Technology,\\
Tianjin 300384, P.R. China\\
\href{mailto:xie@email.tjut.edu.cn}{\texttt{xie@email.tjut.edu.cn}}
\end{minipage}
\par\endgroup
\end{document}